\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=425pt,textheight=641pt,centering,headheight=15pt,headsep=20pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr,booktabs,xcolor,needspace}
\usepackage[unicode,hyperfootnotes=false,bookmarksnumbered,hypertexnames=false]{hyperref}
\definecolor{link}{RGB}{15,51,91}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
pdftitle={Denominators of ordinary solutions of algebraic differential equations},
pdfauthor={Anthony Andiles},pdfsubject={Arithmetic differential equations and algebraicity}}
\allowdisplaybreaks[1]
\newtheorem{headline}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{exm}[thm]{Example}

\numberwithin{equation}{section}

\newcommand{\Kalg}{\overline{\mathbb Q(t)}}
\newcommand{\Kc}{\overline{\mathbb C(t)}}
\newcommand{\aux}{\mathcal{P}}
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{2.15em}}
\renewcommand*{\l@part}[2]{\addpenalty{-200}\addvspace{.65em}\noindent\textbf{#1}\hfill\textbf{#2}\par\nobreak\smallskip}
\makeatother
\newcommand{\panel}[2]{\par\needspace{14\baselineskip}\bigskip\penalty-300\phantomsection\addcontentsline{toc}{part}{#1. #2}\begin{center}
\small\scshape Part #1\par\nobreak\vspace{6pt}\normalfont\large\bfseries #2\end{center}\nobreak\smallskip\nobreak}
\providecommand{\B}{\mathcal B}
\providecommand{\C}{\mathbb C}
\providecommand{\CT}{\operatorname{CT}}
\providecommand{\DR}{\mathrm{dR}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\F}{\mathbb F}
\providecommand{\GL}{\operatorname{GL}}
\providecommand{\Ga}{\mathbb G_a}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Gm}{\mathbb G_m}
\providecommand{\Hd}{H^1_{\mathrm{dR}}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\KS}{\operatorname{KS}}
\providecommand{\LL}{\mathcal L}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\MC}{\mathcal C}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\OO}{\mathcal O}
\providecommand{\Om}{\Omega}
\providecommand{\PGL}{\operatorname{PGL}}
\providecommand{\PP}{\mathbb P}
\providecommand{\Pu}{\mathcal P}
\providecommand{\Q}{\mathbb Q}
\providecommand{\Qa}{\overline{\mathbb Q}}
\providecommand{\SL}{\operatorname{SL}}
\providecommand{\Sch}{\mathcal S}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\Z}{\mathbb Z}
\providecommand{\ad}{\operatorname{ad}}
\providecommand{\bu}{\mathbf u}
\providecommand{\bz}{\mathbf z}
\providecommand{\dd}{\mathrm d}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\fr}{\mathfrak p}
\providecommand{\g}{\mathfrak g}
\providecommand{\kbar}{\overline{\Q}}
\providecommand{\lc}{\mathcal C}
\providecommand{\lcm}{\operatorname{lcm}}
\providecommand{\nv}{\nu_{\mathfrak p}}
\providecommand{\ord}{\operatorname{ord}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\trdeg}{\operatorname{trdeg}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Denominators of ordinary solutions\\[3pt] of algebraic differential equations\par}
\vspace{13pt}
{\normalsize By \textsc{Anthony Andiles}\par}
\vspace{5pt}
{\small 2 January 2027}
\end{center}
\begin{abstract}
We study Taylor series over $\Q$ satisfying an explicit rational differential
equation regular at the initial jet. Suppose that only finitely many primes
occur in the denominators. We prove algebraicity for Liouvillian solutions
of arbitrary order. More generally, we prove linear disjointness from
affine towers over rational constant terms, even after adjoining abelian
periods and solutions of inhomogeneous Legendre equations. For the latter
equations we give a lower bound of one half for the logarithmic weight of
denominator primes detected at an explicit linear cutoff. We also treat
algebraic expressions in Siegel $E$-functions at centered algebraic
arguments. A second method lifts a curvature projector and constrains the
linear system associated to a Riccati solution. For Schwarzian comparisons
we give three-point criteria and determine the first denominator of a
tangent comparison of a hyperbolic triangle. Its degree can exceed any
prescribed power of the prime on an arithmetic progression, even in order
three. These results give affirmative cases of Litt's Problem 1. The general question remains open.
\end{abstract}

\section{Introduction}\label{introduction}
Which Taylor series of differential equations can have only finitely many
primes in their denominators? Eisenstein's theorem supplies all algebraic
series. The converse fails at a singular point. For example,
the series $\sum_{m\ge0}\binom{2m}{m}^2(t/16)^m$ has only the denominator
prime $2$, yet has a logarithmic singularity at $1$. Its hypergeometric
equation is singular at the point of expansion. The distinction between
an equation and one of its solutions is fundamental here. A function may
satisfy many equations, of different orders and with different singularities.

Following Litt \cite{Litt}, fix $n\ge1$ and consider
\begin{equation}\label{problem}
 f^{(n)}=G(t,f,\ldots,f^{(n-1)}),\quad
 G\in\Q(t,Y_0,\ldots,Y_{n-1}),\quad
 f\in\Z[1/N][[t]]
\end{equation}
for some $N\ge1$. Assume throughout that $G$ is regular at
$(0,f(0),\ldots,f^{(n-1)}(0))$. Must $f$ be algebraic over $\Q(t)$?
This is the one-variable implication from integrality to algebraicity in
\cite[Conjecture 1.1.1]{LL}. A stronger version tests just the Taylor
polynomials through degrees growing faster than the prime.
\begingroup\renewcommand{\thefootnote}{}\footnotetext{\textit{2020 Mathematics Subject Classification.} Primary 11J95, 34M35. Secondary 12H05, 14D07, 14G40, 33C05.\quad
\textit{Keywords.} Algebraicity, differential Galois groups, periods, $p$-curvature.
\par\noindent\href{https://orcid.org/0009-0006-5700-0935}{ORCID 0009-0006-5700-0935}. An AI use declaration precedes the references.}\endgroup

The main statements are Theorems~\ref{A}--\ref{D} and
Corollary~\ref{r-ric}. Their hypotheses concern either a field
containing the solution or an equation for its projective coordinates.
\par\medskip
\noindent\begin{minipage}{\linewidth}\small
\setlength{\parskip}{0pt}
\renewcommand{\contentsname}{Contents}
\tableofcontents
\end{minipage}\par

\subsection{A field of comparison functions}
Call a germ \emph{ordinary} if it is a coordinate of a solution of a
rational system $x'=F(t,x)$ regular at the specified initial point. Thus
$(f,\ldots,f^{(n-1)})$ in \eqref{problem} is already an ordinary state.
When $x$ has algebraic data, call it \emph{integral outside finitely many
primes} if a single localization $\mathcal O_K[1/N]$ of a number ring
contains all its Taylor coefficients. This condition on a state includes
its derivatives. It will never be imposed on the auxiliary functions
used to express the state.

Put $k_{\C}=\Kc$ in the convergent Puiseux field, with the derivation
$\partial_t$. We specify two fields containing $k_{\C}$.
\begin{itemize}
\item $L$ is generated by univariate rational constant terms regular in
the sense of \eqref{d-ct} below. It contains all diagonals of rational
functions regular at the origin and all their derivatives.
\item $\aux$ is generated by a finite collection of the following ordinary
systems at algebraic points, with algebraic data. Take normalized
horizontal matrices on first de Rham cohomology of polarized abelian
schemes over smooth curves, in algebraic frames regular at the marks.
Use an \'etale parameter $t$ there. We may also include a finite list of
solutions and their first derivatives for
\begin{equation}\label{legintro}
 \frac{d}{dz}\left(z(1-z)\frac{dy_i}{dz}\right)-\tfrac14y_i=R_i(z),
       \qquad z=a+t ,
\end{equation}
where $a\in\kbar\setminus\{0,1\}$ is fixed, $R_i\in\kbar(z)$ is regular
at $a$, and the initial jets are arbitrary algebraic jets. Include the
normalized homogeneous matrix whenever such a list is used.
\end{itemize}
Either collection can be empty. By an affine tower we mean successive
algebraic extensions and adjunctions of solutions of $u'=\alpha u+\beta$
with both coefficients in the preceding field. This includes Liouvillian
extensions.

\begin{headline}[Independence over periods and constant terms]\label{A}
Let $x$ be an ordinary state with algebraic data, integral outside finitely
many primes. If $T$ is an affine tower over $L$, then
\[
       k_{\C}(x)\quad\text{and}\quad \aux T
       \quad\text{are linearly disjoint over } k_{\C}.
\]
The statement holds in a common differential overfield of the indicated
germs. In particular, every solution of \eqref{problem} algebraic over
$\aux T$ is algebraic over $\Q(t)$.
\end{headline}

The order of the constructions matters. The coefficients in the affine
tower may involve rational diagonals. We take its compositum with $\aux$
after forming the tower. For example, given a rational diagonal $D$ and
solutions $u'=Du+1$, $v'=u^2v$, the field may contain $D,u,v$, a
normalized period matrix, and a solution of \eqref{legintro} with a pole
in the forcing term away from the mark, simultaneously. Even when the
intermediate expressions have unbounded denominators, a solution of
\eqref{problem} algebraic over this field must be algebraic.

There are two independent antecedents. In \cite[Theorems 1.1, 5.1 and
6.1]{AD} the small integration torus gives a limiting Hodge class.
A rational constant-term identity on an ordinary trajectory extends as a
germ to the Zariski closure of that trajectory. In particular, an ordinary
rational diagonal is algebraic even without an arithmetic hypothesis.
A different argument in \cite[Theorems 1.1 and 1.2]{AA} controls the loss
of algebraic independence of a normalized period matrix. If adjoining
a series and its derivatives causes such a loss, a prime appears by
degree $Cp$ for a set of primes of positive lower natural density.
The integer $C$ is independent of the series. We recall the precise
inputs in Sections~\ref{joint} and \ref{d-base}.

The difficulty in combining these facts is that separate independence
does not imply joint independence. A forced equation adds translations
to the period group. We detect every lost translation by reducing to a
single rational forcing term. The resulting group is perfect, so over
the given state it cannot supply a new scalar affine solution. After
adjoining constant terms, a pole argument on a projective model and
variation of the initial state reduce the same question back to an
affine equation over algebraic functions.

\subsection{Denominators and projective coordinates}
For a series $y$ over a number field put $\nu_p(y)$ equal to the first
degree at which some coefficient is nonintegral at some place above $p$,
with value $\infty$ if all coefficients are integral there. For a tuple
take the minimum. This convention is independent of finite extensions of
the number field.

\begin{headline}[Rational forcing]\label{B}
Let $y$ be one solution of \eqref{legintro}, and let $s$ count the
distinct finite poles of its right hand side. Either $y$ is rational or,
with $b=\max(1,s)$, uniformly for $X\ge3$ and $1\le D\le X/\log X$,
\[
 \sum_{\substack{X/D<p\le X\\ \nu_p(y)\le bp+1}}\frac{\log p}{p}
       \ \ge\ \tfrac12\log D-O_y(1).
\]
The factor $1/2$ is sharp for the indicated cutoff. For
$R(z)=1/(z-c)$ with $a,c$ distinct rational points outside $\{0,1\}$,
the first failure is at $p$ or $p+1$ for every sufficiently large
$p\equiv1\bmod4$.
\end{headline}

The issue here is cancellation between the initial values and the
forcing. A Lagrange identity sampled at $p-1,2p-1,\ldots$ separates
the poles by a Vandermonde determinant. A two-degree estimate for a
primitive on an elliptic curve controls the exceptional primes.
Theorem~\ref{l-interval38} also treats algebraic functions of several
solutions. The homogeneous genus-one case is related to
\cite[Theorem 4.1.1]{LL}.

We use the exponential bounds in the definition of a Siegel $E$-function
in Section~\ref{e-intro}. A centered algebraic argument is a Puiseux
germ algebraic over $\C(t)$ of positive order. We allow several unrelated
arguments.
\begin{headline}[$E$-functions]\label{C}
Let $E_1,\ldots,E_m$ be $E$-functions in the exponential sense above and let $\phi_i$ be centered
algebraic arguments. Every solution of \eqref{problem} algebraic over
the field generated by $\aux$, the $E_i(\phi_i)$ and their derivatives
is algebraic. For the $E$-functions alone the weaker prefix hypothesis
of Theorem~\ref{e-main} suffices.
\end{headline}

Here one has to control a missing scalar factor. For example, a
logarithmic derivative may have much smaller denominators than the
original function. We prove that an $E$-function with admissible
logarithmic derivative is a polynomial times one exponential. The Fourier
transform produces a finite list of possible exponents. The product
formula eliminates every nonpolynomial correction. A comparison of
curvature eigenvalues then separates different arguments.

For a rational Riccati equation $y'=a+by+cy^2$, Theorem~\ref{r-projective}
and Corollary~\ref{r-ric} give a different constraint. A transcendental
solution of \eqref{problem} of this form forces its trace-free lift to
consist of $G$-functions. In particular, the presence of an irregular
singularity or an irrational local exponent in the lift suffices for
algebraicity. This leaves the regular singular case with rational
exponents open in general.

\subsection{An order-three test}
For a rational potential $Q$ over $\kbar$, consider the projective
coordinates given by ratios of solutions of $u''+Qu/2=0$. Comparison
of two such coordinates leads to
\[
 \frac{y'''}{y'}-\frac32\left(\frac{y''}{y'}\right)^2
             + Q(y)(y')^2=P(t).
\]
Use ordinary algebraic marks on both sides, with algebraic first and
second derivatives and $y'\ne0$ at the mark.

\begin{headline}[Schwarzian comparisons]\label{D}
Suppose each potential has at most three singularities and at least
one has logarithmic local monodromy. A solution integral outside
finitely many primes is algebraic. The same conclusion holds if one
potential is a nonarithmetic hyperbolic triangle and the other is
arbitrary, or for a self-comparison tangent to the identity at the
same mark with at most three singularities.

For every integer $h\ge3$ there is a third-order rational equation with
one fixed rational ordinary jet and a transcendental solution such that
$\nu_p$ is finite and exceeds $p^h$ on an entire reduced progression of
sufficiently large primes. The degrees of the rational equations are
bounded independently of $h$.
\end{headline}

For the precise hypotheses and the additional triangle cases see
Theorem~\ref{s-main} and Corollaries~\ref{s-nonarith} and \ref{s-twotri}.
The last assertion concerns detection at each individual prime. It
is compatible with having infinitely many other primes at which a
linear test suffices. For a single tangent comparison of a hyperbolic
triangle we compute the two possible first indices in
Theorem~\ref{s-depth}.

\subsection{Relation with the general problem}
The D-finite case already involves a separate representation question.
The ordinary equation bounds denominators exponentially at each
exceptional prime (Lemma~\ref{a-bounded}). Thus a transcendental D-finite
counterexample to \eqref{problem} would disprove Christol's diagonal
conjecture, by \cite[Corollary 1.3]{AD}. See \cite{BSS} for the related
algebraicity criteria of Christol and Andr\'e. The ordinary realization
in this argument can be nonlinear. No assertion here makes every
ordinary solution D-finite.

Parts I and II concern fields from which one may construct the given
series. Parts III and IV work directly with equations for projective
coordinates. In each case integrality is tested on the specified
solution. An independent fundamental matrix need not be integral.
The notation for the algebraic base is local to each part. All
Picard--Vessiot groups are taken with algebraically closed constants,
as in \cite{PV}.

\panel{I}{Affine equations, periods and rational constant terms}
\section{Globally bounded germs}\label{a-start}

Inside the field of formal Laurent--Puiseux series over $\kbar$, write $k$ for the algebraic closure of $\kbar(t)$. Let $\B$ consist of the series that, after writing $t=s^e$ and removing a finite pole, have the form $g(s)=\sum_{j\ge0}a_js^j$ with the following properties.
\begin{itemize}
\item All coefficients lie in one number field $K$. There is an integer $M\ge1$ with $M^{j+1}a_j\in\OO_K$ for all $j$.
\item There is a constant $C$ with $|\sigma(a_j)|\le C^{j+1}$ for every complex embedding $\sigma$ of $K$ and all $j$.
\end{itemize}
All data in this definition may depend on the germ. In particular, $\B$ is much larger than the collection of solutions in \eqref{problem}.

\begin{thm}[Disjointness]\label{a-main}
In any common differential overfield of $\B$ and a Liouvillian extension $L/k$, the fields $\B$ and $L$ are linearly disjoint over $k$. In particular $\B\cap L=k$. The assertion allows algebraic adjunctions, primitives and exponential primitives, including adjunctions of constants.
\end{thm}
\begin{cor}\label{a-litt}
Every Liouvillian solution of \eqref{problem} is algebraic. More generally, the algebraic closure of the field of the state $(t,f,\ldots,f^{(n-1)})$ contains no element transcendental over $k$ that is Liouvillian over $k$. The same test works after taking any nonconstant element of this field as a new independent variable.
\end{cor}

Here and in the corollary we use an algebraic closure in the Puiseux field. Complex constants in a finite expression cause no difficulty, as they can be adjoined as primitives of zero. Algebraicity over $\kbar(t)$ for a rational series gives algebraicity over $\Q(t)$ by transitivity.

\begin{lem}[Closure properties]\label{a-bounded}
The field $\B$ is algebraically closed and stable under differentiation. Composing with a nonconstant germ in $\B$ that vanishes at zero, and inverting such a change of parameter on a Puiseux branch, preserve $\B$. Every solution of \eqref{problem} lies in $\B$.
\end{lem}
\begin{proof}
After removing poles and ramification, the conditions say exactly that the series converges in some disc at every place and has integral coefficients away from a fixed finite set of places. At the finite set one can absorb exponential growth by increasing $M$. This proves the assertions for field operations, derivatives, composition, extraction of roots of units and inverse series with nonzero linear term. At good primes one uses recursion with the relevant nonzero leading coefficients and fixed integers inverted. At every other place one uses local analytic inversion. Extracting a root of the leading unit reduces inversion at higher order to the linear case.

For algebraic closure, take a root $w$ of a separable polynomial over $\B$. Newton--Puiseux permits a common ramification. Clear poles so $w$ and the coefficients of $P$ in $P(w)=0$ are power series. Put $a=\ord_s P_Y(w)$, choose $m>a$ and let $w_0$ truncate $w$ below $m$. Then
\[
 s^{-m-a}P(w_0+s^m Z)
\]
has regular coefficients and its derivative in $Z$ at $s=0$ is a nonzero constant. Indeed $P(w_0)$ has order at least $m+a$ by expansion at $w$. Implicit recursion and the analytic implicit function theorem at each place give the claim, with only finitely many algebraic constants added.

Finally \eqref{problem} is a regular first-order system after adjoining the lower derivatives. Adjoin the inverse of a denominator which is a unit at the mark and differentiate this inverse by the chain rule. This gives a polynomial vector field $D$ over $\Q$ including $Dt=1$. For a state coordinate $Y$, the $j$th Taylor coefficient is $(D^jY)(o)/j!$, with $o$ the initial point. Degrees of $D^jY$ grow at most linearly in $j$. Clearing the fixed denominators of the vector field once at each step and then evaluating at $o$ costs at most $O(j+1)$ at each exceptional prime. The factorial has valuation at most $j/(p-1)$. At all other primes the given $f$ is integral. Analytic local existence gives the complex bound.
\end{proof}

\paragraph{Why the parameter can be changed.}
For $x\in\B$ nonconstant, invert $x$ first if it has a pole and then subtract the constant term. A Puiseux inverse identifies the resulting field of germs with the same class in the new variable. It carries $\dd/\dd x$ to the usual derivative, with the elementary rational coordinate change understood. Thus Theorem~\ref{a-main} applies over the algebraic closure of $\kbar(x)$ as well.

\section{From one affine equation to a whole tower}\label{a-tower}

We give the differential algebra step first. Its arithmetic input, proved in Section~\ref{a-affine}, is
\begin{equation}\label{a-affinput}
 u\in\B,\quad u'=a u+b,\quad a,b\in k
 \quad\Longrightarrow\quad u\in k.
\end{equation}
Coefficients here may have poles at the center. In particular this assertion is stable under algebraic changes of parameter. The distinction matters when the affine equation is found only after eliminating several other functions.

Srinivasan \cite[Theorem 2.2(III)]{Sri} proves that a nontrivial intermediate differential field of a Liouvillian tower over an algebraically closed base contains a nontrivial affine solution. For disjointness one has to test relations with coefficients in another field. A first dependence and an expansion at infinity give the following version.

Say that a differential extension $B/k_0$ is \emph{affine-free} if
\[
               u\in B,\quad u'\in k_0 u+k_0\quad\Longrightarrow\quad u\in k_0.
\]
The expression here refers only to a scalar inhomogeneous equation.

\begin{lem}\label{a-abstract}
Let $k_0$ be an algebraically closed differential field of characteristic zero and $B$ a differential extension. Suppose $B/k_0$ is affine-free. Then $B$ is linearly disjoint over $k_0$ from every affine tower in a common differential overfield. If $F$ is the algebraic closure of the top of such a finite tower then $BF/F$ is again affine-free.
\end{lem}
\begin{proof}
Pass to an algebraic closure of the overfield. It suffices to test finite towers. Enlarge each successive step to its algebraic closure, dropping algebraic steps that this absorbs. Write
\[
 E_0=k_0,\qquad E_i=\overline{E_{i-1}(z_i)},\qquad
 z_i'=\alpha_i z_i+\beta_i,\quad \alpha_i,\beta_i\in E_{i-1},
\]
where $z_i$ is transcendental over $E_{i-1}$. One may also start with algebraic closures at intermediate steps, since the differential equations of the chosen generators are unchanged.

At a first failure of linear disjointness let $E=E_{i-1}$, $z=z_i$. Then $z$ is algebraic over $BE$. Indeed, if $z$ were transcendental there, then $B$ and $E(z)$ would be linearly disjoint. The extension $B/k_0$ is regular since $k_0$ is algebraically closed. Regularity is preserved by scalar extension, so $BE(z)$ would be regular over $E(z)$ and disjoint from its algebraic closure over that field. This gives disjointness at step $i$ as well. These scalar extension facts can be checked on finitely generated subfields using geometric integrality.

Write the minimal polynomial of $z$ over $BE$ as
\[
 P(Z)=\sum_{j=0}^m c_j Z^{m-j},\qquad c_0=1.
\]
The operator differentiating coefficients and sending $Z$ to $\alpha_i Z+\beta_i$ sends $P$ to $m\alpha_i P$, by evaluating at $z$ and comparing the leading terms. Thus
\[
 c_j'=j\alpha_i c_j-(m-j+1)\beta_i c_{j-1}.
\]
The first coefficient outside $E$ exists by transcendence of $z$ over $E$. It gives $u\in BE\setminus E$ with $u'=a u+b$ over $E$.

We descend this statement one step at a time. For a descent step suppose $E=\overline{F(x)}$ with $F$ the preceding algebraically closed stage and $x'=\alpha x+\beta$ over $F$. Use a Puiseux expansion at infinity for $E$ over $F$. Since $B$ and $E$ are linearly disjoint, this gives an embedding of $BE$ in the Puiseux series over $BF$ in $x^{-1}$. To see injectivity, write a finite tensor sum with its $B$-entries independent over $k_0$. They remain independent over $F$, so coefficient comparison detects every nonzero sum. The embedding respects derivatives by uniqueness on separable algebraic extensions and the formula for $x'$.

At least one coefficient of $u$ lies outside $F$. Otherwise, write $u=U/V$ with $U,V$ finite linear combinations of a common list of $k_0$-independent $B$-elements with coefficients in $E$. Comparing coefficients in $uV=U$ gives $uV_j=U_j$ for each member of that list, so $u\in E$. Write $u=\sum h_q x^q$ and let $q$ be the largest exponent with $h_q\notin F$. If the largest exponent $d$ of $a$ were positive, then at $x^{q+d}$ the product $a u$ would contribute $a_d h_q$ modulo $F$, whereas $u'$ and $b$ have coefficients in $F$ there. Thus $a$ has no positive powers. Comparing at $x^q$ yields
\[
 h_q'=(a_0-q\alpha)h_q+c,\qquad c\in F.
\]
The same formula holds for $a=0$ with $a_0=0$. We have descended to $BF\setminus F$. Repetition reaches $B\setminus k_0$, contrary to the hypothesis. This proves disjointness. Starting with an affine solution outside the top algebraically closed stage in its compositum with $B$ gives the same contradiction by the same descent.
\end{proof}

Applying Lemma~\ref{a-abstract} to \eqref{a-affinput} proves Theorem~\ref{a-main}. Lemma~\ref{a-bounded} and the change of parameter then give Corollary~\ref{a-litt}.

\begin{exm}[Inverting a nonlinear equation]\label{a-inverse}
If $y'=R(y)$ for $R\in\Q(Y)$ and $R(y(0))\ne0$, its inverse satisfies $\dd t/\dd y=1/R(y)$. It is a primitive. In particular the local inverse of
$u\mapsto u+\log(1+u)$, which satisfies $y'=(1+y)/(2+y)$ at $y(0)=0$, has infinitely many denominator primes. Otherwise its inverse would be algebraic by \eqref{a-affinput}. The logarithm has infinite additive monodromy. This argument requires no formula for the coefficients of the inverse.
\end{exm}

\section{A determinant for commutative groups}\label{a-group}

For a set of rational primes $S$ write
\[
 \mu(S)=\sum_{p\in S}\frac{\log p}{p}.
\]
We give the finite-weight form of the commutative group argument that will be used below. Compare the cofinite criterion of Bost \cite[Theorem 2.3]{Bost}. All geometric data here are over number fields. We discard finitely many primes whenever we choose integral models, bases or charts.

\begin{lem}\label{a-groupcrit}
Let $G$ be a connected commutative algebraic group over a number field $K$ and $V\subset\Lie G$ a $K$-subspace. Suppose $V$ is stable under the restricted power at every place over each $p\notin S$, with $\mu(S)<\infty$. Then $V$ is the Lie algebra of a connected algebraic subgroup over $\kbar$.
\end{lem}
\begin{proof}
Replace $G$ by the Zariski closure of the analytic subgroup $\exp(V_{\C})$. This subgroup is defined over $\kbar$ since vanishing on the exponential germ in each fixed degree is a system of linear Taylor conditions over $\kbar$. It is a subgroup by the addition law and is connected. After a finite extension the inclusion respects restricted powers at all good places. Suppose that $0<r=\dim V<d=\dim G$.

Choose projective coordinates on a compactification with $Z_0(e)\ne0$ at the identity. Select a basis of the degree-$m$ monomials restricted to $G$ after division by $Z_0^m$. There are $N\asymp m^d$ basis elements. In local parameters for the subgroup, order Taylor rows by increasing total degree with a fixed monomial tie break, retaining each row that increases rank. Density gives a nonzero square determinant $\Delta$ on the first $N$ retained rows. Write $L$ for their total degree sum. Counting indices gives
\[
                L\gg N^{1+1/r},\qquad L/(mN)\longrightarrow\infty.
\]
No upper estimate for the last retained order will be needed.

Use at first $r$ ambient local functions whose differentials restrict to a basis on $V$. Normalize the fields spanning the invariant distribution of $V$ by their action on these functions, so $D_i x_j=\delta_{ij}$. They commute by involutivity and normalization. On a fixed affine neighborhood of $e$ the fields preserve the integral coordinate ring at good places. For $p\notin S$ their reductions satisfy $D_i^p=0$. Indeed the restricted-power identities for sums and scalar multiples of fields preserve an involutive distribution generated by a restricted Lie algebra. In particular $(gD)^p=g^pD^p+((gD)^{p-1}g)D$. Now $D_i^p$ belongs to the distribution and kills all $x_j$.

A Taylor row of index $\nu$ is evaluation of $D^\nu/\nu!$. Every block $D_i^p$ gains one factor $p$, so at such a prime the denominator exponent is at most
$\sum_i\sum_{\ell\ge2}\lfloor \nu_i/p^\ell\rfloor\le |\nu|/(p(p-1))$.
At good places over $S$ the bound $|\nu|/(p-1)$ suffices. At the fixed exceptional places, clearing the fields and coordinates on the affine chart costs at most $O(m+|\nu|)$ by the product rule. With the product formula this gives
\begin{equation}\label{a-groupineq}
 \max_{\sigma:K\hookrightarrow\C}\log|\sigma\Delta|\ \ge -C(L+mN).
\end{equation}

For the complex estimate change to linear exponential parameters so the substitution has identity linear part at zero. Through each embedding the lift $\C^r\to G(\C)\subset\PP^b$ has holomorphic homogeneous coordinates on any fixed polydisc of radius $R$ and a neighborhood of its closure, normalized by $Z_0(0)=1$. The pulled-back line bundle is holomorphically trivial on a polydisc, by the exponential sequence and Cartan's theorem B. Multiplication of all columns by the same series $Z_0^m$ and the change of parameters leave the determinant unchanged. Both operations add only earlier rows, which are spanned by earlier retained rows. The homogeneous monomials are bounded by $C_R^m$ on the polydisc, uniformly for the finitely many embeddings. Cauchy's estimate gives
\[
 \log|\sigma\Delta|\le -L\log R+mN\log C_R+\log(N!).
\]
Choose a fixed $R$ with $\log R>C+1$ in \eqref{a-groupineq} and send $m$ to infinity. Both positive terms are $o(L)$. This contradiction proves the lemma.
\end{proof}

\begin{cor}[One multiplicative differential]\label{a-mult}
Let $\omega$ be a rational differential on a smooth projective curve over a number field. Suppose $\dd h=\omega h$ has zero $p$-curvature at every place outside primes of finite $\mu$. Then it has a nonzero algebraic solution.
\end{cor}
\begin{proof}
Choose a modulus containing the polar divisor. The generalized Abel--Jacobi map into the corresponding generalized Jacobian $J$ identifies invariant forms on $J$ with differentials bounded by the modulus \cite[Ch.~V, \S2, no.~10]{Serre}. Write $\omega$ as the pullback of $\lambda$. All required data and the injectivity of pullback extend to good reductions by clearing a fixed nonzero minor.

Let $\partial$ be differentiation in a separating variable on the curve. In reduction $\partial^p=0$. For $a=\omega(\partial)$, zero curvature says $\partial^{p-1}a+a^p=0$, by the rank-one identity for $(\partial-a)^p$. This is $\mathcal C\omega=\omega$ for the absolute Cartier operator over a perfect residue field. Indeed
\begin{equation}\label{a-cartier}
       ((\mathcal C\eta)(D))^p=\eta(D^p)-D^{p-1}(\eta(D))
\end{equation}
for a closed differential $\eta$. Cartier commutes with pullback, and on invariant forms the second term vanishes for an invariant field. Thus $\lambda(v^{[p]})=\lambda(v)^p$. The graph of $\lambda$ in $\Lie(J\times\Gm)$ is restricted. Lemma~\ref{a-groupcrit} algebraizes the graph. Its group projects onto $J$ with finite kernel, by the differential and dimension. Pull back this finite isogeny by the Abel--Jacobi map. The multiplicative coordinate on the pullback gives the desired solution.
\end{proof}

\section{The arithmetic of an affine equation}\label{a-affine}

\begin{thm}\label{a-affth}
Statement \eqref{a-affinput} holds. More generally, if $x,u\in\B$ with $x$ nonconstant and
\[
                   \dd u/\dd x=a u+b,\qquad a,b\in\overline{\kbar(x)},
\]
then $u$ is algebraic over $\kbar(x)$.
\end{thm}
\begin{proof}
The variable change of Section~\ref{a-start} reduces the second statement to the first. Assume $u\notin k$. After a common ramification, rename the parameter $t$. Multiplying $u$ by a power of $t$ if necessary keeps the equation affine with algebraic coefficients. Take a finite algebraic function field $E/K(t)$ containing $a,b$ inside the Laurent series over a number field $K$. Enlarge constants as needed. We choose a basis $e_1,\ldots,e_d$ of $E/K(t)$ consisting of algebraic power series, multiplying individual elements by powers of $t$ to remove poles. This is possible after the ramification already allowed. We may assume $E$ geometrically integral.

\paragraph{A full linear equation from a single germ.}
The entries of the column
\[
              F=(e_1,\ldots,e_d,e_1u,\ldots,e_du)^{\mathsf T}
\]
are linearly independent over $\kbar(t)$, by geometric integrality and transcendence of $u$ over $E\kbar$. Their $K(t)$-span is stable under differentiation. Thus $F'=A F$ for a rational matrix $A$, and every entry is a $G$-function. Here a $G$-function is a D-finite series over a number field having exponential bounds at all complex embeddings and at most exponential common denominators through degree $n$. The estimates follow from Lemma~\ref{a-bounded}, and finite-dimensional differential span gives D-finiteness.

By the Chudnovsky theorem in the system formulation \cite[Th\'eor\`eme 14]{Lep}, $A$ satisfies Galochkin's denominator condition. Explicitly, put
\[
 A_0=I,\qquad A_{j+1}=A_j'+A_jA .
\]
For a fixed polynomial denominator $T$, the coefficients of all $T^j A_j/j!$ with $j\le n$ have a common integer denominator at most $C^n$, enlarging $C$ as necessary.

\paragraph{The exceptional primes.}
On rows use $\nabla P=P'+PA$. At good primes $\nabla^p$ is linear over the residue rational function field since $\partial_t^p=0$. Its matrix is $A_p$ modulo the place. Let $S$ consist of primes where this matrix is nonnilpotent at some good place above $p$. For $j=p\lfloor n/p\rfloor>0$, $A_j$ reduces to the corresponding power of $A_p$, so some coefficient of $T^j A_j$ is a unit there. Excluding ramification, the common denominator must be divisible by $p^{\lfloor n/p\rfloor}$. Consequently
\[
 \sum_{\substack{p\le n\\p\in S}}\lfloor n/p\rfloor\log p\le n\log C,\qquad
                           \mu(S)<\infty .
\]
The second assertion follows from $\lfloor n/p\rfloor\ge n/(2p)$ for $p\le n$.

As a differential space this row module is $E+Eu$ with formal basis $1,u$ over $E$. The subspace $E$ is stable. On the quotient the operator is $\partial_t+a$ on $E$. These identifications reduce at all good places using the fixed multiplication and differentiation tables of $E$. In particular this calculation uses an abstract basis even at primes where the actual reduced series might satisfy extra relations. On the reduced function field $\partial_t^p=0$ by separability. The $p$th iterate on the quotient is multiplication by $\partial_t^{p-1}a+a^p$. A nilpotent multiplication on a field is zero. Corollary~\ref{a-mult} gives $h\in k^\times$ with $h'=a h$.

\paragraph{The remaining primitive.}
Now $v=u/h\in\B$ and $v'=b/h$ is algebraic. On a finite curve carrying $\eta=(b/h)\dd t$, use a common Puiseux parameter $s$ at the selected place. Outside finitely many primes the Laurent expansion of $\eta$ is $\dd\bar v$ after reduction. Hence $\mathcal C\eta=0$ on the reduced curve. More explicitly, one may include $s$ in the function field, so the nonzero field map to the residue Laurent series sends $\dd s$ to $\dd s$ and is injective on differentials. At good primes the map exists by reducing an integral algebraic Laurent branch, using a geometrically integral model. Cartier commutes with this separable expansion.

Apply the generalized Jacobian argument to $\eta$ with $\Ga$ in place of $\Gm$. For the corresponding invariant form $\lambda$, the graph is restricted since $\lambda(v_0^{[p]})=0$ and the additive group has zero restricted power. Its algebraization gives an algebraic primitive after finite extension, by projecting onto the additive coordinate. The difference from $v$ is a constant in $\kbar$. Thus $u\in k$, the desired contradiction.
\end{proof}

\paragraph{Two sharp distinctions.}
The analytic bound in $\B$ cannot be omitted. The divergent series $U(t)=\sum_{j\ge0} j!t^j$ satisfies $t^2 U'+(t-1)U=-1$ and has integral coefficients. It is transcendental since algebraic power series converge locally. The equation $y'=y+1/(1-t)$ is ordinary at zero. An algebraic particular solution would yield a rational one by normalized trace. A pole at $1$ gains an order under differentiation, and a regular germ cannot account for the simple pole on the right. Thus every rational initial value gives infinitely many denominator primes. This last fact also follows from \cite{EMS}. It gives no uniform bound for the valuations of $\sum_{j\ge0} j!$ in the different $\Q_p$.

\section{Translation subgroups of a forced system}\label{forcegrp}
In the next two sections $C=\kbar$ and $k=\overline{C(t)}$ inside
the Puiseux field $\Pu$ over $C$. Translate the independent variable
in \eqref{legintro} and denote it here by $t$, so that the parameter
at the mark is $x=t-a$. Write $U$ for the fundamental matrix of
the homogeneous Legendre equation in the coordinates $(f,f')$, with
$U(a)=I$.

The homogeneous system is the period system of the elliptic curve
$Y^2=X(X-1)(X-t)$. Indeed, putting $\omega=\dd X/Y$ and differentiating
at fixed $X$ gives
\[
 \partial_t\omega=\frac{\omega}{2(X-t)},\qquad
 \left(\partial_t\,t(1-t)\partial_t-\tfrac14\right)\omega
       =\dd_X\!\left(\frac{X(X-1)}{2(X-t)Y}\right).
\]
The two classes are independent. A combination involving the second
form has only one double pole, and a primitive would have just one
simple pole on a genus-one curve. A nonzero regular differential cannot
be exact either. Thus one may use these classes as a de Rham frame
(or use the dual system).
The group over $k$ is $\SL_2$. The Wronskian is a constant divided by
$t(1-t)$. At $0,1$ the indicial roots are both zero and the local
monodromies are nonidentity unipotents. Indeed two holomorphic solutions
there would have holomorphic Wronskian. At infinity the exponents are
both $1/2$, so the two unipotents have different fixed lines. Their
one-parameter Zariski closures generate $\SL_2$. Regular singular
monodromy density gives the assertion, which survives algebraic base
change since the group is connected.

Let $P_0$ be the Picard--Vessiot field over $k$ generated by $U$ and any
of the abelian matrices in the introduction, and set
$S=\Gal(P_0/k)$. This group is connected semisimple. Indeed the direct
sum comes from the product family on a common pointed curve, obtained
from the component of the fibre product of the parameter maps through
the marks and then shrinking. Connected algebraic monodromy of the
polarizable variation is semisimple by the theorem of the fixed part
and monodromy normality \cite{Andre}. Formation of the connected
differential group is compatible with extension of the algebraically
closed constants \cite{PV}. Here all normalized series have algebraic
coefficients. In particular the assertion over $\C$ detects the
assertion over $C$. Projection to the Legendre factor maps $S$ onto
$\SL_2$.

\begin{lem}[Detecting a missing translation]\label{row}
Adjoin to $P_0$ the columns $Y_i=(f_i,f_i')^{\mathsf T}$ of a finite
list of equations \eqref{legintro}, obtaining $M$. Then $G=\Gal(M/k)$
is perfect. If a closed proper subgroup $H$ of $G$ maps onto $S$, there
are $\lambda_i\in C$ and $c\in C^2$ for which
\[
                      \sum_i\lambda_iY_i+Uc
\]
is fixed by $H$ but not by $G$. Its first entry is transcendental over
$k$ and its right hand side in \eqref{legintro} is $\sum_i\lambda_i R_i$.
\end{lem}
\begin{proof}
Homogenize each forced system by a final constant coordinate. The
resulting fundamental matrices show that $M$ is Picard--Vessiot.
An element $g$ acts by
\[
        g(U)=U s(g),\qquad g(Y_i)=Y_i+U v_i(g),\qquad
          v_i(gh)=v_i(g)+s(g)v_i(h).
\]
The kernel $W$ over $P_0$ is a closed subgroup of a sum of copies of
the standard module $V=C^2$, hence a vector subspace. Conjugation on
it factors through $S$ acting by $s$. A lift of $-I$ acts by inversion,
so the commutators contain all of $W$. They map onto the perfect group
$S$, giving perfectness.

If $H$ surjects, $W'=W\cap H$ is a proper $S$-submodule of $W$.
Every submodule of $V^{\oplus l}$ is $V\otimes D$ for a subspace
$D\subset C^l$, by complete reducibility and Schur's lemma. Choose
a row $\lambda$ killing $W'$ but not $W$. The cocycle
$\sum\lambda_i v_i$ on $H$ descends to a regular cocycle on $S$.
This cocycle gives an extension of the trivial representation by $V$,
which splits by reductivity. Hence its value is $c-s(g)c$ for some $c$.
The displayed column is fixed by $H$ and moved by some element of $W$.
The second entry is the derivative of the first and $k$ is algebraically
closed, proving the last assertion.
\end{proof}

\section{An explicit bound for arbitrary Legendre forcing}\label{l-sharp38}

Write $A(t)=t(1-t)$, $\LL f=(A f')'-f/4$, and $x=t-a$. For a scalar solution we call $f_n=[x^n]f$ its $n$th coefficient. In this section an unramified observation is a Laurent series in $x$ and we count indices in $x$. Fixed shifts of the counting convention can be included in the additive constant.
\begin{thm}[Prime intervals for a single observation]\label{l-interval38}
For the list \eqref{legintro} let $s$ be the number of distinct finite poles in the union of the right hand sides, counted over $C$ and without multiplicities. Set $b=\max(1,s)$. For any fixed transcendental unramified observation $h$ algebraic over $k(f_i,f_i':1\le i\le l)$ there is a constant $c_h$ such that, uniformly for $X\ge 3$ and $1\le D\le X/\log X$,
\begin{equation}\label{l-sumbound}
 \sum_{\substack{X/D<p\le X\\ \nu_p(h)\le bp+c_h}}
                      \frac{\log p}{p}\ \ge\ \tfrac12\log D-O_h(1).
\end{equation}
In particular these primes have positive lower natural density relative to the primes, and lower logarithmic weight at least one half with weights $(\log p)/p$. For a Puiseux observation in $x^{1/e}$ replace $b$ by $eb$.

For a single transcendental solution one can take $c_h=1$. When its equation has no rational particular solution the test works on a common set of primes for every initial jet integral at the place being tested. One may count just the poles left after the reduction below.
\end{thm}

\begin{proof}We start with two local identities.
For odd $p$ put $m=(p-1)/2$ and
\[
                  H(t)=\sum_{j=0}^m\binom mj^2t^j\pmod p .
\]
The coefficient recurrence $(j+1)^2 H_{j+1}=(j+1/2)^2 H_j$ gives $\LL H=0$. We have $H(0)=1$ and $H(1)=(-1)^m$ in the residue field. A multiple root elsewhere would have multiplicity between $2$ and $m$, impossible by the lowest term of the equation. Work outside the finitely many primes of bad reduction of the fixed data.

For $\LL f=R$ the recurrence is
\begin{equation}\label{l-rec38}
 A(a)(n+1)(n+2)f_{n+2}+(1-2a)(n+1)^2f_{n+1}
                  -(n+\tfrac12)^2 f_n=R_n .
\end{equation}
It gives integrality below $p$ and integrality of $u=p f_p$ and $v=p f_{p+1}$. In the last step the term involving $f_p$ is multiplied by $p^2$. Use any integral polynomial lift of $H$ in
\begin{equation}\label{l-lag38}
              \big(A(Hf'-H'f)\big)'=HR-f\LL H .
\end{equation}
Taking coefficient $p-1$ and reducing gives
\begin{equation}\label{l-digit38}
          A(a)\big(H(a)v-H'(a)u\big)=[x^{p-1}]H(a+x)R(a+x).
\end{equation}
The term $\LL H$ is zero after reduction. Only $f_p,f_{p+1}$ can contribute on the left because of the outer factor $p$.

In the homogeneous case there is a full formula. With $W_0=A(a)(H(a)f_1-H'(a)f_0)$ one has
\begin{equation}\label{l-double38}
               (u,v)=\frac{W_0}{A(a)^p}\,(H(a),H'(a))\pmod p .
\end{equation}
To prove it, first take $a,f_0,f_1$ as indeterminates. Truncate $f$ below $p$ to $F$. By \eqref{l-rec38}, $\LL F$ starts in degree at least $p-2$ with coefficient $A(a)u$ modulo $p$. Thus $A(H F'-H' F)$ is $W_0-A(a)H(a)u x^{p-1}$ modulo $x^p$. The coefficient at $p-1$ of $(F/H)'$ vanishes. In the fraction $1/(A H^2)$ the residues at $0,1$ are $1,-1$, and the double poles at roots of $H$ have zero residue by $\LL H=0$. Hence its coefficient at $p-1$ is $A(a)^{-p}$, since a pure double pole contributes zero. Multiplication gives the first coordinate of \eqref{l-double38}. Differentiate it in the initial-data space by
\[
 \partial_a+f_1\partial_{f_0}
              +\frac{f_0/4-A'(a)f_1}{A(a)}\partial_{f_1}.
\]
In characteristic zero this derivation sends $p f_p$ to $(p+1)p f_{p+1}$ by re-centering the series. It commutes with reduction on the expressions in question by \eqref{l-rec38}. It kills $W_0$ modulo $p$ by \eqref{l-lag38}. This proves the second formula. The denominators in the resulting identity need only $A(a)\ne0$, so supersingular marks are included.

A homogeneous projective solution is the line of $(f,f')$ for a nonzero solution with algebraic jet. Normalize by either component nonzero at the mark. The vector has integral coefficients through $p-1$ and its degree-$p$ coefficient multiplied by $p$ reduces to $(u,v)$. Dividing by the pivot shows that the normalized line is integral through $p$ precisely when $(u,v)$ is parallel to $(f_0,f_1)$ modulo the place. By \eqref{l-double38} this is equivalent to $W_0=0$ modulo the place.

\subsection*{Removing rational particular solutions}
Modulo $\LL C(t)$ every rational $R$ has a unique representative
\begin{equation}\label{l-normal38}
          \sum_{c\in S}\left(\frac{\alpha_c}{t-c}
                                  +\frac{\beta_c}{(t-c)^2}\right),
       \qquad \beta_0=\beta_1=0 ,
\end{equation}
where each displayed pair is nonzero. At an ordinary finite pole of a trial solution, $\LL$ raises the order $j\ge1$ by two with leading multiplier $A(c)j(j+1)$. At $0,1$ it raises the order by one with multiplier $A'(c)j^2$. On polynomials it is triangular with diagonal $-(j+1/2)^2$ for $j\ge0$. Successive cancellation proves both assertions and introduces no new poles. In particular the subtracted rational function is regular at the ordinary mark and has integral Taylor coefficients at all sufficiently large primes.

If $S$ is empty we have a homogeneous problem after subtraction. Otherwise write $s_0=|S|$. Suppose a jet is integral through $s_0p+1$. In \eqref{l-lag38} applied to the reduced equation take coefficients $rp-1$ for $1\le r\le s_0$. The left side is zero in the residue field. The polynomial part of $HR$ has degree less than $p-1$, and pure double poles give zero at those indices. Thus
\[
        \sum_{c\in S}
        \frac{\alpha_c H(c)+\beta_c H'(c)}{(a-c)^{rp}}=0
                      \qquad(1\le r\le s_0),
\]
after removing the common sign. The scalars $(a-c)^{-p}$ are distinct and nonzero. The Vandermonde determinant forces
\begin{equation}\label{l-resid38}
              \alpha_c H(c)+\beta_c H'(c)=0\qquad(c\in S).
\end{equation}
This implication is independent of the initial jet.

\subsection*{The elliptic test}
At $0,1$ the residue in \eqref{l-resid38} cannot vanish. At any other $c$, the same test, with any fixed nonzero pair $(\alpha,\beta)$, is the exactness test on
\[
       E_c:\quad Y^2=X(X-1)(X-c),\qquad
       \eta=\alpha\frac{\dd X}Y+\beta\frac{\dd X}{2(X-c)Y}.
\]
Indeed relative to the separating variable $X$ the numerator over $Y^p$ for the first summand without its scalar is $(X(X-1)(X-c))^m$. Its only possible Cartier coefficient is at $X^{p-1}$, equal to $(-1)^m H(c)$. For the second, take the $c$-derivative of the polynomial numerator before specializing, using $-m=1/2$ in characteristic $p$. This gives $(-1)^m H'(c)$. Hence the form is nonexact after reduction precisely when the linear test is nonzero. In characteristic zero it is of the second kind and nonexact by the single-pole argument of Section~\ref{forcegrp}. This calculation also treats $W_0$ at $c=a$ for nonzero homogeneous initial data.

Lemma~\ref{l-elliptic38} below now gives \eqref{l-sumbound} for each single solution with nonzero reduced forcing by using any one of its remaining poles. If the reduced forcing vanishes, a transcendental solution has nonzero homogeneous part, so \eqref{l-double38} gives the same conclusion with cutoff $p+1$. For a homogeneous projective solution the test works through $p$. These arguments use only the displayed equations and the elliptic estimate.

\subsection*{From an observation to one test}
Let $F$ be the differential field generated by $h$ over $k$, algebraically closed inside $\Pu$ by taking its relative algebraic closure. Consider the Picard--Vessiot field $L$ over $k$ generated by a fundamental matrix of the homogeneous system and all the forced columns. The group after base change to $F$ is a proper subgroup of the original group. Indeed $h$ is transcendental over $k$ and algebraic over $L$, so the transcendence degree drops. Both groups are connected as their base fields are algebraically closed. If the new projection to $\mathrm{SL}_2$ is proper, it fixes a line and its normalized homogeneous projective solution belongs to $F$. Otherwise apply Lemma~\ref{row} to this subgroup with $P_0=k(U)$. This gives in $F$ a column not defined over $k$ solving an equation with right hand side $\sum_i\lambda_i R_i$. Its first coordinate cannot be algebraic, since the second is its derivative. 

The resulting single test belongs to the algebraic closure of a field generated by finitely many derivatives of $h$ and finitely many algebraic time functions. To recover the test through order $n$ in $x$ requires integrality of $h$ only through order $n+O_h(1)$, at all sufficiently large primes. Indeed use the simple-root recursion of Lemma~\ref{a-bounded} to finite order in a common power parameter, with one fixed shift for each operation. Differentiation in $x$ costs a fixed shift there as well. Converting indices back divides by the common ramification index. For $h$ counted in $x^{1/e}$ the cost is $en+O_h(1)$. This proves the finite-jet implication in Theorem~\ref{l-interval38}. To obtain positive lower natural density, fix $D$ so large that the right side of \eqref{l-sumbound} exceeds one. Each summand is at most $D\log X/X$. Taking instead $D=X/\log X$ proves the lower logarithmic weight assertion.

\end{proof}

For a single solution algebraicity here implies rationality. Indeed
the normalized trace of an algebraic solution to the rational function
field is a rational solution. The difference is an algebraic homogeneous
solution, necessarily zero by the $\SL_2$ computation. This proves the
alternative and the estimate of Theorem~\ref{B}. The next example gives
the assertions about sharpness and the simple pole.

\begin{exm}[Every prime in a progression]\label{l-even38}
Suppose the right hand side is $1/(t-c)$, for a rational $c\ne0,1,a$. For every sufficiently large $p\equiv1\bmod4$ the first failure occurs \emph{at $p$ or $p+1$}, with valuation $-1$. This last assertion needs no prime distribution estimate on elliptic curves. Indeed the trace $a_p=p+1-\#E_c(\F_p)$ is congruent to $(-1)^m H(c)$ by Euler's criterion and summation of powers. The three roots give
\[
           4\le\#E_c(\F_p)\le 2p-2,\qquad
                        4\mid\#E_c(\F_p),
\]
the divisibility coming from the full two-torsion. Therefore $|a_p|<p$ and $a_p\ne0$ if $p\equiv1\bmod4$. Now use \eqref{l-digit38} and \eqref{l-rec38}. If $E_c$ has no complex multiplication the same conclusion holds on a set of natural density one by Serre's trace-zero theorem \cite{SerreDensity}. For any fixed prime with $H(c)H(a)\ne0$, varying the jet by a homogeneous solution changes $u$ surjectively by \eqref{l-double38}. Thus even in this one-pole test one cannot discard $p+1$ uniformly in the jet.

For an example with the same jet at every prime take
\[
       a=\tfrac12,\qquad f_0=f_1=0,\qquad
                   R(t)=\frac1{t-3}-\frac1{t+2}.
\]
The solution is even in $x$ by uniqueness, so $f_p=0$. By the symmetry of $\LL$ and the polynomial recurrence, $H(1-t)=(-1)^m H(t)$. For $p\equiv1\bmod4$, $p>5$, the right side of \eqref{l-digit38} is $2H(3)/(a-3)^p\ne0$. Thus the first failure is exactly $p+1$ at each of these primes.

The factor one half in the moving bound cannot be increased for the precise first test with cutoff $p+1$. Take the homogeneous equation at $a=-1$ with jet $(0,1)$. There $H(-1)=0$ for $p\equiv3\bmod4$ by pairing terms of opposite indices, whereas $H(-1)\ne0$ for $p\equiv1\bmod4$ by the same point count. Formula \eqref{l-double38} gives exactly the latter primes of failure through $p+1$, up to finitely many primes. This does not decide the later coefficients at the other primes.
\end{exm}

\section{A determinant on a ruled surface}\label{l-ell38}
Here is the elliptic estimate used in Section~\ref{l-sharp38}. The half bound and the idea of using two different degrees come from the arithmetic estimates in \cite{Chen,AA}. In particular \cite[Theorem 1.1]{AA} already gives the elliptic line bound for $D\le X^{1/3}$. We give a direct argument for a primitive on a curve. It uses a contact estimate and bounds the cost of all higher prime powers together. This permits $D$ up to $X/\log X$.

\begin{lem}[Elliptic primitive]\label{l-elliptic38}
Let $E/C$ be an elliptic curve, $O\in E(C)$, and $\eta$ a nonexact rational differential with poles bounded by $2O$. For the rational primes $p$ at which $\eta$ is nonexact in the reduced function field at some place over $p$ one has
\[
          \sum_{\substack{X/D<p\le X\\\mathrm{nonexact}}}
                  \frac{\log p}{p}\ \ge\ \tfrac12\log D-O_{E,\eta}(1),
                 \qquad 1\le D\le X/\log X,\quad X\ge3 .
\]
\end{lem}

\begin{proof}
Use $O$ as origin. Choose a regular algebraic mark $P\ne O$ and a local parameter $q$ there. Let $Z$ be the local primitive of $\eta$ with $Z(P)=0$. Work over one number field throughout. We use polynomials in a variable $z$ evaluated on the graph $z=Z$. Two separate degrees will bound the vertical degree and the residual polar order on the base.

\paragraph{Compactification and contact.}
Choose a uniformizer $w$ at $O$. The residue is zero, so $\eta$ has a primitive with principal part $\gamma/w$, possibly zero. Use the fibre coordinate $z$ on $E\setminus\{O\}$ and $z_*=z-g$ around $O$, with $g$ rational of principal part $\gamma/w$ there. Such a $g$ exists by using a rational uniformizer with the same first jet on a small Zariski open. This translation defines a ruled surface with infinity section $J$ of self-intersection zero, since its normal transitions are one. Denote the fibre over $O$ by $F_O$. The lift of a nowhere vanishing invariant vector field on $E$ by $\dd z=\eta$ is regular on the surface. Near $O$ use $\dd z_*=\eta-\dd g$ and at infinity use the reciprocal coordinate.

For integers $k_0,d\ge1$, a nonzero section of $\mathcal O(k_0 J+d F_O)$ has contact at $(P,0)$ with the graph of order at most
\begin{equation}\label{l-contact38}
                                k_0+d+2k_0d .
\end{equation}
Indeed an irreducible component $B$ through this point cannot be invariant. A vertical component is transverse. An invariant nonvertical component other than $J$ would make $z$ a primitive on a finite cover of $E$ and the normalized trace would contradict nonexactness. Write the numerical class as $nJ+v F_O$ with $n,v\ge0$, given by intersections with a fibre and with $J$. These numbers are not both zero. Differentiating a local equation along the lift gives a nonzero section of $\mathcal O(B)|_B$, whose zeros have total degree $B^2=2nv$ with multiplicities. At a point of contact $j$ the local intersection length with the derivative is at least $j-1$. Indeed quotienting further by the local equation of the smooth formal graph leaves colength $j-1$ on that graph. This works also at singular points of $B$. Summing $1+2nv$ with multiplicities proves \eqref{l-contact38}, since the sums of $n,v$ are bounded by $k_0,d$. This proof uses only the numerical divisor basis of a projective line bundle over a curve.

\paragraph{Columns with bounded coefficients.}
Use a short Weierstrass equation $y^2=x^3+A_0x+B_0$ at $O$ and $w=x^{-1/2}$, with the sign chosen so $y=w^{-3}(1+A_0 w^4+B_0 w^6)^{1/2}$. Let $r_0=1$ and for $n\ge2$ choose functions regular off $O$ with
\[
                             r_n=w^{-n}+O(w^{-1}).
\]
For even $n$ take $x^{n/2}$. For odd $n$ multiply $y$ by the polynomial part in $x$ of $w^{3-n}(1+A_0 w^4+B_0 w^6)^{-1/2}$. These functions have integral polynomial coefficients outside a fixed finite set and size at most $\exp(Cn)$ at each remaining absolute value, with constants allowed to depend on the place. This follows from the binomial expansion, whose denominators involve only powers of two before specialization. The same bounds hold for the sum norm at a sufficiently small fixed radius $\rho$ of their Laurent expansions, more precisely
\[
                    \|r_n\|_\rho\le C\rho^{-n},\qquad
                  \|\textstyle\sum a_j w^j\|_\rho=\sum|a_j|\rho^j.
\]
Indeed the truncated inverse square root has bounded norm there, as does the square root. Use the maximum norm for series at finite places. In these norms the operator
\[
                       L_d(h)=\sum_{n>d}[w^{-n}]h\,r_n
\]
on meromorphic germs is bounded independently of $d$.

Take $0\le i\le k_0$, $j\in\{0,2,3,\ldots,d\}$, interpreting the latter set as $\{0\}$ if $d=1$. Start with $h_i=r_j$ and set, for descending $\ell<i$,
\[
                  h_\ell=-L_d\left(\sum_{b>\ell}^i
                         \binom b\ell h_b(\gamma/w)^{b-\ell}\right).
\]
Then $F_{ij}=\sum_{\ell=0}^i h_\ell z^\ell$ has poles bounded by $k_0J+dF_O$. Indeed its coefficients after substituting $z=z_*+\gamma/w$ have order at least $-d$ at $O$. Changing the shift by a regular term preserves the bound. The $(k_0+1)d$ sections are independent by their leading terms. All their polynomial coefficients in $x,y,z$ are integral outside fixed primes.

We record the size estimate explicitly. At an infinite place induction gives
\[
              \|h_\ell\|_\rho\le C\rho^{-j}\frac{i!}{\ell!} B^{i-\ell}
\]
by taking $B$ so large that $\|L_d\|\sum_{m\ge1}(|\gamma|/(\rho B))^m/m!\le1$. At fixed finite places use $|\binom b\ell|\le1$ and the maximum norm, omitting the factorial ratio. All pole orders are at most $j+i-\ell$ by the recursion. Converting back to polynomials via the $r_n$ bounds costs at most another $\exp(C(d+k_0))$. Thus the logarithmic sizes at archimedean places are $O(d+k_0\log(k_0+1))$, and at each fixed exceptional finite place $O(d+k_0)$.

\paragraph{Rows and the complex estimate.}
For $X$ large set $k_0=\lfloor D\rfloor$, $d=\lfloor X/(6k_0)\rfloor$ and $N=(k_0+1)d$. Thus $N\asymp X$, $k_0\log X=O(X)$ and \eqref{l-contact38} is at most $X$. Evaluate the columns at the graph in $q$ and keep coefficient rows in increasing order whenever they increase the rank. We get a nonzero determinant $\Delta$ with indices $0\le n_1<\ldots<n_N\le X$. Put $L=\sum n_i\asymp X^2$. Multiplying every series by the same unit of constant term one leaves this determinant unchanged, since every earlier skipped row was dependent on earlier retained rows. Changing the local parameter multiplies it by the first-order scaling to the power $L$.

In a complex uniformizing coordinate $u$ centered over $P$, the pullback of $Z$ is meromorphic on the plane, by the zero residues. It has at worst simple poles over $O$ and changes by constants under lattice shifts. Off fixed small discs around those lifts it is $O(1+|u|)$, and the Weierstrass coordinates are bounded. Take an entire function $\sigma$ with simple zeros at the lifts of $O$, normalized at $u=0$ to one, with growth $\exp(C(1+|u|^2))$. A translated Weierstrass sigma function has this bound by its quasi-periodicity. Then $\sigma^d F_{ij}(u,Z(u))$ is entire. On a disc of radius $R\ge1$ its logarithmic maximum is at most
\[
          C\big(d(1+R^2)+ k_0\log(k_0+1)+k_0\log(2+R)\big).
\]
Use the bound off the small discs and the maximum principle on those meeting the large disc. At $R=\sqrt D$ this is $O(X)$. Cauchy's estimate and the parameter and unit rules give at every infinite place
\begin{equation}\label{l-complex38}
                    \log|\Delta|\le-\tfrac12 L\log D+O(L).
\end{equation}
The $N!$ terms cost only $O(N\log N)$ in logarithms.

\paragraph{Finite places.}
At good places the series for $x,y$ at $P$ are integral in $q$. The $n$th coefficient of $Z$ for $n\ge1$ has denominator dividing $n$ locally. If the reduction of $\eta$ is exact, every coefficient of index $n-1$ of $\eta/\dd q$ with $p\mid n$ vanishes after reduction, by formal differentiation in the residue field. In a monomial of vertical degree at most $k_0$ contributing to row $n$ there are at most $\min(k_0,n/p^a)$ indices of primitive factors divisible by $p^a$. Thus a bound for the row's denominator valuation is
\[
       {\bf 1}_{\mathrm{nonexact\ at\ some\ place}}\min(k_0,n/p)
                    +\sum_{a\ge2}\min(k_0,n/p^a).
\]
Use unramified places with $v_p(p)=1$, discarding the fixed ramified primes. The last sum costs $O(n)$ in total logarithms since $\sum_p\log p/(p(p-1))<\infty$. For $p\le X/D$ the first term costs $O(k_0 X/D)=O(X)$ per row by Chebyshev's bound. For $X/D<p\le X$ use $n/p$ at the failing primes. At fixed exceptional places the row costs $O(n+d+k_0)$ by local convergence and the coefficient bounds above. Consequently an integer clearing the determinant has logarithm at most
\[
                 L\sum_{\substack{X/D<p\le X\\\mathrm{nonexact}}}
                              \frac{\log p}{p}+O(L).
\]
One can round up after summing the bounds over rows at a prime, at total cost $O(X)$. The product formula for the nonzero determinant and \eqref{l-complex38} prove the lemma.
\end{proof}

\section{Adjoining periods and forced columns}\label{joint}
We return to the original parameter $t$ at zero. Write $D_0=k(x)$
for the field of an ordinary state as in Theorem~\ref{A}, with
$k=\Kalg$. Work first in the Puiseux field over $\kbar$. The argument
with the polynomial vector field in Lemma~\ref{a-bounded} applies
coordinate by coordinate over the field of definition and after every
complex embedding. Thus $D_0\subset\B$.

\begin{prop}\label{combined}
With the notation of Section~\ref{forcegrp}, allowing the omission of
the Legendre systems, the fields $D_0,M$ are linearly disjoint over $k$.
Moreover $D_0 M/k$ is affine-free. The two conclusions hold also over
$k_\C$ with $D_0,M$ replaced by $k_\C(x),\aux$, respectively.
\end{prop}
\begin{proof}
We use the arithmetic independence theorem
\cite[Theorem 1.2]{AA} in the following form. For a normalized abelian
period matrix at an ordinary algebraic mark, if a tuple of number-field
series and its derivatives lower the transcendence degree of the matrix
over the algebraic functions, a coefficient of the tuple is nonintegral
at some place above $p$ by degree $Cp$ on a set of rational primes of
positive lower natural density. The parameter is \'etale at the mark.
For the application it suffices to take a finite tuple of ordinary
coordinates. Passing from the function field of the curve to $k$
preserves transcendence degrees, and an algebraic change of frame
does not affect the comparison. A finite list is treated by the product
family of Section~\ref{forcegrp}. Consequently
\[
        \trdeg_{D_0}D_0P_0=\trdeg_k P_0 .
\]
Indeed the hypothesized denominators would contradict integrality
of $x$ outside finitely many primes. The differential field generated
by $x$ over $k$ is $D_0$ since the state satisfies a rational system.

The closed group $\Gal(D_0P_0/D_0)$ is therefore all of $S$, by
dimension and connectedness. By restriction the subgroup
$H=\Gal(D_0M/D_0)$ of $G$ maps onto $S$. If there are no forced
columns this is already the whole group. Otherwise a proper subgroup
would give, by Lemma~\ref{row} and the fixed field theorem, a
transcendental forced solution in $D_0$. Its algebraic initial jet
and rational forcing satisfy the hypotheses of
Theorem~\ref{l-interval38}. A series in $\B$ cannot have the
denominators in \eqref{l-sumbound}. Thus $H=G$ in all cases, and
$\trdeg_{D_0}D_0M=\trdeg_k M$. This gives linear disjointness.
Indeed a finitely generated domain over the algebraically closed $k$
with fraction field $M$ stays integral over $D_0$, and any nonzero
kernel of the multiplication map would lower the dimension.

Suppose $u\in D_0M$ solves $u'=\alpha u+\beta$ over $k$.
All differences $g(u)-u$ solve the same homogeneous scalar equation,
and hence span a space of dimension at most one over the constants.
If this space is nonzero the action on it and the affine translates
of $u$ gives a homomorphism to the solvable affine group of the line.
It is trivial because $G$ is perfect by Lemma~\ref{row}, or is
semisimple connected in the unforced case. Thus $u\in D_0$.
Theorem~\ref{a-affth} gives $u\in k$.

Finally adjoining finitely many constants is a tower of primitives
of zero. Lemma~\ref{a-abstract} applied to $D_0M/k$ gives disjointness
from the algebraic closure of that tower and preserves the affine
condition after this base change. Take the directed union over the
finite sets of constants in $\C$. The resulting base is $k_\C$.
Disjointness of $D_0,M$ persists because the map from their tensor
product to $D_0M$ stays injective on extending scalars and localizing.
\end{proof}

\section{Ordinary trajectories and rational constant terms}\label{d-base}
In this and the following section $k=k_\C$. The auxiliary points,
vector fields and coefficients can be complex.

In local variables $\bu$ centered at zero, let $\MC$ consist of functions
\begin{equation}\label{d-ct}
 B(\bu)=\CT_{\bz}\frac{P(\bu,\bz)}{Q(\bu,\bz)},\qquad
 Q(\mathbf 0,\bz)\in \C[\bz],\qquad Q(\mathbf 0,\mathbf 0)\ne0 ,
\end{equation}
where $P,Q$ are polynomials in $\bu$ and Laurent polynomials in the $d$ auxiliary variables $\bz$. We allow $d=0$. For the condition on $Q$ we first set $\bu=0$, then evaluate the resulting polynomial at zero. The constant term means the integral over a product of small positively oriented circles, divided by $(2\pi i)^d$, with logarithmic volume form $\bigwedge_{j=1}^d \dd z_j/z_j$. Fix the radii before letting $\bu$ tend to zero. For all sufficiently small $\bu$ the integral is holomorphic, and its germ is independent of sufficiently small fixed radii, by comparing the coefficients in $\bu$.

This is a ring. Use disjoint sets of auxiliary variables for a sum or product. It is closed under partial differentiation and substitution of rational germs regular at zero with zero constant terms, by differentiating under the integral or clearing unit denominators. An equal-index diagonal is obtained by using
\[
             R\left(t/(z_1\cdots z_d),z_1,\ldots,z_d\right).
\]

We recall the geometric inputs to the argument. For a rational
diagonal use the solution space of its minimal homogeneous linear
operator. Algebraicity is equivalent to all Jordan blocks at the
eigenvalue $1$ of the loop at zero having size at most one
\cite[Theorem 1.1]{AD}. In particular a diagonal with an ordinary
nonlinear realization is algebraic \cite[Corollary 1.3]{AD}. For
relations with variable coefficients we use the following version
of \cite[Theorem 6.1]{AD}.

\begin{thm}[Restriction to an ordinary trajectory]\label{d-restrict}
Let $X$ be a smooth irreducible complex algebraic variety near $o$, with a regular vector field $D$ and a regular time coordinate $t$ satisfying $Dt=1$, $t(o)=0$. Let $\gamma$ be its trajectory through $o$, assumed Zariski dense in $X$. In \eqref{d-ct} one may use coefficients regular algebraic functions on $X$ near $o$ and test the condition on $Q$ at $o$. For every resulting germ $B$,
\[
                         B(\gamma(t))=0\quad\Longrightarrow\quad
                         B=0\ \text{as a germ on }X .
\]
\end{thm}

\subsection*{The marked column}\label{d-torus}
For clarity we specify the further monodromy input, including the
representation on which it is used. Over the smooth locus of the
parameter, take the family $U$ in the algebraic torus obtained by
deleting $Q=0$. Use the dual of its degree-$d$ cohomology, with the
Tate normalization of the integration pairing. This is a regular
singular system. The integration torus determines a flat vector $v$
near zero. In the effective variation of mixed Hodge structure obtained
by the normalization it has limiting type $(0,0)$
\cite[Lemma 3.1]{AD}. The assertion also holds for the direct sum
with the tuple of these vectors. In the connected monodromy group
$G$ let $H$ be the closed normal subgroup generated by a unipotent
power of local monodromy. The orbit identity of
\cite[Theorem 5.1]{AD} is
\[
                               Hv=Gv .
\]
This assertion concerns the orbit of the marked vector. We shall
need to track the action on the rest of a fundamental matrix as well.

\begin{lem}[Closure of a state]\label{d-smooth}
Take a finite combined ordinary system and the Zariski closure $X$ of its marked solution in time and state space. In the domain of regularity of the system, the field is tangent to $X$ and the marked point is smooth on $X$.
\end{lem}
\begin{proof}
The closure is irreducible since evaluation in the ring of germs has prime kernel. The vanishing ideal is preserved by $D$ by differentiation. Locally, a finite column of ideal generators $g$ then satisfies $Dg=Cg$ with regular coefficients. Uniqueness in the resulting linear system shows that local flow maps in both directions preserve $X$. They preserve its singular locus as well. If the marked point were singular, a whole subarc would be singular, contradicting density and generic smoothness.
\end{proof}
\subsection*{Algebraic coefficients and variation of the initial state}

We use two elementary observations several times. First, a finite list of elements of $k$ can, after $t=s^e$, be represented by rational expressions in the states of a combined ordinary system in $s$. Indeed multiply away any initial poles. For each algebraic power series $b(s)$ let $P(s,Y)$ be a polynomial equation for it with $P_Y(s,b)$ of finite order $r$. Write $b=p(s)+s^m w$ with $m>r$ and $\deg p<m$. After division by $s^{m+r}$ the substituted polynomial has coefficients regular at zero, with a nonzero linear coefficient and all higher coefficients zero at zero. The constant coefficient is regular because $w$ is a power series solution. Implicit differentiation gives an ordinary rational equation for $w$. The original ordinary coordinates composed with $s^e$ remain ordinary, by the chain rule. The derivations $\partial_s$ and $\partial_t$ differ by a nonzero rational factor off the origin.

Second, let $B=k(x)$ for any finite ordinary state $x$, allowing the state itself to be ordinary in a power parameter. Realize finitely many specified members of $B$ as rational functions on the resulting smooth state closure $X$ after such a substitution. Denote the relative algebraic closure of $\C(s)$ in $\C(X)$ by $K$. This is finite over $\C(s)$, and the selected germ embeds it in $k$. Shrinking away from the mark if necessary, the map to the smooth curve of $K$ has geometrically integral general fibres, by regularity of $\C(X)/K$. In particular all algebraic coefficient states are constant on each such fibre.

\begin{lem}[Independent evaluations]\label{d-evaluations}
If $b_1,\ldots,b_n\in B$ are linearly independent over $k$, one can choose $n$ nearby solutions of the combined ordinary system on $X$ such that the matrix of evaluations of the $b_i$ on them has nonzero determinant as a meromorphic germ. All algebraic coefficient states in the construction can be kept on the prescribed branches.
\end{lem}
\begin{proof}
The $b_i$ are independent over $K$. On the $n$-fold product of the generic fibre the evaluation determinant is nonzero. This follows by extending scalars to an algebraic closure of $K$ and choosing successive points whose evaluation vectors increase the rank. Independence persists by geometric integrality. The same nonvanishing holds on an open of general fibres, by spreading out and constructibility. At a general time sufficiently near zero, take the transverse slice of a flow box through the marked trajectory. Near that point the finite curve over the time line is \'etale, so the slice lies in the prescribed branch and is analytically open in that fibre. It is therefore Zariski dense. We can choose the $n$ evaluation points there, avoiding poles. The corresponding flow lines go back to time zero in the same box. Algebraic functions on the curve agree along them by local uniqueness on the selected sheet and continuation. Rational observations give meromorphic germs since their denominators are nonzero at the selected time. The determinant is nonzero there.
\end{proof}

\begin{prop}[Linear disjointness without arithmetic]\label{d-indep}
For any such $B$, the fields $B$ and $L$ are linearly disjoint over $k$. This holds also for the algebraic closure of $L$ in the Puiseux field.
\end{prop}
\begin{proof}
If $\sum a_i b_i=0$ with $a_i\in L$ and $b_i$ independent as in Lemma~\ref{d-evaluations}, take all needed algebraic coefficients in the combined state. Clear common denominators. Each univariate integral at $s^e$ has the form \eqref{d-ct} on $X$ since $s$ vanishes at the mark. Theorem~\ref{d-restrict} gives the cleared identity on a neighborhood in $X$. Apply Lemma~\ref{d-evaluations}, choosing general times away from zeros of the cleared denominators. The $a_i$ are identical on all selected branches. The invertible matrix gives $a_i=0$ for all $i$. Finally $B/k$ is regular, so after disjoint scalar extension $BL/L$ is regular. It stays disjoint from an algebraic closure of $L$ over $L$, proving the last assertion.
\end{proof}
\section{Monodromy after adjoining an ordinary state}\label{d-change}

We give the details needed for affine towers. The first goal is a statement about a \emph{full} fundamental matrix, even though only one of its columns is marked. Work initially in meromorphic germs on a simply connected sector at zero, allowing logarithms. The constants are $\C$. Take finitely many univariate integrals \eqref{d-ct} and the direct sum of their connections as in Section~\ref{d-base}. Use $Y$ for a fundamental matrix in algebraic de Rham coordinates, with columns indexed by a Betti basis. Let $v$ be the tuple of distinguished vectors in the direct sum. Write
\[
          P=k(Y),\qquad E_0=k(Yv),\qquad E=\overline{E_0}.
\]
The algebraic closure in this formula can be taken in convergent Puiseux germs. Indeed $E_0\subset L$. To check this for whole columns, use affineness of the fibres $U$ in Section~\ref{d-base}. Over $\C(t)$ top de Rham cohomology is represented by global forms with Laurent polynomial numerators and powers of $Q$ in the denominator, times logarithmic volume. After clearing rational functions of $t$ these give integrals of the allowed form. Conversely the selected integrals belong to $E_0$ by their algebraic de Rham pairings.

By regular singular monodromy density and Picard--Vessiot theory \cite{PV}, $\operatorname{Gal}(P/k)$ acts by $Y\mapsto Yg$ for $g$ in the connected algebraic monodromy group $G$. Here $\operatorname{Gal}$ denotes differential automorphisms. Passing from $\C(t)$ to $k$ removes the finite component group, since the algebraic part of a Picard--Vessiot field is the fixed field of the identity component. Let $T$ be a unipotent power of the loop at zero and $H$ its closed normal closure in $G$. The orbit identity of \cite[Theorem 5.1]{AD} gives $Hv=Gv$.

\begin{lem}[The subgroup retained over an ordinary state]\label{d-retained}
For every field $B=k(x)$ as in Proposition~\ref{d-indep},
\[
                  H\ \subset\ \operatorname{Gal}(PB/B)\ \subset\ G
\]
under restriction to $P$.
\end{lem}
\begin{proof}
Take a polynomial relation on $Y$ over $B$, allowing a power of $\det(Y)^{-1}$ or clearing it. Realize all its coefficients on a state closure $X$ after $t=s^e$ as in Section~\ref{d-base}. Use the pullback connection over an open $S$ in $X$. Its connected monodromy group is still $G$. Indeed a dominant map to a curve has a generically finite dominant restriction to an algebraic curve, for instance by taking a closed point of the generic fibre and closing it up. On smaller opens of the curves this map is finite \'etale, so the image of the fundamental group has finite index. Deleting extra points on the base curve surjects on its original fundamental group. This also accounts for the power substitution. We take base points on the marked arc with the agreed flat identification. The loop in the flow box gives a positive power of $T$ after taking a common multiple.

The polynomial relation is linear on a direct sum of tensor powers of copies of the connection, using as flat vector the appropriate tensors of the full frame. Apply the nearby-loop and conjugation paragraphs of \cite[proof of Proposition 6.3]{AD} to the space of rational relations on this vector. Those paragraphs require no equality of orbits. They show that the relation subspace along the arc is preserved under all $G$-conjugates of the power of $T$ in the tensor representation. Thus every relation still holds on $Yh$ for $h\in H$. This argument applies to each finite relation, even if the integer $e$ depends on it. The inverse substitution uses $h^{-1}$, and the substitution respects the differential equation. This gives the claimed automorphisms over $B$.
\end{proof}

We need a consequence concerning differential ideals. Let $Z$ be the affine locus over $k$ of $y=Yv$, so that $k(Z)=E_0$. The equation $Y'=A Y$ equips the coordinate ring of $Z$ with a derivation extending that on $k$ and satisfying $y'=Ay$.

\begin{lem}[The open orbit]\label{d-openorbit}
There is a nonempty open $Z^\circ\subset Z$ over $k$ such that $Z^\circ_B$ has no nonempty proper closed subvariety whose ideal is preserved by the derivation.
\end{lem}
\begin{proof}
Over $P$ the change $y=Yz$ identifies $Z_P$ with the closure of $Gv$, with $z'=0$. Indeed the transformed locus contains all $gv$ by the automorphisms. Conversely $Y\overline{Gv}$ is defined over $k$ because its defining ideal is stable under the Picard--Vessiot group. For descent one can take the unique reduced row echelon basis of the relations of each bounded degree. Its entries belong to the fixed field. The descended locus contains $Yv$, proving the reverse inclusion. The boundary of the orbit descends by the same argument. Its complement gives $Z^\circ$.

Extend a proposed invariant subvariety to $PB$ and take its closure in the affine orbit closure in the $z$ coordinates. Its ideal is stable under differentiation of coefficients. Indeed the equation of the derivative of a vanishing function holds first on the invariant open part, hence on its closure. The ideal is defined over $\C$. In each bounded degree the pivot entries in a reduced row echelon basis have derivative zero, so the derivative of each row is in the subspace with zero pivot coordinates and hence is zero. The constants of $PB$ are $\C$. This constant closed set intersected with $Gv$ is stable under $\operatorname{Gal}(PB/B)$ acting in the horizontal frame. By Lemma~\ref{d-retained} it is $H$-stable. Since $Hv=Gv$ and $H$ is normal, this action is transitive. The intersection is empty or the full orbit, as required.
\end{proof}

\section{Descending an affine equation through the period field}\label{d-poles}

\begin{prop}\label{d-moving}
Let $B,E$ be as in Section~\ref{d-change}. Suppose
\[
                 u\in BE\setminus E,\qquad u'=a u+b,\qquad a,b\in E .
\]
There exist $h\in B\setminus k$ and $\alpha,\beta\in k$ with $h'=\alpha h+\beta$.
\end{prop}
\begin{proof}
By Proposition~\ref{d-indep}, $B$ and $E$ are linearly disjoint over $k$. Choose a finite extension $E_1/E_0$ in $E$ containing $a,b$ and all coefficients needed to write $u\in BE_1$. Normalize a normal projective compactification of $Z$ (normalizing $Z$ too if necessary) in $E_1$, and write $W$ for the resulting normal projective model. Over a smaller dense open of $Z^\circ$ the morphism is finite \'etale and $a,b$ are regular upstairs. The derivation is regular there by the \'etale lifting property. This open and its complement are defined over $k$. Write $W_B$ for scalar extension, which is normal and integral in characteristic zero since $k$ is algebraically closed. Its function field identifies with $BE_1$.

\paragraph{Poles.}
A prime divisor of $W_B$ which is not the extension of a divisor over $k$ cannot be contained in any fixed proper closed subset defined over $k$. Indeed each irreducible component of that subset stays irreducible. Suppose $u$ had a pole on such a divisor. At its generic point write $u=q^{-m}w$ in a discrete valuation ring, with $m>0$, $q$ a uniformizer and $w$ a unit. Multiplying the affine equation by $q^{m+1}$ and reducing modulo $q$ gives
\[
                          -m w\,Dq=0\pmod q .
\]
Thus the divisor is invariant. Its image under the finite map on the chosen open is a divisor, and the closure of this image in $Z^\circ_B$ is invariant. In detail the contraction of its prime ideal at the generic point is preserved by $D$, and the derivation is regular throughout $Z^\circ_B$. A regular function vanishing generically along the divisor vanishes on the closure. This contradicts Lemma~\ref{d-openorbit}. If $\dim Z=0$, then $E=k$ and the result is immediate.

\paragraph{Separation of the variables.}
All poles are therefore supported on finitely many fixed divisors. Bound their multiplicities by an effective Cartier divisor over $k$, using powers of hypersurfaces through the respective prime divisors in a projective embedding. Normality and the codimension-one criterion for sections put $u$ in the scalar extension of its finite-dimensional space of global sections, since global sections commute with field extension. In particular $u$ belongs to $B\otimes_k E_1$, without mixed denominators. We can write
\[
                    u=e_0+h^{\mathsf T}e,\qquad
                    h=(h_i)_{1\le i\le m},\quad e=(e_i)_{1\le i\le m}
\]
with $m\ge1$, $1,h_1,\ldots,h_m$ independent over $k$ in $B$ and $e_1,\ldots,e_m$ independent over $k$ in $E_1$. Take a minimal tensor expression modulo $k\cdot1$ in the first factor. Differentiating and projecting the first factor modulo the span of $1,h_i$ shows that all $h_i'$ belong to this span. Comparing coefficients of $h_i$ now gives
\begin{equation}\label{d-coupled}
             h'=C h+c,\qquad e'=a e-C^{\mathsf T}e,
             \qquad C\in\Mat_m(k),\quad c\in k^m .
\end{equation}

\paragraph{Removing a possible higher rank.}
Realize $h,C,c$ on a state closure after a power substitution. The first identity of \eqref{d-coupled} holds as a rational identity there by density. Apply Lemma~\ref{d-evaluations} to $1,h_1,\ldots,h_m$, including all algebraic coefficients in the state. The $m+1$ nearby evaluations of $h$ solve the same inhomogeneous system. Subtract the first column from each of the others. Their differences give an invertible meromorphic matrix $U$ with $U'=CU$, where primes still mean differentiation in $t$. Its entries lie in a field $B'$ of finitely many ordinary states in a common power parameter. No integrality of these other states is needed.

Now $(U^{\mathsf T}e)'=a(U^{\mathsf T}e)$. Its entries are constant multiples of one nonzero entry since all are meromorphic Puiseux germs. Consequently $e_i/e_j\in B'$ whenever $e_j\ne0$. Each ratio is also in $E$, so Proposition~\ref{d-indep} applied to $B'$ places it in $k$. Independence forces $m=1$. The first equation of \eqref{d-coupled} is the promised nontrivial affine equation over $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Set $D=k(x)$ and $B=D\aux$. This field is of the form used in
Proposition~\ref{d-indep}. To see this for the abelian matrices,
write the connection in a regular algebraic frame at the chosen
point. Adjoin the finitely many algebraic coefficient germs by the
construction preceding Lemma~\ref{d-evaluations}. Any removable
quotient at the mark can be treated as a single algebraic germ first.
The linear equation for the frame is now an ordinary system. The forced
systems are ordinary directly. Proposition~\ref{combined} gives the
affine condition on $B/k$.

Let $\overline L$ be the algebraic closure of $L$ in the convergent
Puiseux field. It is the directed union of the fields $E$ of
Section~\ref{d-change}, by the description of whole columns there.
By Proposition~\ref{d-indep}, $B$ and $\overline L$ are linearly
disjoint. Moreover $B\overline L/\overline L$ is affine-free. Indeed
an alleged counterexample would be defined over one such $E$, and
Proposition~\ref{d-moving} would violate the affine condition on $B/k$.

In an algebraic closure of the common differential overfield we can
therefore apply Lemma~\ref{a-abstract} over $\overline L$ to the
tower obtained from $T$ by scalar extension. This proves that $B$
and $T$ are linearly disjoint over $k$. Here one may extend the
embedding of $L$ to its algebraic closure fixing $BL$, by regularity.
As $D$ and $\aux$ are linearly disjoint over $k$, the multiplication
map
\[
              D\otimes_k\aux\otimes_k T\longrightarrow B T
\]
is injective. Localizing gives the asserted disjointness of $D$ and
$\aux T$. If $f$ were transcendental over $k$, its powers would remain
linearly independent over $\aux T$. Finally a polynomial relation over
$\C(t)$ on a rational series descends to $\Q(t)$ by linear algebra.
For bounded degrees it is a system of linear equations with rational
entries and finitely many unknowns, whose rank is detected by a finite
minor.
\end{proof}

\panel{II}{Siegel \texorpdfstring{$E$}{E}-functions at centered arguments}

\section{Admissible coefficients and prime intervals}\label{e-intro}

A classical $E$-function is an entire function
\[
                         f(z)=\sum_{n\ge0}a_n\frac{z^n}{n!}
\]
annihilated by a nonzero linear differential operator over $\Qa(z)$, with $a_n$ in a number field, all conjugates of $a_n$ at most $C^{n+1}$ in modulus and a common positive integer denominator of $a_0,\ldots,a_n$ at most $C^{n+1}$ for some $C$. We use this exponential version of the definition throughout. A $G$-function uses the same conditions on the coefficients of the ordinary series $\sum a_n z^n$.

For a tuple $Y$ of Laurent series at $t=0$ fix a finite type $\Z$-subalgebra $R\subset\C$ with all coefficients in $R_\Q=R\otimes\Q$. Write $\nu_p(Y)$ for the first exponent with a coefficient outside $R_{(p)}=R\otimes\Z_{(p)}$, or infinity if there is none. For Puiseux series we measure exponents in $t$, allowing fractions with one fixed denominator. We say $Y$ is \emph{admissible} if on some such model
\[
                               \nu_p(Y)/p\longrightarrow\infty.
\]
This is the prefix condition in ordinary coordinates for the difficult implication of \cite[Conjecture 2.3.1]{LL}. We always use the specified mark.

To see the match with \cite[Definition 2.2.5 and Remark 2.2.6]{LL}, a term with denominator supported at $p$ in the defining generators starts beyond $g(p)$, and completion preserves every fixed prefix. Conversely, for ordinary power series put $g(p)=\min(p^2,\lfloor(\nu_p-1)/2\rfloor)$ after adjoining constant terms, using $p^2$ at infinity. Split each rational denominator by integer partial fractions. A $p$-part at degree $l$ can be kept with $g(p)+1$ powers of the variable, leaving at least $\lfloor l/2\rfloor$ ordinary powers since $l\ge2g(p)+1$. The sum converges in the indicated completion. The same argument works in total degree. Fixed changes of ordinary graph coordinates with invertible linear part preserve the prefix property by formal inversion after a fixed localization.

\begin{thm}[Several centered arguments]\label{e-main}
Let $f_1,\ldots,f_s$ be $E$-functions and let $\phi_i$ be algebraic Puiseux germs over $\C(t)$ of positive order. An admissible Puiseux series algebraic over
\[
                    \C(t)\big(f_1(\phi_1),\ldots,f_s(\phi_s)\big)
\]
is algebraic over $\C(t)$. The same holds after adjoining derivatives of the functions, rational powers of the arguments, and formal logarithms of the arguments. In the last case the tested series must still be a Puiseux series.
\end{thm}

There is also a quantitative assertion. For a fixed tuple or series $Y$ put
\begin{equation}\label{e-window}
    W_Y(X)=
       \sum_{\substack{\sqrt X<p\le X\\\nu_p(Y)>X}}\frac{\log p}{p}.
\end{equation}
\begin{thm}[Prime intervals]\label{e-density}
If a series $Y$ as in Theorem~\ref{e-main}, without the admissibility hypothesis, is transcendental over $\C(t)$, then on every fixed model
\begin{equation}\label{e-quant}
                        W_Y(X)=O_Y(1).
\end{equation}
In particular for some fixed $M$ a positive lower natural proportion of rational primes have a denominator through $Mp$. As $M\to\infty$ the upper logarithmic weight of primes passing through $Mp$, normalized by $\log X$ up to $X$, is $O_Y(1/\log M)$.
\end{thm}

\paragraph{The scalar input.}
Here is a special case of the main mechanism. If $f\ne0$ is an $E$-function and $f'/f$ is admissible, then
\[
                         f(z)=P(z)e^{\alpha z},\qquad
                       P\in\Qa[z],\quad\alpha\in\Qa .
\]
The point of this criterion is that a projective solution gives a logarithmic derivative by the linear equation, without any integrality assumption on the scale of its lift.
\section{The coefficient field for a set of primes}\label{e-models}
We use a sequence of finite prime sets $S_i$ with real scales $X_i\to\infty$ satisfying
\begin{equation}\label{e-heavy}
  \sqrt{X_i}<p\le X_i\quad(p\in S_i),\qquad
  \max_{p\in S_i} p/X_i\longrightarrow0,\qquad
  \sum_{p\in S_i}\frac{\log p}{p}\longrightarrow\infty .
\end{equation}
Removing a set with convergent sum of $(\log p)/p$ preserves these conditions. One can take a subsequence and disjoint intervals. The upper bound $X_i<p^2$ will be used for exponential integration.

Let $\Pu=\bigcup_b\C((t^{1/b}))$ and $\Om=\Pu(\ell)$ where $\ell$ is an indeterminate with $\ell'=1/t$. Let $A$ denote the algebraic closure of $\C(t)$ in $\Pu$. Let $B$ consist of Puiseux germs on a finite type model with $\nu_p\ge c X_i$ for some fixed $c>0$ and every $p\in S_i$ for all sufficiently large $i$, and set $B_0=B\cap\C((t))$. Call this the prefix condition for the sequence. It implies integrality through every fixed multiple of $p$ eventually on these sets. Both $\Pu$ and $A$ are algebraically closed by Newton--Puiseux. The constants of $\Om$ are $\C$. Indeed there is no primitive of $1/t$ in $\Pu$, by the coefficient of $t^{-1}$. In a rational function of $\ell$ killed by differentiation a finite pole would give such a primitive by comparison at the highest pole. A polynomial of positive degree would give one by comparison at the first two powers.

\begin{lem}\label{e-modellemma}
The fields $B,B_0$ are differential fields, $A\subset B$ and $B$ is algebraically closed. The field $B$ is algebraic over $B_0$. A centered algebraic Puiseux change of variable of positive order identifies the two corresponding Puiseux fields $B$. In fact a change by an element of $B$ of positive order does so as well.
\end{lem}
\begin{proof}
Finite lists of generators of models may be combined and fixed nonzero scalars inverted. Multiplication and inversion after a leading Laurent shift lose at most a bounded number of terms. The same holds for a fixed number of derivatives. Take a common ramification before these operations. For algebraic closure, a root in $\Pu$ is a power series after a ramification and a shift. Clear denominators in its separable polynomial and let $a$ be the order of the evaluated polynomial derivative in the unknown. For $n>a$ the equation at order $n+a$ recovers the $n$th coefficient by division by one fixed leading scalar. A quadratic term in the unknown tail starts at degree $2n$. Include the starting coefficients and the inverse scalar. This proves closure, including the assertion about $A$. Extracting residue classes of exponents in a ramification gives the assertion about $B_0$.

Composition with an inner series of positive order uses only linearly many coefficients to compute each prefix. To invert such a change, use a ramification and take a fixed root of its leading unit to reduce to an ordinary series of order one. The compositional inverse then uses just division by powers of a fixed scalar. These operations preserve the condition for the same sequence, with a possible fixed decrease in $c$.
\end{proof}

\begin{lem}[Contraction of denominators]\label{e-contract}
If $R\subset R'$ are finite type integral subrings of $\C$, then
\[
                       R_\Q\cap R'_{(p)}=R_{(p)}
\]
for all sufficiently large $p$.
\end{lem}
\begin{proof}
After inverting a nonzero $a\in R$ the extension is faithfully flat by generic flatness and constructibility of the image. Thus divisibility by powers of $p$ contracts there. The integer torsion ideal of $R/aR$ is killed by one nonzero integer by Noetherianity. Outside its primes, $a$ is a nonzerodivisor on $R/pR$, as is seen by reducing $ax=py$ first modulo $a$. It is then regular modulo $p^k$ by induction. This removes the localization at $a$. Clearing denominators prime to $p$ completes the proof.
\end{proof}

For later reduction arguments one may enlarge a fixed finite type model so it is smooth over a localization of $\Z$, by generic smoothness in characteristic zero. Nonzero fixed scalars used in testing orders are inverted. There are then geometric reductions above each large prime, by constructibility. Coefficient integrality on the model implies integrality at every such reduction.

\begin{lem}[The quantitative reduction]\label{e-quantlemma}
For Theorem~\ref{e-main}, proving algebraicity with membership in $B$ in place of admissibility, for every sequence \eqref{e-heavy}, proves the theorem and Theorem~\ref{e-density}.
\end{lem}
\begin{proof}
If \eqref{e-quant} fails, choose $X_i$ increasing sufficiently fast with $W_Y(X_i)>2i$. Remove the primes above $X_i/i$. Their weight is $O(\log i+1)$ by Mertens's estimate for $\sum_{p\le x}(\log p)/p$. The remaining passing primes satisfy \eqref{e-heavy} and $Y\in B$. On the other hand any admissible germ has unbounded $W_Y(X)$, since the interval $[X/M,X]$ contributes $\log M+o(1)$ for each fixed $M$ as $X\to\infty$.

If $W_Y\le C$ eventually, choose a fixed $M$ with $\log M>C+2$. In $[X/M,X]$ the failing primes have weight at least one and hence number at least $X/(M\log X)$ for all large $X$. Each fails by $Mp$. For the last assertion about the passing primes partition into intervals with endpoints $X/M^j$. On each with upper endpoint above the fixed threshold and above $M^2$ the passing weight is at most $C$. Summing and taking the limsup first in $X$ proves the assertion.
\end{proof}

\section{Fourier transform and a scalar correction}\label{e-fourier}
We write $\partial=\dd/\dd z$ and use the operator ring in which $\partial z-z\partial=1$. The Fourier convention is $z\mapsto-\partial_x$, $\partial_z\mapsto x$. Changing both signs only reflects the variable. For $Y'=A Y$ the curvature matrix in the row convention is the $p$th power of
\[
                         T(b)=b'+bA .
\]
In characteristic $p$ this power is linear over the rational function field. In particular the scalar multiplier for $A=h$ is
\begin{equation}\label{e-char}
                         \chi(h)=h^p+\partial^{p-1}h .
\end{equation}
One proof is to expand $(\partial+h)^p1$ as a sum over set partitions. Cycling the $p$ labels fixes only the one-block partition and the partition into singletons. The product rule proves the operator formula. For $h=\sum_{n\ge1}h_n z^{n-1}$ it gives
\begin{equation}\label{e-cartier}
             \chi(h)=\sum_{n\ge1}(h_n^p-h_{pn})z^{p(n-1)}
\end{equation}
in reduction, by Wilson's theorem.

\subsection{The arithmetic input from \texorpdfstring{$G$}{G}-operators}

We recall exactly what is needed from \cite[Definition 1.6, Section 1.7 and Theorems 1.8, 1.10]{FJ}. An $E$-operator is a polynomial differential operator whose Fourier transform is a $G$-operator. Every $E$-function has such an annihilator. A basis at zero for an $E$-operator consists of finite sums of
\[
                       c z^a(\log z)^b f(z),
           \quad c\in\C,\quad a\in\Q,\quad b\in\Z_{\ge0},
                    \quad f\ \text{an } E\text{-function}.
\]
These expressions form an algebra stable under differentiation. The analogous statements for $G$-functions use $G$-operators. A $G$-operator is regular singular with rational exponents, and satisfies the Galochkin denominator bound. Explicitly, in a companion system over a number field, the matrices $A_j=T^j(I)$, acting row by row, have the property that after clearing the variable denominators by a fixed polynomial to its $j$th power, the coefficients of $A_j/j!$ for $j\le n$ have an integer common denominator at most $C^{n+1}$. See also \cite[Section 2.2]{Lep}. If
\[
                       L^\vee=\sum_{j=0}^r b_j(x)\partial_x^j
\]
is the Fourier transform of an $E$-operator $L$ and $b_r=b\ne0$, regular singularity at infinity gives $\deg b_j\le\deg b-r+j$. Consequently the leading derivative coefficient of $L$ is a constant times $z^r$. In particular the companion system is ordinary at all finite nonzero points.

\begin{lem}[Exceptional primes]\label{e-nilg}
For a fixed $G$-operator the set of rational primes at which the curvature is nonnilpotent at some place of good reduction has convergent sum of $(\log p)/p$.
\end{lem}
\begin{proof}
At such a place, $A_{kp}$ reduces to a nonzero power of $A_p$ for every $k\ge1$. After clearing variable denominators some coefficient remains a unit there. Exclude the finitely many ramified primes and fixed bad primes. The common integer denominator through $n$ is therefore divisible by $p^{\lfloor n/p\rfloor}$ whenever $p\le n$. Take logarithms in the Galochkin bound, retain any fixed finite subset of these primes, divide by $n$ and let $n$ grow. The finite subsums are bounded.
\end{proof}

\begin{lem}[Central identity]\label{e-central}
For $L,L^\vee,b,r$ as above and after the exclusions of Lemma~\ref{e-nilg}, in the reduced polynomial operator ring one has, up to sign,
\begin{equation}\label{e-centralrel}
             z^{rp} b(\partial_z)^{(r+1)p}=Q_p L,\qquad
                            \ord_{\partial_z} Q_p\le C_L p .
\end{equation}
In particular all curvature eigenvalues of the companion system for $L$ belong to the finite list $\alpha^p$, where $\alpha$ runs over the roots of $b$ in a fixed number field and the values are reduced at the indicated place.
\end{lem}
\begin{proof}
On the cyclic left module of $L^\vee$ over the rational function field the operator $\partial_x^{rp}$ is zero by nilpotence of $\partial_x^p$ in rank $r$. Equivalently the right division of $\partial_x^{rp}$ by $L^\vee$ has zero remainder. One can perform this division by multiplying the current dividend by $b$ at each step, and subtracting a polynomial multiple of $\partial_x^j L^\vee$ to clear the top derivative. At most $rp+1$ steps suffice. The degree in $x$ increases by at most a fixed number per step because differentiation of the fixed polynomials cannot increase degree. Multiply by any remaining powers of $b$ to obtain $b^{(r+1)p}\partial_x^{rp}$ as a left multiple of $L^\vee$ with both degrees $O_L(p)$. This works for order zero as well, where the identity is immediate. Invert the Fourier transformation. The two factors on the left are central, since $x^p,\partial_x^p$ are central. This proves \eqref{e-centralrel}. Applying the central operator to the cyclic module for $L$ gives the assertion on eigenvalues, since $b(\partial)^p=\sum b_j^{\,p}\partial^{jp}$ when $b(x)=\sum b_j x^j$.
\end{proof}

\subsection{Recovering the missing exponential}

\begin{lem}[Finite exponential integration]\label{e-expo}
Let $h=\sum_{j\ge1}h_j z^{j-1}$ have coefficients in an unramified local number ring through index $n<p^2$. If
\[
                    h_{pj}\equiv h_j^p\bmod p\qquad(pj\le n),
\]
then $\exp\int_0^z h$ has integral coefficients through degree $n$ there.
\end{lem}
\begin{proof}
For each $i\le n$ prime to $p$ put $u_i=h_i/i$. Use the product of the Artin--Hasse exponentials of $u_i z^i$. Its logarithm through degree $n$ is the sum of $u_i z^i+u_i^p z^{pi}/p$, omitting terms of degree above $n$. The remaining logarithm has only degrees $pi$ and coefficient $(h_{pi}/i-u_i^p)/p$, integral by the assumed congruence. Exponentiating the remainder requires factorials of indices below $p$. For completeness, the integrality of the Artin--Hasse series follows by taking logarithms in
\[
        \exp\left(\sum_{l\ge0}z^{p^l}/p^l\right)
                       =\prod_{p\nmid m}(1-z^m)^{-\mu(m)/m},
\]
where $\mu$ is the M\"obius function and the binomial exponents are $p$-adic integers.
\end{proof}

\begin{lem}[A height bound]\label{e-height}
For a fixed nonpolynomial $E$-function $g$, a fixed number field containing its coefficients, and any fixed $c>0$, the primes in $\sqrt X<p\le X$ for which $g$ is integral through $cX$ at \emph{some} place above $p$ have bounded total weight $(\log p)/p$ as $X\to\infty$.
\end{lem}
\begin{proof}
Write $g=\sum a_n z^n/n!$. There are nonzero $a_n$ at bounded gaps. Indeed holonomicity gives a recurrence with polynomial coefficients and nonzero leading coefficient for all sufficiently large $n$, so a long enough string of zeros would terminate the series. Take $n$ just below $\min(1,c)X$ with $a_n\ne0$. Clearing the common denominator and taking the absolute norm gives a nonzero integer of logarithm $O_g(n)$, with dependence on the chosen field allowed. At a contributing unramified prime $p\le n$, integrality forces divisibility of this integer by $p^{\lfloor n/p\rfloor}$. Since $\lfloor n/p\rfloor\ge n/(2p)$ this bounds the desired weight up to $n$. The omitted interval has bounded weight by Mertens's estimate.
\end{proof}

\begin{thm}[Logarithmic derivative]\label{e-scalar}
Let $f\ne0$ be a finite complex linear combination of $E$-functions. If $f'/f\in B_0$ in variable $z$, then
\[
                        f=P(z)e^{\alpha z},\qquad
                        P\in\C[z],\quad\alpha\in\Qa .
\]
For algebraic coefficients one has $P\in\Qa[z]$. After multiplication by a Laurent monomial the conclusion uses a Laurent polynomial.
\end{thm}
\begin{proof}
First take a single $E$-function. Remove its initial power of $z$ and normalize its constant term to one. Dividing by a fixed power at a zero preserves the $E$-function property, as the extra denominators in the factorial normalization divide a fixed power of $\lcm(1,\ldots,n+O(1))$. The corresponding change in the logarithmic derivative is rational. Write $h=f'/f$. By Lemma~\ref{e-contract} we can test its prefix on the number ring of the coefficients with finitely many primes inverted. Indeed every coefficient of $h$ lies in that field, and the two models can first be enlarged to a common one.

Choose an $E$-operator $L$ annihilating $f$ and a field splitting $b$ from Lemma~\ref{e-central}. Conjugation by the unit $f$ gives $L(z,\partial+h)1=0$ in characteristic zero. For $p\in S_i$ the coefficients of $h$ are integral through $c X_i$ for some fixed $0<c<1$. Reduce the conjugated equation and apply \eqref{e-centralrel} with $\partial$ replaced by $\partial+h$. There is a loss of at most $O_L(p)$ coefficients from differentiations. More explicitly one may replace $h$ by its integral truncation before conjugation. The evaluated equation then vanishes through $cX_i-O_L(1)$ and applying $Q_p$ costs at most its derivative order. Thus in the residue field
\[
                   z^{rp}\prod_{\alpha}
                     \big(\chi(h)-\bar\alpha^p\big)^{(r+1)m_\alpha}
                    =0\pmod {z^{\lfloor c X_i\rfloor-O_L(p)}} ,
\]
where $m_\alpha$ are the fixed multiplicities. A nonzero leading constant has been suppressed. The roots are distinct after reduction except for the prescribed multiplicities. As $p/X_i\to0$ uniformly, some factor has order at least $c'X_i$ for a fixed $c'>0$. If the root list were empty the congruence would be impossible.

By \eqref{e-cartier}, applied to $h-\alpha$, Lemma~\ref{e-expo} now gives integrality of $f e^{-\alpha z}$ through $c''X_i$ at this place, for some fixed $0<c''<\min(1,c,c')$. The bound $X_i<p^2$ is used here. The chosen root may depend on the prime and place. Every twist is an $E$-function, by the binomial product formula. If none is polynomial, Lemma~\ref{e-height} applied to this finite list contradicts \eqref{e-heavy}, since Lemma~\ref{e-nilg} discarded only bounded weight. This proves the assertion over algebraic constants.

For general constants take the finite-dimensional complex space $V$ spanned by the finitely many $E$-functions used. For each $\alpha\in\Qa$ the subspace $V\cap e^{\alpha z}\C[z]$ is defined over $\Qa$, by equating coefficients above a fixed degree and then taking the increasing union over degrees, which stabilizes by dimension. Only finitely many such subspaces are nonzero. A choice of one nonzero function from each would be linearly independent, by independence of exponentials of distinct linear forms over polynomials, proved by repeated application of $\partial-\alpha$.

If $f$ lies outside their union, include its scalar coordinates, the inverse of its initial nonzero coefficient, the model of its logarithmic derivative and witnesses of avoidance of the finitely many subspaces in one finite type ring. Include the necessary algebraic bases over a number field. Specialize to a number field fixing these algebraic data, avoiding the vanishing of the witnesses. Such points exist by the Nullstellensatz over $\Qa$ after inverting the witnesses. The coefficient identities for $f'/f$ commute with this specialization by ordinary division, and an integral prefix remains integral outside finitely many primes because the generators have fixed number-field denominators. This contradicts the algebraic-constant case.
\end{proof}

\section{From a line to the full differential group}\label{e-one}

For the variable $z$ take finitely many $E$-operators and a block fundamental matrix $P$ in the solution bases described in Section~\ref{e-fourier}. We may include the elementary block with solutions $1,\log z$. Write $K=\C(z)$ and $F=K(P)$. All fields lie in the Puiseux field with logarithm. For a differential base extension $K_1$ in this field, the group $\Gal(K_1F/K_1)$ is a closed subgroup of $\Gal(F/K)$ by restriction, since each automorphism acts by $P\mapsto Pg$ for a constant matrix $g$. The dimension of a Picard--Vessiot group is the transcendence degree of its field extension. We use these facts in the convention of \cite{PV}.

\begin{prop}[One variable at zero]\label{e-onegroup}
For any sequence satisfying \eqref{e-heavy}, the groups in the chosen basis satisfy
\[
           \Gal(B_0 F/B_0)=\Gal(F/K),\qquad
           \Gal(BF/B)=\Gal(AF/A)=\Gal(F/K)^\circ .
\]
\end{prop}
\begin{proof}
Suppose the first subgroup is proper. The line construction of Chevalley gives a rational representation of the ambient general linear group and a line whose stabilizer is that subgroup \cite{Bor}. To recall the construction, include generators of the ideal of the subgroup in a space of polynomials of bounded degree in the matrix entries divided by one determinant power. This finite-dimensional space is stable under right translation. Its subspace of functions vanishing on the subgroup has the subgroup as stabilizer. Take its top exterior power line. Multiplication of the resulting representation by a determinant power does not change the line stabilizer, so use a polynomial representation $\rho$.

Let $v$ span the line and put $Z=\rho(P)v$. Every nonzero chart of $[Z]$ has all its ratios in $B_0$ by the fixed field theorem. Each nonzero component $q$ thus satisfies $q'/q\in B_0$, by the induced linear system. The entries of $Z$ are finite sums of rational powers times powers of $\log z$ times complex linear combinations of $E$-functions.

The condition $q'/q\in\C((z))$ implies that $q$ has no logarithms and uses one fractional exponent modulo $\Z$. For the logarithms, a root of the polynomial in $\log z$ over the Puiseux field would give a pole in its logarithmic derivative, since no Puiseux germ has derivative $1/z$. For the exponents, each part in a residue class solves the same scalar differential equation, so two nonzero parts would be proportional. The classes for distinct components also agree, since their ratios are Laurent series.

After removing a rational power of $z$ each nonzero component is therefore a complex linear combination of $E$-functions. Apply Theorem~\ref{e-scalar}. The component is a rational power times a polynomial times $e^{\alpha z}$. The exponentials must agree for all components. Otherwise $B_0$ contains $e^{\eta z}$ for some $\eta\ne0$, impossible by the degree $p$ coefficient $\eta^p/p!$ after inverting $\eta$ on the model. Thus every chart ratio lies in $K$. The original full group would fix the line by multiplying the transformed vector by $\rho(P)^{-1}$. This contradiction proves the first assertion.

Both $A/K$ and $B/B_0$ are algebraic. Since $A,B$ are algebraically closed, the corresponding Picard--Vessiot groups are connected. They have the original dimension and thus equal the identity component.
\end{proof}

\begin{cor}\label{e-argchange}
For an argument $\phi\in B$ of positive order the group of $P(\phi)$ over $B$ is the same connected group as in Proposition~\ref{e-onegroup}. If $\phi\in A$, this holds also over $A$.
\end{cor}
\begin{proof}
Use Lemma~\ref{e-modellemma} to identify the Puiseux fields by $z=\phi(t)$, changing the derivation by the chain rule. Extend the substitution to the logarithm by writing
\[
   \phi=c t^a(1+u),\qquad
   \log\phi=\log c+a\ell+\log(1+u),
                  \quad a>0,\quad\ord_t u>0 .
\]
A choice of the constant $\log c$ is immaterial. This gives an isomorphism of the two ambient fields since $a\ne0$. We do not assume $\log(1+u)$ belongs to $B$. The algebraic bases correspond for algebraic $\phi$.
\end{proof}

\section{Curvature on subquotients and changes of argument}\label{e-compare}

We give details for comparing two systems over $B$. The comparison allows the entries of an intertwining matrix to be transcendental. This is required for the use of the argument in descent.

\subsection{Finite precision}

Work in a common variable $u=t^{1/b}$ for finitely many Puiseux series and use $\partial_u$ as time derivation. The curvature of a system pulled back by $z=\phi(u)$ has eigenvalues
\begin{equation}\label{e-spectrum}
                  (\alpha\,\partial_u\phi)^p
\end{equation}
for $\alpha$ in a fixed finite list of algebraic numbers, after the exclusions in Lemma~\ref{e-nilg}. For an $E$-operator this follows from Lemma~\ref{e-central} and the pullback formula for curvature. The extra logarithm block has zero eigenvalues. Tensor constructions, including duals and finite sums, retain the form \eqref{e-spectrum} since eigenvalues add under tensor product and change sign under duality. For two systems the resulting lists consist of sums of the two kinds of terms.

Here are some details of the formulas. In characteristic $p$ the $p$th derivative is zero on Laurent series. For a connection and $D=\partial_z$, the difference $\nabla_D^p-\nabla_{D^p}$ is Frobenius-linear in $D$. In one variable the identity follows by expanding $(aD)^p$ in the differential operator ring. Its terms in orders $2$ through $p-1$ vanish, because the operator on functions is a derivation after subtracting $a^pD^p$ and the operators up to order $p-1$ act faithfully, as seen on $1,z,\ldots,z^{p-1}$. The remaining coefficient of $D$ is $(aD)^{p-1}a$. Use the same identity with $\nabla_D$ in place of $D$. The tensor rule follows by the iterated product rule on pure tensors. These calculations give the stated formulas also for Laurent series with nonzero derivative of the inner argument after reduction.

\begin{lem}[Comparison to order proportional to $p$]\label{e-precision}
Consider two tensor constructions as above, with any subquotients defined by differential subspaces over $B$. If the two subquotients are isomorphic over $B$, their curvature characteristic polynomials agree to order at least $Lp$ for each fixed $L>0$, eventually on $S_i$. Here we may truncate data in $B$ beyond a sufficiently large fixed multiple of $p$ before reduction. The characteristic polynomial of a subquotient divides that of the ambient system to the same precision, in the sense that it can be multiplied by the polynomials of the other diagonal blocks to give the ambient one modulo $u^{\lceil Lp\rceil}$.
\end{lem}
\begin{proof}
Choose bases of the ambient systems adapted to the given filtrations and bases realizing the isomorphism on the middle blocks. All change matrices, their inverses and the finitely many new connection entries belong to $B$. They have fixed Laurent lower bounds. Truncate entries through $Hp$, reducing integral coefficients on a common enlarged model. Truncated inverses agree with inverses of the truncations through $Hp-O(1)$, since the leading determinants are fixed units up to a Laurent power. Make the gauge change exactly in the reduced Laurent field. This gives the claimed triangular form and matching diagonal blocks through $Hp-O(1)$.

In the recurrence $T^j(I)$ a derivative costs at most one power of $u$, and a product with any fixed connection matrix costs at most a fixed pole order. By induction a discrepancy of order $l$ in connection entries changes the $p$th matrix by terms of order at least $l-Cp$, also allowing for the pole orders of the two intermediate matrices, bounded by $Cj$ at step $j$. Equivalently each entry is a sum of products of differentiated entries with number of factors plus total differentiation order at most $p$. Thus taking characteristic polynomials costs only another fixed multiple of $p$. Choose $H$ larger than all losses plus $L$. Since $\max_{S_i}p=o(X_i)$, this is allowed. The exact upper block triangular calculation gives the assertions. For a formal argument $\phi$ use the same truncation before the pullback. Formation of a fixed rational expression and its inverse where defined costs only $O(1)$ at the start.
\end{proof}

Suppose the roots of the two ambient characteristic polynomials are from lists $\{a_j^p\},\{b_k^p\}$ with $a_j,b_k$ fixed Laurent germs in $B$, and that the only possible common root of the lists in characteristic zero is zero. All nonzero differences and nonzero members of these finite lists have fixed orders and invertible leading coefficients on a common model. A monic factor in Lemma~\ref{e-precision} common to the two systems then has all its roots of order at least $Lp$, for any prescribed fixed $L$, if the comparison is performed to sufficiently high precision. Indeed a root in an algebraic closure of the residue Laurent field has valuation bounded below by $-Cp$ from the coefficient bounds. Evaluating the two product identities at that root loses only a further fixed multiple of $p$. Factoring each ambient polynomial shows that the root is within order $L'p$ of a listed root on each side, with $L'$ arbitrarily large. Two different listed roots have difference of order bounded above by a fixed multiple of $p$. This proves the assertion. The same proof works if one of the two ambient systems has only zero curvature eigenvalues.

\subsection{From high vanishing to regular singularities}

A representation of the connected group in Proposition~\ref{e-onegroup} can be realized over a fixed cyclic cover of the original $z$-line. Indeed the algebraic part of the Picard--Vessiot field is finite and unramified over $\Gm$, since the solutions have holomorphic continuation with invertible fundamental matrix on each ordinary disc. Every connected finite cover of $\Gm$ unramified there is given by $z=v^e$ up to a choice of coordinate. This follows also from the subgroups of the fundamental group of $\C^\times$. On a sufficiently large such cover the group is connected. By the tensor description of Picard--Vessiot theory each representation is a subquotient of tensor constructions of a faithful matrix and its dual. The associated differential module and defining subspaces therefore use rational coefficients in $v$ over $\C$. The representation over $B$ is obtained by substitution and scalar extension. For the last assertion one uses equality of the connected groups in Corollary~\ref{e-argchange}.

\begin{lem}\label{e-rationalnil}
If the curvature eigenvalues of such a subquotient, after substitution, vanish to every prescribed fixed multiple of $p$ as just described, then the original rational system on the cover is regular singular at infinity. Its solutions lie in $\C(v^{1/e'},\log v)$ for some $e'\ge1$.
\end{lem}
\begin{proof}
Use the rational realization before substitution and take a cyclic vector over $\C(v)$ if necessary. Its curvature characteristic coefficients are rational functions in $v$ of degree $O(p)$ in numerator and denominator. This follows by using a common denominator for the connection entries, then its $j$th power at the $j$th step of the recurrence with numerator degree increasing by a bounded amount per step. All fixed choices, including cyclic bases, are spread out and their leading coefficients inverted. Under substitution of a positive-order germ for $v$, the orders of nonzero rational functions of degree $O(p)$ are bounded above by $O(p)$. The derivative factors of the pullback add at most $O(p)$. Consequently the original reductions have nilpotent curvature for arbitrarily large primes. The same degree argument works at a translated ordinary mark by using $v-v_0$.

We include the regular singularity argument to cover arbitrary constants. At infinity write the cyclic equation in a parameter $x$ and $\theta=x\partial_x$ as
\[
            \theta^r y+\sum_{j<r}a_j(x)\theta^j y=0 .
\]
If the point is irregular, the Fuchs criterion gives
$\delta=\max_{j<r}(-\ord_x a_j)/(r-j)>0$. Ramify to make the weights integral. The basis $x^{j\delta}\theta^j y$ has connection for $\theta$ with highest polar term $x^{-\delta}C$ where $C$ is a companion matrix with a nonzero coefficient in the last row. Its characteristic polynomial is not a pure power of the variable. For all sufficiently large good primes $C$ is nonnilpotent, and $\theta^{[p]}=\theta$ on the ramification. The leading term of the restricted curvature is $x^{-p\delta} C^p$, because Euler differentiation preserves order. A nonzero eigenvalue of $C$ forces a nonzero characteristic coefficient at its top pole, contradicting nilpotence. This argument uses only persistence of a finite set of fixed coefficients.

At the finite nonzero points the original system is ordinary, so the subquotient has trivial local monodromy and meromorphic solution bases there. At zero it is regular singular with quasi-unipotent monodromy, by the local form in Section~\ref{e-fourier}. Take a further cyclic cover to make the monodromy unipotent. Multiply a fundamental matrix by the inverse of the matrix exponential of the logarithm of its monodromy times $\log v/(2\pi i)$, in the new coordinate. This is a polynomial in $\log v$ and removes monodromy. The resulting single-valued matrix has at most polynomial growth at zero and infinity by regular singularity, hence is rational. This proves the assertion.
\end{proof}

\begin{cor}[Common quotients]\label{e-common}
Let $\phi,\psi\in B$ be of positive order with $\phi/\psi\notin\Qa^\times$. For the two corresponding fields of $E$-operators over $B$, any common Picard--Vessiot quotient inside their intersection has unipotent group and its solutions on either side lie in the field generated over $B$ by the corresponding logarithm. This also holds for a common quotient of one such field and a system of nilpotent reduced curvature on the primes under consideration.
\end{cor}
\begin{proof}
Represent the quotient faithfully. Its two realizations are isomorphic differential modules over $B$ by Picard--Vessiot theory. The nonzero lists in \eqref{e-spectrum} cannot meet since $\alpha\phi'=\beta\psi'$ with nonzero algebraic constants would imply proportionality by the zero constant terms. Apply Lemmas~\ref{e-precision} and \ref{e-rationalnil}. Since all algebraic roots of the argument belong to $B$, only its logarithm is required. The differential group of a logarithm is a subgroup of $\Ga$.
\end{proof}

\section{Several arguments and the proof at zero}\label{e-mixed}

Group the arguments by proportionality over $\Qa^\times$, absorbing an algebraic multiplier in an $E$-function. Take one argument $\phi_i$ per class, $1\le i\le s$. We allow $\phi_i\in B$ of positive order in the next calculation. Take a finite collection of $E$-operators in the corresponding variable in each class, and always adjoin the block for the logarithm of that variable. Denote by $P_i$ the resulting fundamental matrix at $\phi_i$, by $G_i$ its group over $B$, and by $H$ the group of their compositum over $B$. All these groups are connected. We regard $H$ as a subgroup of the product by restriction. Every individual projection is onto.

\begin{lem}[One factor]\label{e-factors}
The maximal unipotent quotient of $G_i$ is $\Ga$ acting on $\log\phi_i$. Each character of $G_i$ is realized by a scalar solution
\[
                   b_i\exp(\alpha_i\phi_i),\qquad
                     \alpha_i\in\Qa,\qquad b_i\in B^\times .
\]
For algebraic arguments one can take $b_i\in A^\times$.
\end{lem}
\begin{proof}
Descend a representation to a cyclic cover $z=v^e$ as in Section~\ref{e-compare}. For a unipotent quotient the corresponding system is a successive extension of trivial modules. Such a system is regular singular at infinity. In a rational basis adapted to a flag with trivialized quotients the matrix is strictly triangular. Successive integrations of meromorphic functions times powers of a local logarithm give only meromorphic coefficients times powers of the logarithm, as follows by integrating the Laurent series. Thus the last paragraph of Lemma~\ref{e-rationalnil} confines its field to algebraic functions and the logarithm. The adjoined logarithm is transcendental over $B$ by the nonzero coefficient of $\ell$. This proves the first claim.

A character gives a rank-one equation with rational logarithmic derivative in $v$. Its solution has meromorphic continuation near each nonzero finite point and rational exponent at zero. Partial fractions give
\[
                  R(v)v^\gamma e^{D(v)},\qquad
             R\in\C(v)^\times,\quad\gamma\in\Q,\quad D\in\C[v].
\]
Indeed regular singularity at zero precludes any higher pole there, and at nonzero finite points the residues are integral with at most simple poles. In characteristic $p$ the first two factors give zero curvature after a fixed ramification, and the last gives $(D')^p$ for $p$ sufficiently large. Before substituting $\phi_i$, the rational representation over the cover is a subquotient of a tensor construction. Reduce that construction, including adapted rational bases, over a fixed model. By \eqref{e-spectrum} its list on this cover is $(\alpha e v^{e-1})^p$ for a finite set of algebraic numbers $\alpha$. If none of the equalities $D'=\alpha e v^{e-1}$ holds, invert a nonzero coefficient of each difference on the model. Reduction at any sufficiently large remaining prime contradicts the list. This gives $D=\alpha z+\mathrm{constant}$, as claimed.
\end{proof}

\begin{lem}[Derived groups]\label{e-product}
The group $H$ contains $\prod_i[G_i,G_i]$.
\end{lem}
\begin{proof}
For each $i$ let $N_i$ be the closed subgroup generated by the tori of $G_i$. It is normal and connected. The quotient is unipotent by the Levi decomposition and the fact that connected reductive groups are generated by tori. Every unipotent quotient kills the tori. Thus $G_i/N_i$ is precisely the logarithm quotient. The abelianization of $N_i$ is a torus, so conjugation on it by the connected $G_i$ is trivial. Writing $\mathfrak n_i=\Lie N_i$ and $\g_i=\Lie G_i$, we obtain
\[
 [\g_i,\g_i]=[\mathfrak n_i,\mathfrak n_i]
            =[\mathfrak n_i,[\mathfrak n_i,\mathfrak n_i]] .
\]
The first equality uses $\dim\g_i/\mathfrak n_i=1$. For the second pass to the two-step nilpotent Lie quotient by the last term. Each torus Lie algebra acts there by semisimple operators, also nilpotent by the two-step property. They act by zero. These Lie algebras span $\mathfrak n_i$. Indeed a finite product of the generating connected subgroups has dense image in the generated group, by maximizing the dimension of the closure of a product. At a point of full differential rank the tangent images are translates of conjugate torus Lie algebras. This proves the second equality and gives stability of all subsequent lower central terms.

For $i\ne j$, the projection of $H$ to the two factors is the fiber product over their common quotient, by the subgroup theorem of Goursat, or directly by taking the images of the two kernels. The corresponding common field is a Picard--Vessiot intersection. By Corollary~\ref{e-common} the quotient is unipotent. Hence each element of $\mathfrak n_i$ lifts to $\Lie H$ with zero $j$th component. For $s\ge3$ take a nested bracket of $s-1$ such lifts, using a different $j\ne i$ each time. The bracket is supported at $i$ and the span of the possible $i$th entries is $[\g_i,\g_i]$ by the equalities just proved. For $s=2$ the single lift suffices, and $s=1$ is immediate. Connectedness of the derived groups in characteristic zero gives the result.
\end{proof}

\begin{lem}[Relations in the abelianization]\label{e-abrel}
For $\phi_i$ as above one has the equivalences
\begin{align*}
 \exp\left(\sum_i \alpha_i\phi_i\right)\in B
       &\quad\Longleftrightarrow\quad \sum_i\alpha_i\phi_i=0,\\
 \sum_i c_i\log\phi_i\in B
       &\quad\Longleftrightarrow\quad \sum_i c_i\,\dd\phi_i/\phi_i=0 .
\end{align*}
The scalars may be complex.
\end{lem}
\begin{proof}
In a common variable $u$ a nonzero phase of order $a>0$ and leading coefficient $b$ gives at degree $ap$ the term $b^p/p!$ plus integral terms, using the prefix condition on the phase. Invert $b$ on the model. This proves the first equivalence.

For the second choose a complex basis from the displayed logarithmic differentials. Any relation among the differentials gives a constant relation among the primitives. Thus it suffices to prove independence modulo $B$ for this basis. Write its entries as $\sum_{n\ge0} b_{i,n}u^{n-1}\dd u$. Choose finitely many rows $n$ giving an invertible square minor with columns $i$. For these fixed rows, in any sufficiently large reduction along the sets,
\[
                               b_{i,pn}= b_{i,n}^p .
\]
Indeed a logarithmic derivative has zero scalar curvature by conjugation. Use a sufficiently long integral truncation of $\phi_i$ and apply \eqref{e-cartier}, also using the integral residue for $n=0$. If a linear combination of primitives belongs to $B$, its derivative has zero residue and zero reduced rows at all these $pn$, by integrality through those indices. The reduced minor is the Frobenius of the initial invertible minor. Invert any postulated nonzero coordinate of the relation before reducing to obtain a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e-main}]
Assume now that the arguments are in $A$. Put $F=A(P_1,\ldots,P_s)$. In the same matrix coordinates the group over $A$ contains $H$ and is contained in $\prod_i G_i$ by Corollary~\ref{e-argchange}. By Lemma~\ref{e-product} it suffices to compare images in the product of abelianizations. These are products of tori and vector groups. A closed subgroup here is determined by the characters trivial on it and the additive linear forms vanishing on it. Indeed the semisimple and unipotent parts of its points belong to the subgroup, and subtori with possible finite components are determined by their character relations.

For a product character, being trivial on $H$ is equivalent to invariance of the product of the scalar solutions in Lemma~\ref{e-factors}, that is, to membership in $B$. Lemma~\ref{e-abrel} forces the total phase to vanish, so the product is already in $A$. The additive relations are tested by the logarithmic primitives. By the same lemma the corresponding sum is constant. Thus all relations already hold over $A$, and
\begin{equation}\label{e-full}
                  \Gal(BF/B)=\Gal(F/A).
\end{equation}
In particular $\trdeg_B BF=\trdeg_A F$. If $Y\in B$ is algebraic over $F$ but transcendental over $A$, adjoining it to $A$ decreases this latter transcendence degree by one, contradicting equality. The fundamental matrices include all the requested solutions and derivatives in their fields. Apply Lemma~\ref{e-quantlemma}.
\end{proof}

More generally for any tuple $Y$ of Puiseux series in fixed models, put $D=A\langle Y\rangle$, the differential field it generates over $A$. If
\[
                       \trdeg_D DF <\trdeg_A F ,
\]
then $W_Y(X)$ is bounded. Otherwise one obtains a sequence \eqref{e-heavy} with $D\subset B$, contradicting \eqref{e-full}. This version does not require that $Y$ itself be algebraic over $F$.

\section{Joint comparison with periods}\label{jointC}
The distinction between a group and its abelianization is useful once
more. The unipotent radical of a forced period system need not be
trivial. Its whole group is nevertheless perfect.

\begin{proof}[Proof of Theorem~\ref{C}]
Keep $A,F,G_i$ from Section~\ref{e-mixed} and put $M=\aux$.
Choose $X_j\to\infty$ with disjoint intervals and take all primes
$\sqrt{X_j}<p\le X_j^{3/4}$ for $S_j$. These satisfy
\eqref{e-heavy} by the prime number theorem. For the ordinary state of
\eqref{problem}, put $D=A(f,\ldots,f^{(n-1)})$. Then
$A\subset D\subset B$ in the notation of Section~\ref{e-models}.
By \eqref{e-full} restriction identifies
$\Gal(DF/D)$ with $\Gal(F/A)=H$, and by
Proposition~\ref{combined} it identifies $\Gal(DM/D)$ with
$\Gal(M/A)=G$. The latter group is connected and perfect.

We show that the group of $DFM/D$ is the full product $H\times G$.
Otherwise the subgroup mapping onto each factor gives a common
nontrivial quotient by the two kernels, by Goursat's lemma. A
nontrivial connected perfect linear algebraic group has a simple
adjoint quotient. Indeed its reductive quotient by the unipotent
radical is semisimple and nontrivial, and we can project its adjoint
group onto a simple factor. Write $J$ for the resulting common quotient.

The map $H\to J$ factors through one of the projections $H\to G_i$.
By Lemma~\ref{e-product}, $H$ contains all the individual derived
groups, which are normal in $H$. At least one maps onto $J$, since
otherwise the map would factor through an abelian group. The kernel of
projection to this factor centralizes the derived group in question,
so maps to the trivial center of $J$.

Take a faithful representation of $J$. On the one side it is realized
by a tensor subquotient of the system for $M$ and its dual. That system
has nilpotent reduced curvature at all sufficiently large good places.
For first cohomology this is the Gauss--Manin nilpotence theorem
\cite{KatzNil}. Homogenizing a forced equation extends the homogeneous
module by a trivial one. The assertion persists under extensions,
duals, tensor products and subquotients, by triangularity and the sum
formula for curvature on tensor products. On the other side the
representation comes from $G_i$ and is realized on a cyclic cover as
in Section~\ref{e-compare}. These modules are isomorphic over $D$
by the Picard--Vessiot correspondence for $DFM/D$.

Extend this isomorphism to $B$. By Corollary~\ref{e-common}, applied
to the single argument and the nilpotent-curvature system, its image
group over $B$ is unipotent. The group for that argument over $B$
is still $G_i$, so its image must be $J$, a contradiction. The use
of $B$ here does not require the period group to stay unchanged over
$B$. Only the single argument must retain its group.

It follows by dimensions that
\[
 \trdeg_D DFM=\dim H+\dim G=\trdeg_A FM.
\]
Indeed the middle quantity is an upper bound over $A$ and extending
the base cannot increase transcendence degree. A transcendental
$f$ algebraic over $FM$ would decrease this degree already on
adjoining $f$ to $A$. This proves algebraicity over $A$ and descent
to $\Q(t)$ follows as at the end of Part I. For the assertion without
$M$ use Theorem~\ref{e-main} directly.
\end{proof}

\panel{III}{Projective solutions and Riccati equations}
\noindent We return to the field $\B$ of globally bounded Puiseux
germs in Section~\ref{a-start}. We use $\mu(S)$ for the sum of
$(\log p)/p$ over $p\in S$, as in Section~\ref{a-group}.

\section{A single projective point}\label{r-proj}

The previous results do not decide the general Riccati equation. We now derive a constraint in arbitrary rank from the integrality of just the projective coordinates. Write $\nabla=\partial_t-A$ on columns, and put $\Psi=\nabla^p$ in good reduction. Here $\partial_t^p=0$ on the base field. We use the term $p$-curvature with this convention.

\begin{thm}[A projective constraint]\label{r-projective}
Let $E$ be a finite extension of $K(t)$, geometrically integral over a number field $K$. Use a Laurent series branch of $E$ at zero. Let $A\in M_r(E)$ and
\[
          w=(1,w_2,\ldots,w_r)^{\mathsf T},\qquad
          w'=Aw-bw,\qquad b=(Aw)_1 .
\]
Suppose $w_i\in\B$ are Laurent series in $t$, and $1,w_2,\ldots,w_r$ are linearly independent over $k$. Enlarge $K$ to contain their coefficients and the branch data. Then
\begin{equation}\label{r-sumtarget}
 \sum_{\substack{p:\ \text{at some good place above }p\\
                  \Psi\text{ has at least two distinct geometric eigenvalues}}}
                  \frac{\log p}{p}<\infty .
\end{equation}
If $A$ is trace-free then, outside this set and finitely many primes, $\Psi$ is nilpotent.

If in addition $A$ and $w$ are regular at the branch at zero and $A$ is trace-free, the horizontal lift $Y$ with $Y(0)=w(0)$ consists of $G$-functions.
\end{thm}

We prove the prime sum even at a singular branch. Regularity enters the last assertion. For $E=K(t)$ no passage between the curve and the line is needed. The proof has three parts. A determinant detects relations of degree $O(pm)$ modulo $p^m$. A horizontal projector supplies relations of exactly that cost. A cubic expression detects whether these relations are nontrivial on the original point.

\subsection{A determinant for repeated congruences}

\begin{lem}\label{r-det}
Let $z=(z_1,\ldots,z_d)^{\mathsf T}$ be a list of Laurent series in $\B$ with coefficients in $K$, linearly independent over $K(t)$. Suppose every nonzero polynomial row $P$ of degree at most $N$ satisfies
\begin{equation}\label{r-zeroest}
                         \ord_0 Pz\le C(N+1).
\end{equation}
Let $S$ be a set of rational primes. At one good unramified place over each $p\in S$, suppose that for every $m\ge1$ there is a row $P_m$ of polynomials integral at that place with
\[
 \deg P_m\le C_1pm,\qquad \bar P_m\ne0,\qquad P_m z\equiv0\pmod{p^m}
\]
coefficient by coefficient. The constant $C_1\ge1$ is uniform. Then $\mu(S)<\infty$.
\end{lem}
\begin{proof}
Remove a fixed pole by a common shift. Take the $dN$ columns $t^iz_j$, $0\le i<N$. By \eqref{r-zeroest}, some determinant $\Delta_N\ne0$ of size $dN$ uses only coefficient rows through $C'(N+1)$. Its logarithmic height is $O(N^2)$, directly by using the same denominator of exponential size for all entries and bounding the complex determinants. In particular the sum of its positive finite valuations weighted by residue field logarithms is $O(N^2)$, by the product formula.

Take $p\in S$ with $p\le N/(4C_1)$ and $m=\lfloor N/(2C_1p)\rfloor$. The polynomials $t^iP_m$ for $0\le i<\lfloor N/2\rfloor$ yield independent column combinations modulo the place since a nonzero polynomial vector has independent shifts. Extend their coefficient vectors to a basis over the local integers. The corresponding columns are divisible by $p^m$. Thus the valuation is at least $m\lfloor N/2\rfloor$. Summing and dividing by $N^2$ bounds the partial sums of \eqref{r-sumtarget} with $S$ in place of its indexing set.
\end{proof}

\begin{lem}[Contact for a projective system]\label{r-contact}
Let $Z$ be a nonzero column of complex Laurent series satisfying
$Z'=BZ-cZ$ with $B$ a fixed rational matrix over $\C(t)$ and $c\in\C((t))$. For any polynomial row $R$ of degree at most $N$ with $RZ\ne0$,
$\ord_0 RZ\le C(N+1)$. The same bound holds for polynomial combinations of any fixed sublist.
\end{lem}
\begin{proof}
Put $R_0=R$, $R_{i+1}=R_i'+R_i B$, and take the first $s$ successive independent rows, stopping just before the first dependence. Their rational span is stable under this row operator. The wedge $W=R_0\wedge\cdots\wedge R_{s-1}$ is nonzero. Its denominators are bounded independently of $N$ and its numerators have degree $\le sN+O(1)$.

We detail a useful uniformity. Up to a rational scalar, $W$ has polynomial coordinates of bounded degree independent of $R$. Take a fixed fundamental matrix $U$ with $U'=BU$ on a complex disc at an ordinary point. Stability means that the wedge of the rows $R_iU$ has derivative a scalar times itself, hence has constant projective coordinates. Thus $W$ is proportional to $v\bigwedge^s U^{-1}$ with $v$ constant. In the field of meromorphic germs on this disc take a $\C(t)$-basis of the finite span of the entries of $\bigwedge^s U^{-1}$. Since all coordinate ratios are rational, projecting onto any basis component that gives a nonzero row preserves the projective coordinates. The resulting rational entries are constant combinations of a fixed finite list. Clearing a fixed denominator and dividing out the common polynomial factor gives a primitive polynomial tuple $W_*$ of uniformly bounded degree.

Write $W=hW_*$. Primitivity implies $\ord_0 h\le sN+O(1)$. Contracting $W$ with $Z$ gives a nonzero tuple since $R_0Z\ne0$ and the rows are independent. The order of its counterpart for $W_*$ is bounded above uniformly, since its components belong to a fixed finite-dimensional complex space of Laurent series. On the other hand
\[
                       R_{i+1}Z=(R_iZ)'+c\,R_iZ.
\]
For the bounded list of $i$ the loss of order is $O(1)$. Every other minor in the contraction has poles bounded independently of $N$. The contraction therefore has order at least $\ord_0 RZ-O(1)$, proving the assertion.
\end{proof}

\section{Lifting the zero eigenspace}\label{r-lift}

Let $\mathcal H$ be the completion of $K_v(t)$ for the Gauss valuation at a good unramified place $v\mid p$. It has residue field $\kappa_v(t)$. A derivation is called bounded here when it preserves the valuation ring. The derivation $\partial_t$ is bounded, and its reduction has $p$th power zero. We will also use the completion $\mathcal L_v$ of the fraction field of $\OO_v[[t]][1/t]$ for the coefficient valuation. Its residue field is $\kappa_v((t))$. Reduction of products of primitive series is nonzero, so the coefficient valuation is multiplicative. Derivation is bounded here as well and has $p$th power zero in reduction. The natural inclusion of $\mathcal H$ is isometric.

\begin{lem}[Horizontal projector]\label{r-projector}
For a fixed matrix $B\in M_d(K(t))$ let $L=\partial_t+B$ be a connection and $T=\bar L^p$ its reduced curvature. Write $\pi$ for the projector onto the generalized zero eigenspace along the other generalized eigenspaces of $T$. At all sufficiently large $p$ the following hold.
\begin{enumerate}
\item There is a unique integral idempotent $P$ over $\mathcal H$ reducing to $\pi$ with $P'+[B,P]=0$.
\item Modulo $p^m$, the entries of $P$ are represented by integral rational functions with one common denominator of unit Gauss norm. Its degree and the numerator degrees are at most $Cpm$, uniformly in $p,m$.
\item After extension to $\mathcal L_v$, $P$ preserves every differential subspace. On a differential direct summand with an integral differential splitting it induces the corresponding projector.
\end{enumerate}
\end{lem}

\begin{proof}
The reductions $\bar L^p$ and $\bar L$ commute, so $T$ is horizontal. Its entries have denominators dividing a fixed polynomial to the $p$th power and numerator degrees $O(p)$ by iterating $L$ on a basis. Its characteristic coefficients are horizontal scalars, hence belong to $\kappa_v(t^p)$. This follows by differentiating a characteristic polynomial under a commutator. The same statements hold for $\ad T$ on matrices. In particular all nonzero characteristic coefficients are $p$th powers of rational functions of degree bounded independently of $p$.

\paragraph{The inverse on the off-diagonal blocks.}
Let $\delta X=X'+[B,X]$. Split the reduced module by $\pi$. On matrices interchanging the two summands, $(\bar\delta)^p=\ad T$ is invertible, since the corresponding spectra are disjoint. This identity follows by expanding the iterated commutator in characteristic $p$. Both block projections are horizontal. On this off-diagonal space $\bar\delta$ has two-sided inverse
\begin{equation}\label{r-off}
                    (\ad T)^{-1}\bar\delta^{\,p-1}.
\end{equation}
No separability of the nonzero part of the characteristic polynomial is assumed. In fact, if the characteristic polynomial of a matrix $S$ is $X^a h(X)$ with $h(0)\ne0$, its zero projector is $h(S)$ times a truncated inverse of $h$ modulo $X^a$. Its inverse on the nonzero part is given there by $(h(0)-h(S))/(h(0)S)$, interpreted as a polynomial. Empty blocks are omitted.

\paragraph{One lifting step.}
Start with any integral lift $P^{(1)}$ of $\pi$. Suppose $P^{(m)}$ is idempotent and horizontal modulo $p^m$. Reduce
\[
          D_m=\frac{(P^{(m)})^2-P^{(m)}}{p^m},\qquad
          E_m=\frac{\delta P^{(m)}}{p^m}
\]
modulo $p$. Then $D_m$ commutes with $\pi$ and
$\bar\delta D_m=\pi E_m+E_m\pi-E_m$.
For $P^{(m+1)}=P^{(m)}+p^m X$, the diagonal part of $\bar X$ must be $(1-2\pi)D_m$. Its derivative cancels the diagonal part of $E_m$ by the displayed identity. The off-diagonal part is minus \eqref{r-off} applied to the off-diagonal part of $E_m$. These are necessary and sufficient conditions. They give existence by completeness and uniqueness at each step.

\paragraph{Why the degree is linear in precision.}
Choose a polynomial $H=H_v$ of bounded degree and unit Gauss norm. Include as factors a fixed denominator of $B$ and integral lifts of the numerators and denominators of the nonzero characteristic $p$th roots just described for $T$ and $\ad T$. For a fixed sufficiently large $c$ measure cost by the filtration
\[
 \mathcal F_j=\{Q/H^j:\ Q\in\OO_v[t],\ \deg Q\le cj\}.
\]
Use its reduction as well. It is increasing, multiplication adds costs, and differentiation or applying $\delta$ adds a bounded cost. The latter follows by differentiating a fraction and choosing $c$ larger than the degree bounds for $H$ and the fixed numerators. Division of a divisible element by $p^a$ does not increase the cost, since $H$ is primitive. Reductions lift at unchanged cost.

The formulas for the two projectors and the inverse on the nonzero part show that $\pi$ and the polynomial inverse of $\ad T$ on the required blocks cost $O(p)$. The degrees of the matrix polynomials in those formulas depend only on $d$. All scalar inverses used there are covered by $H$. Thus \eqref{r-off} and the block operations increase their input cost by $O(p)$.

Write $P^{(m)}=\sum_{i<m}p^i U_i$ and take $U_0$ of cost at most $C_0p$. We may choose $U_i$ for $i\ge1$ of cost at most $(Ai-D)p$, for fixed large integers $D$ and then $A$. Indeed for $m\ge2$, to compute $D_m$ one keeps only products with $i+j\le m$. For $i,j>0$ the cost is at most $(Am-2D)p$. Products with a zero index use $j\le m-1$ and cost at most $(A(m-1)-D+C_0)p$ or $2C_0p$. The terms for $E_m$ use at most index $m-1$ plus a bounded differentiation cost. Use common denominators by taking the largest cost before division. Discarded terms are divisible by $p^{m+1}$. All remaining operations to obtain $\bar X$ add at most $C_2p$ to the largest cost. Taking $D>C_2$ and then $A$ large enough for the zero-index terms and for $m=1$ proves the induction. It gives the stated common denominator and degree bounds.

\paragraph{Preservation of subspaces.}
Choose an integral basis adapted to a differential subspace over $\mathcal L_v$, by taking its saturated lattice. The connection remains integral because differentiation is bounded and the basis change is unimodular. In this basis the connection matrix is block upper triangular, and so is the reduction of $P$, since $\pi$ is a polynomial in curvature. The lower-left block $R$ of $P$ is a horizontal map from the subspace to the quotient. If $R$ is nonzero, divide by its exact power of $p$ and reduce to get a nonzero horizontal $R_0$. It intertwines the two curvatures and therefore their zero projectors $\pi_1,\pi_2$. Idempotence gives
\[
             R_0=R_0\pi_1+\pi_2R_0=2R_0\pi_1 .
\]
Since $1-2\pi_1$ is invertible, this is impossible. Applying this to both summands and using uniqueness proves the final claim.
\end{proof}

\section{The cubic relations and the horizontal lift}\label{r-cubic}

\begin{proof}[Proof of Theorem~\ref{r-projective}]
\textbf{Preparing the coefficient field.}
Select a maximal $k$-independent list $z_1,\ldots,z_s$ of degree-three monomials in $w$. We can arrange that all cubics in $w$ are expressed in this list over $E$. Indeed take the relative algebraic closure of $E\kbar$ in $E\kbar(w_1,\ldots,w_r)$. It is finite over $E\kbar$, the remaining extension is regular, and its embedding is by Laurent series. Thus relations over $k$ are generated over this relative closure. Descend the finitely many coefficients and relations to a number field and enlarge $E$ accordingly. The new curve is again geometrically integral and has the required Laurent branch. The prime sum for this extension implies the one for the original field, since curvature extends by scalars under good separable reduction and distinctions between eigenvalues persist. Write $M$ for the resulting coordinate map from homogeneous cubics to the coefficients in the chosen list.
 
Take the connection induced by $\nabla$ on $\End_E(E^r)$, given by $X\mapsto X'-[A,X]$. Its curvature in reduction is $\ad\Psi$. Regard this connection over $K(t)$ by restriction of scalars using a fixed basis $e_1,\ldots,e_l$ of $E/K(t)$. Its matrix is fixed and rational. At good primes multiplication, differentiation and the chosen Laurent expansions reduce compatibly. In particular the reduced field embeds in $\kappa_v((t))$ via the branch. One can see this by using a primitive element with geometrically irreducible defining equation, clearing denominators and excluding finitely many primes where reduction loses geometric integrality, separability or a required inverse.

\paragraph{Working on the chosen branch.}
Apply Lemma~\ref{r-projector} to the rational restriction of scalars. Over $\mathcal L_v$ the chosen embedding of the coefficient field splits off a factor. This splitting is integral at the Gauss valuation at good places. Explicitly the minimal polynomial of a primitive element is monic with Gauss-integral coefficients and unit discriminant away from finitely many places. Its chosen root in $\mathcal L_v$ has unit derivative. The Chinese remainder splitting into the linear factor and its complement therefore uses integral coefficients in a fixed power basis. Idempotents of the coefficient algebra have derivative zero, so the factors are differential summands. The induced projector $P$ on the chosen matrix factor reduces to the generalized zero projector of $\ad\Psi$.

For clarity, its action on a constant matrix unit can be computed by inserting that unit as an $E$-matrix, applying the rational projector, and evaluating the output on the branch. The insertion uses $1\in E$ and evaluation uses the $e_j$. Thus modulo $p^m$ its entries on all the matrix units are linear combinations of the $e_j$ with rational coefficients of degrees $O(pm)$, with one common primitive denominator. This avoids any cost from separating individual roots of the curvature polynomial.

\paragraph{A stable subspace.}
In $\mathcal L_v^r$ the line spanned by $w$ is stable since $\nabla w=-bw$. Hence the subspace
\[
                  \mathfrak p_w=\{X:Xw\in\mathcal L_v w\}
\]
of endomorphisms is stable too. By Lemma~\ref{r-projector}, $P$ preserves it. Let $\epsilon_j$ be the standard coordinate rows and $e^{(i)}$ the standard columns in rank $r$. For any indices $i,j,h$ set
\[
 X_{ijh}(W)=e^{(i)}(W_h\epsilon_j-W_j\epsilon_h).
\]
Since $X_{ijh}(w)w=0$, we have the exact identities
\begin{equation}\label{r-cubes}
                     w\wedge\big(P(X_{ijh}(w))\,w\big)=0 .
\end{equation}
These are homogeneous cubic expressions in the coordinates of $w$ with coefficients from $P$.

\paragraph{Testing the expressions before reducing the series.}
Over $k$ the map $M$ kills no product of three nonzero linear forms. Indeed independence of the $w_i$ over $k$ makes each factor nonzero upon evaluation, and the values belong to a field. It persists over the algebraic closure of the reduced function field at all good places. For example, normalize one nonzero coefficient in each factor to one. There are finitely many choices, and the polynomial systems saying that the resulting product lies in $\ker M$ have certificates of inconsistency over $E$ by the Nullstellensatz. Clear the finitely many denominators in those certificates.

Suppose $\Psi$ has two distinct geometric eigenvalues in reduction. Over the algebraic closure decompose into generalized eigenspaces. The zero projector of $\ad\Psi$ retains the diagonal blocks in this decomposition and removes the others. This holds also for nondiagonal Jordan blocks, since the action between unequal eigenvalues is a nonzero scalar plus a nilpotent. In an adapted basis choose $i,h$ in distinct blocks. For $j=i$ the matrix
\[
                   W_h E_{ii}-W_i E_{ih}
\]
projects to $W_h E_{ii}$. One component of the resulting wedge is $\pm W_i W_h^2$. Under the change back to the fixed basis it is a product of three nonzero linear forms. The adapted expressions are linear combinations of the fixed ones, since the input rows are contractions of alternating two-forms with $W$, and the output is a wedge. By the preceding paragraph at least one fixed cubic in \eqref{r-cubes}, using the reduced projector, has nonzero $M$-coordinates in the reduced function field. This test concerns the abstract multiplication table. Direct evaluation on the reduced series would give zero.

\paragraph{The global estimate.}
Use the fixed list $z=(e_j z_i)_{j,i}$, independent over $K(t)$. Replacing $P$ by its approximation of precision $m$ in \eqref{r-cubes}, applying $M$, and expanding in the $e_j$ gives a polynomial row on $z$ after clearing denominators. All operations after projector approximation use fixed tables. They cost bounded extra degree, and all denominators cleared have unit Gauss norm. Thus the row has degree $O(pm)$, is nonzero modulo the place by the preceding test, and evaluates to zero modulo $p^m$ coefficientwise. Here the chosen series are integral as Laurent series, so divisibility in the coefficient valuation gives precisely that assertion.

For the contact bound take the entire list $e_j w_a w_b w_c$. It satisfies a rational matrix system up to the common scalar $-3b$, by differentiating the products and using the basis tables. Lemma~\ref{r-contact} applies to the selected sublist. Lemma~\ref{r-det} now proves \eqref{r-sumtarget}. If $\tr A=0$, the determinant connection is trivial and $\tr\Psi=0$ by the exterior power rule for curvature. For $p>r$, a single eigenvalue is therefore zero.

\paragraph{The scalar lift.}
Assume regularity at the chosen branch and $\tr A=0$. Write $Y=h w$ with $h'=bh$, $h(0)=1$. At a good place with nilpotent curvature, the restriction of $\bar\nabla$ to the line of $\bar w$ has curvature zero. The coordinate $w_1=1$ makes this a free line, and the induced operator on its scalars is $\partial_t-b$. Thus $(\partial_t-b)^p$ vanishes modulo $p$ on the whole scalar power series ring. The same holds for $(\partial_t+b)^p$ because the two rank-one curvature scalars at odd $p$ are $\pm(\partial_t^{p-1} b+b^p)$.
It follows that $h^{(n)}(0)=((\partial_t+b)^n1)(0)$ is divisible by $p^{\lfloor n/p\rfloor}$. Consequently
\begin{equation}\label{r-loss}
        v_p([t^n]h)\ge-\sum_{j\ge2}\lfloor n/p^j\rfloor
                   \ge-\frac{n}{p(p-1)} .
\end{equation}
At the other good primes use $-n/(p-1)$ instead. The finite exceptional places have a linear cost by the bounds for $b\in\B$ and the scalar recursion. For instance scale the variable by a fixed local constant of sufficiently large valuation to make the new coefficient integral and apply the factorial bound. Taking common denominators through $n$ costs at most $\exp(O(n))$ by \eqref{r-sumtarget}, \eqref{r-loss} and convergence of $\sum_p\log p/(p(p-1))$. These estimates pass to $Y$ since $w\in\B^r$. Regularity gives exponential bounds at all complex embeddings. The linear system over a finite extension gives D-finiteness over $K(t)$ by restriction of scalars. This proves the $G$-function assertion.
\end{proof}

\begin{cor}[Riccati equations]\label{r-ric}
Suppose $a,b,c$ are rational over a number field, regular at zero. Let $y\in\B$ be a power series with $y'=a+by+cy^2$. Either $y$ is algebraic or the column
\[
            Y=h\binom{1}{y},\qquad h(0)=1,\qquad
            \frac{h'}{h}=-\frac b2-cy
\]
consists of $G$-functions. Its trace-free matrix is
\[
                          A=\begin{pmatrix}-b/2&-c\\a&b/2\end{pmatrix}.
\]
In the second case this matrix satisfies Galochkin's condition. It is regular singular with rational local exponents. Thus an irregular singularity or an irrational exponent of this linear system suffices to force algebraicity of $y$.
\end{cor}
\begin{proof}
Transcendence makes $1,y$ independent over $k$. Apply Theorem~\ref{r-projective}. The two entries of $Y$ are independent over $\kbar(t)$, so the system version of the Chudnovsky theorem applies. The last assertion is the regular-singularity and rational-exponent theorem of Katz for $G$-operators \cite{Lep,FJ}. Equivalently choose a cyclic row for the rational system. The resulting scalar solution has minimal order two by independence, so the scalar theorem applies to the whole differential module.
\end{proof}

\begin{exm}[An irregular family]
For every nonconstant $P\in\Q[t]$ consider
\[
                       y'=P(t)-y^2,\qquad y(0)\in\Q.
\]
The lift has $h''=P(t)h$. Infinity is irregular by the regular-singularity test in the variable $1/t$. Thus a solution in $\Z[1/N][[t]]$ must be algebraic and in fact rational. To see the last step, the linear equation has an entire fundamental matrix and $y=h'/h$ is single-valued meromorphic on the plane. An algebraic such function is rational by the local Puiseux expansion at infinity. For odd $\deg P$, no rational solution exists. If $y$ grows at infinity, the leading degree of $y'+y^2$ is even, and a bounded rational $y$ cannot produce $P$. Hence every rational initial value in odd degree gives infinitely many denominator primes.
\end{exm}

\panel{IV}{Schwarzian comparisons}

\section{Three singularities and triangle equations}\label{s-intro}
All characteristic-zero algebraic data are over $K=\overline{\Q}$ unless indicated otherwise. Write
\[
 \Sch(y)=\frac{y'''}{y'}-\frac32\left(\frac{y''}{y'}\right)^2,\qquad
 h^*Q=\Sch(h)+Q(h)(h')^2.
\]
A potential $Q$ is a rational projective connection on a projective line. In an affine coordinate it is a rational function and under a change of coordinate it transforms by the displayed rule. A singularity is a pole, using $z^{-4}Q(1/z)$ at infinity. A logarithmic singularity means a regular singular point of
\begin{equation}\label{s-normal}
                       u''+\tfrac12 Q u=0
\end{equation}
with a nonzero logarithmic term in a local fundamental system. A repeated indicial root always gives one. The definition is invariant under changes of projective coordinate. The definition concerns the local solutions.

Choose ordinary finite marks $t_0,a$ of $P,Q$, respectively. Fix $a,b,c,t_0\in K$ with $b\ne0$, and consider the unique series in $x=t-t_0$ satisfying
\begin{equation}\label{s-ode}
                  y^*Q=P,\qquad
        y(t_0)=a,\quad y'(t_0)=b,\quad y''(t_0)=c.
\end{equation}
For a finite place $\fr$ of a number field of definition let $\nv(y)$ be the first index of a nonintegral coefficient, infinity if none. Let $\nu_p$ denote the minimum over places above $p$. Finite changes of the number field do not affect this minimum. The order of failure at a place may depend on the initial jet.

\begin{thm}[Three singularities]\label{s-main}
Suppose $P$ and $Q$ each have at most three singularities. Suppose that at least one of the following holds.
\begin{enumerate}
\item There is a logarithmic singularity on either side.
\item At every sufficiently large rational prime, at some place above it at least one normal equation has nonzero $p$-curvature over the residue function field.
\end{enumerate}
The second hypothesis can also omit a set of rational primes of natural density zero. If the fixed solution of \eqref{s-ode} is transcendental over $K(t)$, there exists $B>0$ such that
\begin{equation}\label{s-weight}
        \liminf_{X\to\infty}\frac1{\log X}
             \sum_{\substack{p\le X\\\nu_p(y)\le Bp}}\frac{\log p}{p}>0 .
\end{equation}
In particular for rational data the answer to Litt's Problem 1 is affirmative in this family. For algebraic solutions only finitely many primes fail, by Eisenstein's theorem.
\end{thm}

A model with all three possible singularities at $0,1,\infty$ is
\begin{equation}\label{s-triangle}
 P_{\lambda,\mu,\eta}(t)=
 \frac{1-\lambda^2}{2t^2}+\frac{1-\mu^2}{2(t-1)^2}
       +\frac{\lambda^2+\mu^2-\eta^2-1}{2t(t-1)} .
\end{equation}
Here $\lambda,\mu,\eta$ are the exponent differences, including the value $1$ at any ordinary point added to the list. A choice of fractional linear coordinates on each side is allowed. The main theorem includes comparisons of any two hyperbolic triangle groups with a cusp on at least one side, in their ordinary coordinate charts. The jets need not arise from a correspondence of groups.

\begin{cor}[Every ordinary mark for a nonarithmetic triangle]\label{s-nonarith}
Suppose one potential is of hyperbolic triangle type and is nonarithmetic, and take the other to be any rational potential. For each transcendental solution of \eqref{s-ode} there is a fixed $B$ and a reduced residue class of primes such that $\nv(y)\le Bp$ at every place above all sufficiently large primes in that class.
\end{cor}

For a hyperbolic triangle group of signature $(m_1,m_2,m_3)$ write $F_\triangle$ for its invariant trace field, generated over $\Q$ by the three $\cos^2(\pi/m_i)$ and the product of the three $\cos(\pi/m_i)$. Use $1/\infty=0$.

\begin{cor}[Two triangles]\label{s-twotri}
For two hyperbolic triangle potentials the conclusion \eqref{s-weight} holds for every transcendental comparison except possibly when both groups are compact arithmetic and have the same invariant trace field different from $\Q$. If the fields differ and both groups are arithmetic, a whole progression of primes fails at all sufficiently large members, at every place.
\end{cor}

For example, use $P=Q=P_{1/2,1/5,0}$. Every transcendental solution fails through $Bp$ at each sufficiently large prime $p\equiv 2,3\bmod 5$. Testing the first curvature at a single marked point need not decide it.

\begin{thm}[An exact special case]\label{s-front}
For any hyperbolic triangle potential $P=Q$, at any ordinary mark $t_0$, fix
\[
        y(t_0+x)=t_0+x+\gamma x^2+O(x^3),\qquad \gamma\ne0 .
\]
For all sufficiently large primes $p\equiv1\bmod 2\operatorname{lcm}_{m_i<\infty}m_i$ the first nonintegral coefficient at each place has index $p+1$ or $2p+2$ and valuation $-1$. Both possibilities are necessary even for one fixed rational jet. For general prime classes Theorem~\ref{s-depth} replaces $p$ in these indices by $p^{f(p)}$, with an explicit $f(p)$ determined by the three orders. In particular $(2,3,7)$ has $f(p)=3$ for $p\not\equiv\pm1\bmod 7$.
\end{thm}

For any rational potential with at most three singularities, Corollary~\ref{s-threecomplete} gives \eqref{s-weight} for every transcendental tangent comparison. The full-series argument of Section~\ref{s-all} also applies to these same tangent germs. Together with Section~\ref{s-self} it gives a failure at \emph{every} sufficiently large place for every hyperbolic triangle, including zero-curvature places. It also applies with more than three singularities, for example to four nonlogarithmic singularities all of difference $1/2$ with an arbitrary algebraic accessory parameter and any ordinary mark.

\paragraph{Prior ideas and proof strategy.}
The arithmetic of mirror maps at logarithmic points of hypergeometric equations has been studied using Dwork congruences, including the classification of arithmetic triangles with a cusp \cite{MS}. Our marked points are ordinary on both sides. The positive-characteristic geometry of projective connections has a substantial literature, notably Mochizuki's work on nilpotent indigenous bundles \cite{Moch}. We give the local connection calculations here to specify exactly what can be read from a single characteristic-zero Taylor expansion. We use the arithmetic triangle criterion of Takeuchi \cite{Tak}, the curvature formula of Katz \cite{Katz}, and standard elliptic and quaternionic moduli. The arithmetic subgroup argument is given in the appendix.
\section{When a bounded quadratic relation is possible}\label{s-extract}
Call a germ separated in this section if there are nonzero rational functions $R,T$ over $K$ with
\begin{equation}\label{s-sep}
                      R(t)=T(y)y'^2.
\end{equation}
This usage concerns one equality of quadratic differentials. Below, the fixed solution is always locally invertible.

\begin{lem}\label{s-separation}
If a transcendental $y$ is separated, it satisfies \eqref{s-weight}. If it is also a solution of \eqref{s-ode}, both normal equations have an algebraic Riccati solution $r$ with $r'+r^2+P/2=0$ or the analogous equation for $Q$.
\end{lem}
\begin{proof}
First take local primitives $u,v$ of $\sqrt R\,\dd t,\sqrt T\,\dd y$ on suitable branches. The signs can be arranged so their differentials agree on the graph. Write $P_R=\Sch(u)$ and $Q_T=\Sch(v)$, which are rational. By the chain rule $P-P_R=(Q-Q_T)(y)y'^2$. Since $t,y$ are algebraically independent, $(P-P_R)/R$ and $(Q-Q_T)/T$ are the same constant $c$. The ratio of solutions for $P$ can therefore be taken as $u$ if $c=0$ and $\exp(\gamma u)$ if $\gamma^2=-2c\ne0$. Indeed $\Sch(\exp(\gamma z))=-\gamma^2/2$. If the ratio is $w$, a solution of the normal equation is $(w')^{-1/2}$, whose logarithmic derivative is algebraic in both cases. The same applies to $Q$.

For the denominator assertion, use smooth projective curves for the two square roots, taking a component if necessary. The two nonzero differentials above are pullbacks of invariant differentials $\lambda_i$ on generalized Jacobians $J_i$ for suitable moduli \cite{Serre}. Use based Abel maps. The formal pair of points on the product of curves is generic since $t,y$ are independent. Its image $g$ in $G=J_1\times J_2$ is defined over a Laurent series field in a fixed root parameter $s$ of $x$. The invariant velocity $\theta$ of $g$, in a basis of $\Lie G$, satisfies
\[
                \theta=\sum_{i\ge i_0}v_i s^i\,\dd s,\qquad
            V=\Span_K\{v_i\}\subset\ker(\lambda_1-\lambda_2).
\]
The smallest connected algebraic subgroup with Lie algebra containing $V$ is $G$. Otherwise $g$ projects to a constant in the quotient, since its invariant velocity there vanishes. The product of the two curve images would lie in one coset by genericity, whereas their differences generate the product of the generalized Jacobians.

Choose finitely many $v_j$ spanning $V$. If $y$ passes through $Bp$ at a place, for $B$ large enough and $p$ large, one has
\begin{equation}\label{s-cartvel}
                           \bar v_j^{[p]}=\bar v_{p(j+1)-1}
\end{equation}
for all the chosen indices. Here $[p]$ is the restricted power on the Lie algebra. To justify the identity, for a reduced group-valued Laurent point take the Cartier operator on each invariant one-form. Evaluating on invariant vectors identifies the coefficients of the result with the $p$th roots of the corresponding restricted-power coefficients. This follows from the formula
\[
      (\lc\omega)(X)^p=\omega(X^{[p]})-X^{p-1}\omega(X)
\]
in the absolute Cartier convention. For a Laurent series the operator takes coefficients at $p(j+1)-1$ and extracts their $p$th roots. Pullback gives \eqref{s-cartvel}. One only needs the reduced point to the indicated precision. Replace $y$ by its integral truncation, lift the two square roots after removing their initial powers of $s$, and evaluate the fixed rational maps. The leading units and all fixed denominators remain units after removing finitely many primes. The Laurent expansions agree through the required indices, since a fixed rational operation, differentiation, or an implicit equation with unit derivative loses at most a fixed number of orders. No assumption on reduction of the remaining tail is needed.

Fixed equations for $V$ annihilate the coefficients on the right, so a prime that passes at all places has $\bar V^{[p]}\subseteq\bar V$. Theorem~\ref{s-arithgroup} gives \eqref{s-weight} because $V$ is proper and generates $G$.
\end{proof}

\begin{lem}[Finite detection]\label{s-det}
Suppose \eqref{s-sep} is impossible. For each fixed degree bound $d$ there is a fixed $l$ such that at every sufficiently large good place, no nonzero pair of rational functions of numerator and denominator degrees at most $d$ satisfies \eqref{s-sep} on the reduced jet through order $l$. We may clear denominators before testing.
\end{lem}
\begin{proof}
Parametrize each numerator and denominator by its coefficients, requiring all four polynomials to be nonzero. Use the finite affine charts given by making one coefficient of each a unit using an auxiliary inverse variable. Vanishing of all coefficients of the cleared equality gives an empty set over $K$, since $y$ is nonconstant and neither denominator vanishes identically. On each chart the unit ideal is generated by finitely many of the equations. Spread the resulting identities to obtain the conclusion. The same argument with two nonzero polynomial factors excludes a relation with only one side nonzero. Equivalently in that case one can use the bound on their orders at a mark with unit derivative.
\end{proof}

\section{An operation on a rank-two connection}\label{s-operation}
For the local calculations let $O$ be a complete unramified discrete valuation ring of mixed characteristic with perfect residue field $k$ of characteristic $p>3$. One can extend this field to an algebraic closure. Use rational or formal Laurent coordinates denoted by $z$. All changes of frame below are made over the corresponding local ring at $p$ or over the $p$-adic completion of $O((z))$ for comparisons of meromorphic germs, with inverse over that ring. At an ordinary point use $O[[z]]$. Rational gauges can be used in the field with Gauss valuation at $p$. Its valuation ring maps to this completed Laurent ring, since a polynomial that is a unit for the Gauss valuation has invertible reduction in $k((z))$. The explicit local pole estimates below use lifts in the uncompleted Laurent ring.

Use absolute Cartier, writing
\[
        \lc\left(\sum c_n z^n\,\dd z\right)
           =\sum c_{p(i+1)-1}^{1/p}z^i\,\dd z.
\]
It is natural for separable substitution and $\lc(h^p\omega)=h\lc(\omega)$. Its kernel consists of exact differentials. In a function field of one variable this follows by expansion in the $p$-basis $1,z,\ldots,z^{p-1}$. We use the convention $\nabla=\dd+A$ with $A$ a matrix of one-forms. The curvature of the reduction is
\[
              \psi(D)=\bar\nabla_D^p-\bar\nabla_{D^{[p]}} .
\]
It is Frobenius linear in $D$ and transforms by conjugation under gauge. These facts follow from the restricted-power formula for connections \cite{Katz}. In a coordinate $\partial=\partial_z$, the matrix is computed by iterating $\nabla_\partial$ on the frame since $\partial^p=0$. We start with the trace-free connection of \eqref{s-normal}. The curvature is traceless by the determinant connection. If $\det\psi\ne0$ then
\begin{equation}\label{s-first}
                    \big(\det\psi(\partial)\big)^{1/p}(\dd z)^2
\end{equation}
is a nonzero quadratic differential. In fact $\psi(\partial)$ is horizontal for the endomorphism connection, so the determinant has derivative zero. The $p$th root lies in the function field.

\subsection*{The first modification}
Assume now $\psi$ is nonzero nilpotent over the function field. Its kernel line $L$ equals its image and is horizontal. Over an ordinary local ring use the saturated line, including at a zero of $\psi$. Both line factors of $\bar E$ have zero curvature. Choose a determinant-one frame of the reduction with the first vector horizontal in $L$, and lift the frame with determinant one. The matrix has the shape
\begin{equation}\label{s-adapt}
                 A=\begin{pmatrix}p a& b\\p c&-p a\end{pmatrix}.
\end{equation}
Hereafter Cartier on lifted forms always means Cartier after reduction. The horizontal line generator exists by Cartier descent, also directly as follows. In a field a nonzero horizontal vector is obtained from a nonzero vector by the last nonzero iterate before the $p$th iterate on this line. In a regular local frame $v$ of $L$ at $z=0$ use $\bar\nabla_{\partial}^{p-1}(z^{p-1}v)$, a horizontal generator with value $(p-1)!\,v(0)$. Complete it to the required frame.

Put $E'=\{v\in E:\bar v\in L\}$. It has basis $e_1,p e_2$, with connection
\begin{equation}\label{s-change}
                  A'=\begin{pmatrix}p a& p b\\ c&-p a\end{pmatrix}.
\end{equation}
On the two reductions the only possible nonzero curvature entries are the upper entry $-(\lc b)(\partial)^p$ and the lower entry $-(\lc c)(\partial)^p$, respectively. Indeed in a strictly triangular system with just one off-diagonal entry the only contribution on a constant column to the $p$th iterate is its $(p-1)$st derivative. In particular $\lc b\ne0$. If $\lc c\ne0$, a second quadratic differential is
\begin{equation}\label{s-second}
                            (\lc b)(\lc c).
\end{equation}
It is intrinsic. For a new adapted first vector multiplied modulo $p$ by $h^p$, the two curvatures rescale their indicated entries by $h^{-2p}$ and $h^{2p}$. The two changes of basis are upper and lower triangular modulo $p$, respectively. Their diagonal entries agree. Thus the product also makes sense when zero.

\subsection*{Descent after zero curvature on the modified lattice}
When $\lc c=0$, choose a primitive of $-\bar c$ and lift it to $f$. In the frame of \eqref{s-change} replace the first vector by itself plus $f$ times the second. The new matrix is $pG$ with
\begin{equation}\label{s-descmat}
             G=\begin{pmatrix}
                a+fb & b\\
        (c+\dd f)/p -2fa-f^2 b & -a-fb
                     \end{pmatrix}.
\end{equation}
Define a connection in characteristic $p$ and a line by
\begin{equation}\label{s-descent}
              \nabla_*=\dd+\lc G,\qquad
              \mathcal L_*=\text{line spanned by the second vector}.
\end{equation}
The line is the descent of $pE/pE'$ in $E'/pE'$. It is transverse to this new connection at the generic point because the upper entry is $\lc b\ne0$.

Here is the independence check. In two frames of $E'$ horizontal modulo $p$ the transition matrix $T$ has reduction $U^{(p)}$ with entries the $p$th powers of the corresponding entries of $U$. Then
\[
       \lc\big(T^{-1}G T+T^{-1}\dd T/p\big)
                 =U^{-1}(\lc G)U+U^{-1}\dd U .
\]
Indeed, entrywise, $\lc(\dd T/p)=\dd U$ by writing each entry as a lifted $p$th power plus $p$ times a function. This uses $\lc(u^{p-1}\dd u)=\dd u$. The line transforms by the same $U$. This proves independence of the lifts, including the choice of primitive. All three operations are natural for a separable change of parameter lifted to characteristic zero. In particular pullback along a local formal diffeomorphism acts on the final answer by its ordinary reduction. Absolute Cartier removes the Frobenius twist of the coefficient functions.

\subsection*{The associated projective connection}
For a pair consisting of a rank-two connection and a line, choose a frame in which the line is spanned by the second vector. Write the horizontal equation as
\[
       Y'= \begin{pmatrix}a&b\\c&d\end{pmatrix}Y,\qquad b\ne0 .
\]
In this formula only, $a,b,c,d$ are scalar functions. The first coordinate satisfies $u''+r u'+s u=0$ with
\[
            r=-a-d-b'/b,\qquad s=-a'-bc+ad+a b'/b .
\]
Its projective potential is $2s-r'-r^2/2$. It is unchanged by multiplying $u$ by a scalar function. Thus it is independent of the adapted frame and it transforms by the Schwarzian rule, as can also be checked by substitution in the scalar equation. This calculation is an identity of differential rational expressions valid in characteristic $p>3$ and does not assume the existence of two horizontal formal solutions in that characteristic. Apply it to \eqref{s-descent} and write $Q_*$ for the resulting rational potential. The input \eqref{s-normal} will be called fixed by the calculation if $\psi$ is nonzero nilpotent, $\lc c=0$ and $Q_*=\bar Q$.

\begin{lem}[Bound on the poles]\label{s-poles}
For fixed rational input over a number field, the degrees of the coefficients of \eqref{s-first}, \eqref{s-second} and $Q_*-\bar Q$, whenever defined, are bounded independently of $p$. At an ordinary point with nonzero nilpotent generic curvature, write $j=\ord_z\psi(\partial)$ for the minimum entry order. Then $p\mid j$. If $Q_*$ is defined, its double-pole coefficient there is
\begin{equation}\label{s-jformula}
                             \frac{1-(1+j/p)^2}{2}.
\end{equation}
\end{lem}
\begin{proof}
The matrix $\psi(\partial)$ has entries with common denominator and numerator degrees $O(p)$. In the iteration each application of $\partial+A(\partial)$ increases the exponent of a fixed polynomial denominator by at most one and numerator degrees by a bounded constant. This proves the assertion for \eqref{s-first}. At an ordinary mark use the regular construction above. Then $j=p\ord_z(\lc b)$ and \eqref{s-second} is regular. When $\lc c=0$ a regular primitive exists since the coefficients at indices $ip-1$ vanish after reduction. Thus the descended matrix is regular and its upper entry has order $j/p$. In the scalar formula for the projective potential, $s$ has at most a simple pole and $r$ has residue $-j/p$, with $j/p$ the integer quotient. This gives \eqref{s-jformula}. The number of ordinary points with $j>0$ is bounded, since each such point uses at least $p$ zeros in a nonzero rational entry of degree $O(p)$. Use a second projective chart for infinity.

At any of the fixed remaining points, choose a regular determinant-one local frame adapted to the saturated reduction line, before making its generator horizontal. In that frame the connection has poles of some bounded order $r_0$ independent of the prime. On the line the solution is a nonzero Laurent series in the residue field. Multiply that series by a $p$th power to arrange order between zero and $p-1$. Scale the frame by lifts of the series and its inverse on the two diagonals. In \eqref{s-adapt} all pole orders are now at most $r_0+2p+1$. Division by $p$ does not alter the Laurent support when performed on a divisible series. A primitive of $-\bar c$, if it exists, can be chosen with poles of at most this same order by Laurent integration. Its lift can have the same pole bound. Therefore all entries in \eqref{s-descmat} have pole orders $O(p)$ and their Cartier images have bounded pole orders. A logarithmic derivative has at most a simple pole. The scalar formula finishes the proof. The local constructions agree with the rational ones by the independence check over Laurent fields.
\end{proof}

\section{What a single Taylor prefix implies}\label{s-tests}
A change $t\mapsto y(t)$ identifies the two trace-free normal systems in \eqref{s-ode}. On solution columns the transformation is
\begin{equation}\label{s-gauge}
              u \longmapsto \frac{u(y)}{\sqrt{y'}} ,
 \qquad
     \begin{pmatrix}
       (y')^{-1/2}&0\\
       -y''/(2(y')^{3/2})&(y')^{1/2}
     \end{pmatrix}
\end{equation}
on values and first derivatives. The determinant is one. Direct differentiation proves the identity without requiring analytic continuation. The induced coefficient rule for the two quadratic differentials is $R(t)=T(y)y'^2$. The comparison of the descended potentials, after subtracting the initial comparison, has exactly the same form for the differences.

\begin{prop}[A simultaneous necessary condition]\label{s-fixed}
If the fixed germ $y$ is not separated, then there is a constant $B$ such that at every sufficiently large place with $\nv(y)>Bp$ either both curvature matrices are identically zero or both potentials are fixed by the calculation in Section~\ref{s-operation}.
\end{prop}
\begin{proof}
We justify comparison using only a prefix. Replace the germ by the polynomial truncation through $N=\lfloor Bp\rfloor$, denoted $h$. The initial linear coefficient is a unit. At good places \eqref{s-gauge} is an integral formal gauge for $h$ after choosing the initial square root in an unramified extension. The gauged pullback of the $Q$ system and the $P$ system agree modulo $x^{N-2}$, since the Schwarzian involves at most three derivatives. We may compare two integral connection matrices which agree in this sense.

Their reduced curvatures agree through order $N-p-3$ by iteration. A nonzero curvature of either equation has order $O(p)$ at the mark. This remains true after the pullback and gauge, since the derivative is a unit. The same argument applies to a nonzero determinant. Thus for large fixed $B$ zero, nonzero nilpotent and invertible generic curvature are distinguished. In the invertible case the two nonzero quadratic differentials \eqref{s-first} agree after pullback through at least $N/p-O(1)$ by taking the $p$th root. Lemmas~\ref{s-det} and \ref{s-poles} exclude this.

Consider the nilpotent case. We give the precision details since a pole of an auxiliary frame could otherwise invalidate this implication.
\begin{enumerate}
\item At the mark the two image lines admit regular generators agreeing through $N-O(p)$ in reduction. Take the same nonzero leading column of curvature on both sides and divide by $x^j$, where $j=O(p)$ is the common order. To make them horizontal apply $\bar\nabla_\partial^{p-1}$ to $x^{p-1}$ times the generators. This loses at most another $p-1$ coefficients. Both new vectors are units in the sense that one component is a unit.
\item Use the same pivot to complete the two vectors to determinant-one frames. Lift the first vectors coefficient by coefficient with identical lifts wherever they agree and use the determinant-one completion also over $O$. The new matrices agree through $N-O(p)$ over $O$. In particular division of divisible entries by $p$ preserves agreement in that range. After applying Cartier the products \eqref{s-second} agree through $N/p-O(1)$. A nonzero product on either side is impossible by the bounded-degree test. Thus $\lc c=0$ on both sides since $\lc b$ is nonzero.
\item For the primitives of $-\bar c$ set the arbitrary coefficients in degrees divisible by $p$ to zero and again take matching lifts. The matrices $G$ agree through $N-O(p)$ and their Cartier images agree through $N/p-O(1)$. The order of the upper coefficient of either descended matrix is $j/p=O(1)$. Hence the two scalar projective potentials agree in the same range up to another bounded loss, including all terms of any polar part.
\end{enumerate}
All implicit losses are independent of $B$ and of the prime. By naturality the last equality is the comparison of $P_*$ and $h^*Q_*$ in reduction. Subtract the original equation and clear the bounded denominators. The resulting equality for $P_*-\bar P$ and $Q_*-\bar Q$ can be tested by Lemma~\ref{s-det}, since the coefficients of $h$ needed there are the corresponding coefficients of $y$. For fixed sufficiently large $B$ both differences must vanish.
\end{proof}

In particular the conclusion is local in the prime and applies to the very same ordinary jets, without any hypothesis on the other solutions. It is stronger than comparison of the values of the two first curvature matrices at the marks.

\section{Local exponents and the order of the curvature}\label{s-local}
We now work out the restrictions imposed by being fixed. All orders of matrix-valued sections are minima of entry orders in regular frames. Write $\theta=z\partial_z$ in a local projective coordinate. At a regular singular point the logarithmic frame of solution columns $(u,\theta u)$ has coefficient matrix
\[
                B=\begin{pmatrix}0&1\\ -z^2 Q/2&1\end{pmatrix},
             \qquad \theta Y=B Y .
\]
Write $n=\ord_z\psi(\theta)$ in this frame. Its entries are regular there and a nonzero matrix has $n=O(p)$ by the same degree argument. At ordinary points we continue to use $\partial_z$ and the ordinary frame $(u,u')$.

\begin{lem}\label{s-sing}
A logarithmic singularity forces nonzero curvature at every sufficiently large place. If the potential is fixed at an infinite set of places of unbounded residue characteristic, it has only regular singularities. For a logarithmic point of a fixed potential the exponent difference is zero and $n=0$, for all sufficiently large such places. At all ordinary points the curvature is nowhere zero for sufficiently large such places.
\end{lem}
\begin{proof}
A nonzero nilpotent curvature has a horizontal solution over the residue function field because its kernel line has zero curvature. Zero curvature also gives a nonzero solution, by the same nilpotent iteration on a rational vector. A pole of order greater than two in the scalar normal form permits no nonzero Laurent solution, by comparing the lowest exponents. The assertion includes infinity, on replacing $u(t)$ there by $z u(1/z)$. Formula \eqref{s-jformula} and boundedness of $j/p$ give $j=0$ at all ordinary points of a fixed potential for large $p$.

We describe the logarithmic calculation including nonzero integral differences. Pass to $z=s^2$ and pull back the original trace-free connection. With the logarithmic derivative $\theta_s$ the two indicial exponents for the scalar equation now have difference $2m$ for an integer $m\ge0$. After a meromorphic change of frame one can arrange
\begin{equation}\label{s-log}
            \nabla=\dd+\big(U+O(s)\big)\dd s/s,\quad
                      U=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\end{equation}
Here the pullback of the connection itself is used. Its original solution columns $(u(z),\partial_z u(z))$ have integral powers of $s$ up to logarithms, since the exponents in $z$ are $(1\pm m)/2$. No square root of the derivative of the covering is needed. The associated projective potential transforms by the Schwarzian rule, as proved by scalar elimination above.

Here are details constructing \eqref{s-log} for that pullback. In a constant-determinant horizontal frame the local Frobenius solutions have a fundamental matrix $T(s)\exp(-U\log s)$ with $T$ meromorphic of constant nonzero determinant, after a constant change of columns. This follows directly by the ordinary regular singular recursions, since the two exponents after pullback are integers and the logarithm is nonzero. All coefficients required for any fixed truncation are algebraic. Equivalently choose the nonlogarithmic solution, and use reduction of order for the second with integrand given by the reciprocal square of the first in the original coordinate. The logarithmic coefficient is a fixed nonzero residue. Truncating the entries of $T$ sufficiently far and normalizing the determinant gives a meromorphic gauge over a number field with \eqref{s-log}. Indeed the ratio to the exact gauge can be made $I+O(s^2)$ after a constant normalization and the logarithmic derivative preserves this order. Only finitely many primes need be omitted.

In this model the curvature at $s=0$ on $\theta_s$ is $U^p-U=-U$ in odd characteristic. Thus the original curvature is nonzero. In the fixed case the kernel is saturated and reduces at zero to the first coordinate line. A local horizontal generator of the line can be chosen with that constant value. Its scalar residue is zero, so the induced connection on the line is ordinary in $\partial_s$ coordinates. Complete to an adapted frame reducing to the identity at zero and lift it with that same constant value. In \eqref{s-adapt} only $b$ has nonzero residue, equal to one. The forms $a,c$ are regular. If $\lc c=0$, the lifted primitive in \eqref{s-descmat} can have zero constant term. Thus the descended connection has only its upper entry with a simple pole and nonzero residue. Its associated projective potential has double-pole coefficient $1/2$ by the scalar formula. The initial pulled-back potential has coefficient $(1-4m^2)/2$, forcing $m=0$ for large $p$. In the original logarithmic frame the repeated indicial root has a nontrivial Jordan block, so the constant curvature there is nonzero. Hence $n=0$.
\end{proof}

\begin{lem}[A tame cover]\label{s-angle}
Let $\lambda>0$ be the rational exponent difference at a nonlogarithmic regular singularity. At sufficiently large fixed reductions in the sense of Section~\ref{s-operation},
\[
                       |n-p\lambda|\le\lambda .
\]
If $0<\lambda<1$, then
\begin{equation}\label{s-sign}
                     n=(p+1)\lambda\quad\text{or}\quad n=(p-1)\lambda .
\end{equation}
In particular $p\equiv\pm1$ modulo the denominator of $\lambda$ in lowest terms.
\end{lem}
\begin{proof}
Choose $d$ such that $e_\pm=d(1\pm\lambda)/2$ are integers and put $z=s^d$. In the $z$ logarithmic frame the horizontal fundamental matrix is
\[
                     U(s)\diag(s^{e_-},s^{e_+})
\]
with $U$ invertible regular at zero. The leading columns are the two distinct indicial eigenvectors. This description also holds at an apparent singularity with distinct integral exponents after the indicated covering. As in the logarithmic calculation, replace $U$ by a fixed sufficiently long truncation, with determinant adjusted to agree with the exact determinant. In this frame the determinant is a nonzero constant after removing the two powers, by the Wronskian. The new gauge trivializes the pole of the pulled-back connection, since the error can be made $I+O(s^2)$ after conjugating by the diagonal powers. The change from the original ordinary frame has constant determinant, which can be normalized to one. In making the truncation one may first normalize one column by a constant and then change one entry using a unit cofactor to give exactly the required determinant.

Let $j$ be the order of the curvature on $\partial_s$ in this regular frame. Naturality applies over the Laurent field, even though the map ramifies at the center. Formula \eqref{s-jformula} for the descended structure gives
\[
                        (1+j/p)^2=(d\lambda)^2\pmod p .
\]
Here $j/p$ is a nonnegative integer bounded independently of the prime. Indeed the original matrix has degree $O(p)$ and the cover and gauge are fixed. We obtain $p+j=pd\lambda$ for large $p$. On $\theta_s$ the order in the regular frame is $p+j$. In the original logarithmic frame pulled back to $s$ the order is $dn$, since $\theta_s=d\theta_z$. Conjugation by a regular invertible matrix preserves the minimum entry order. The diagonal powers change it by at most $e_+-e_-=d\lambda$, in either direction. This proves the inequality. In particular the argument does not require the same entry to attain the minimum in both frames.

For $0<\lambda<1$, horizontality of $\psi(\theta_z)$ for $\theta_z$ gives at its first coefficient $nM=[B(0),M]$. Indeed this curvature commutes with $\nabla_{\theta_z}$ as $\theta_z^{[p]}=\theta_z$. Hence $n\equiv0,\lambda$ or $-\lambda$ in the residue field. Write $\lambda=a/d_0$ in lowest terms. The integer $d_0 n$ is within $a$ of $pa$ and congruent to $0,a$ or $-a$ modulo $p$. The middle value $pa$ in that interval is not divisible by $d_0$. This proves \eqref{s-sign}.
\end{proof}

\begin{prop}[A degree and parity constraint]\label{s-parity}
Let $D$ be the reduced divisor of singularities, of degree $r$, of a rational regular singular projective connection. For all large primes where the potential is fixed by the calculation,
\[
             \sum_{z\in D} n_z=p(r-2)+2\deg L-r\ \le\ (p-1)(r-2).
\]
In particular the sum is even.
\end{prop}
\begin{proof}
Compactify the ordinary two-dimensional column bundle on $\PP^1$ by the logarithmic frames $(u,\theta u)$ at the poles, with $\theta$ in the local coordinate. At infinity change to $z u(1/z)$ and its $z$ derivative before using the logarithmic frame when needed. The determinant of the coordinate transition at infinity before this last operation is a nonzero constant. Each logarithmic change multiplies the determinant of solution coordinates by a uniformizer, so the determinant line of the bundle $E$ has degree $r$. The first coordinate defines a surjection $E\to\mathcal O(1)$, since its coordinates change by $z$ at infinity. The saturated line $L=\ker\psi$ has nonzero image in this quotient. Otherwise it would be the vertical line, which is not horizontal on the ordinary chart by the first row of the companion equation. Thus $\deg L\le1$.

The curvature is a nonzero section of the line bundle
\[
                  \Hom(E/L,L)\otimes(\Omega^1_{\PP^1}(\log D))^{\otimes p}.
\]
It has no zeros outside $D$ by Lemma~\ref{s-sing}. At a pole the vanishing order of the section is the matrix order in the logarithmic frame since the line is saturated. Taking degrees proves the formula.
\end{proof}

\section{The residual three-point list}\label{s-list}
For a contradiction suppose \eqref{s-weight} fails and $y$ is transcendental. Choose $X_i\to\infty$ so fast that the sum normalized by $\log X_i$ for the cutoff $ip$ is less than $1/i$. A set of primes is called negligible if its normalized weight tends to zero along this sequence. A fixed finite union of negligible sets is negligible. A positive natural density, or even positive lower natural density, precludes negligibility by partial summation. By Lemma~\ref{s-separation} the germ is not separated. By Proposition~\ref{s-fixed} and Lemma~\ref{s-sing}, under either hypothesis of Theorem~\ref{s-main} both potentials are fixed by the calculation at least at one place above each prime outside a negligible set. If one singularity is logarithmic this holds at every such place. This convention persists after a fixed finite extension.

First all singularities are regular. The exponent differences are rational. For this last assertion we also use the other places, where the curvature is either zero or nilpotent by Proposition~\ref{s-fixed}. Indeed the logarithmic residue matrix $B(0)$ has eigenvalues $\rho_i$. At the pole, the curvature on $\theta$ has constant term $(-B(0))^p+B(0)$. Nilpotence forces $\rho_i^p=\rho_i$. If an algebraic $\rho_i$ is not rational, choose an automorphism moving it in a finite Galois field. Chebotarev supplies a positive density of rational primes with a place inducing that automorphism, contradicting the equality outside the divisors of the fixed difference. Choose the signs of the rational differences so they are nonnegative.

The degree constraint rules out $r<2$. For $r=2$ both differences must vanish. This is the Euler case, represented in \eqref{s-triangle} by $0,0,1$ after adding an ordinary point. For $r=3$ the tame-cover inequality and the logarithmic calculation give
\begin{equation}\label{s-angles}
                        \lambda+\mu+\eta\le1 .
\end{equation}
Difference $1$ at a genuine pole is impossible. Without a logarithm a difference of one gives a locally univalent meromorphic ratio and the projective connection is ordinary. With a logarithm use Lemma~\ref{s-sing}. A projective connection on the line with three possible poles of order at most two is uniquely determined by the double-pole coefficients. The difference would be a quadratic differential with at most three simple poles, hence zero. This proves the normal form \eqref{s-triangle}.

At a nonzero difference in $(0,1)$, every unit class modulo its denominator $m$ must be $\pm1$ by \eqref{s-sign} and Dirichlet's theorem with the prime number theorem in progressions. Thus $m\in\{2,3,4,6\}$. We address equality in \eqref{s-angles} separately. In the strict case, let a zero difference be denoted by $\infty$ when angles are recorded as their reciprocals.

\begin{prop}\label{s-shortlist}
Under the contradiction hypothesis each strict case is, up to permutation, one of
\[
\begin{array}{c|l}
\text{zero differences}& \text{reciprocals of the differences}\\ \hline
3 &(\infty,\infty,\infty)\\
2 &(2,\infty,\infty),\ (3,\infty,\infty),\ (3/2,\infty,\infty)\\
1 &(2,3,\infty),\ (2,4,\infty),\ (2,6,\infty),
          \ (3,3,\infty),\ (4,4,\infty),\ (6,6,\infty)\\
0 &(2,4,6),\ (2,6,6),\ (3,4,4),\ (3,6,6).
\end{array}
\]
The exceptional entry $3/2$ denotes exponent difference $2/3$. That potential is a degree-two pullback of the $(2,3,\infty)$ potential.
\end{prop}
\begin{proof}
The positive possibilities are $1/2,1/3,2/3,1/4,3/4,1/6,5/6$. If $1/2$ occurs, the strict sum bound leaves only the listed possibilities by inspection. Otherwise each denominator $m$ determines a unique sign in \eqref{s-sign} at large primes. For $m=3$ the resulting integer is even. For $m=4$ it is odd precisely for $p\equiv3,5\bmod 8$, and for $m=6$ precisely for $p\equiv5,7\bmod12$. Each numerator in the last two cases is odd. The prime classes $11$ and $7$ modulo $24$ isolate the two parities, respectively. Proposition~\ref{s-parity} forces each of the counts of denominators $4,6$ to be even. The strict sum bound now gives the table. For $2/3,0,0$ take the double cover branched over the differences $1/3$ and $1/2$ of the modular triangle. The latter point becomes ordinary, and the cusp has two preimages. The uniqueness just proved identifies the potential.
\end{proof}

The same reasoning proves Corollary~\ref{s-nonarith} for a triangle with a cusp directly. A hyperbolic triangle with a cusp has no algebraic Riccati solution, since a finite orbit of lines would give a finite invariant set for its nonelementary projective monodromy. Thus a transcendental comparison is not separated by Lemma~\ref{s-separation}. Its cusp forces nonzero curvature. If it is nonarithmetic, the list of Takeuchi \cite[Theorem 3]{Tak} excludes all the integral reciprocal triples with a cusp in the table. Hence one fixed progression violates the denominator or parity condition at every sufficiently large prime. Apply Proposition~\ref{s-fixed}. This argument imposes no condition on the other potential beyond rationality.

\section{Arithmetic triangles and their marked period lines}\label{s-period}
We explain the arithmetic input for the table, including the compact entries. Only indefinite quaternion algebras over $\Q$ are needed. We allow $D=M_2(\Q)$ and use squares of elliptic curves in that case. The notation $D$ hereafter denotes an algebra acting on cohomology, replacing a given endomorphism algebra by its opposite if required by contravariance. A surface with an embedding of such an algebra into its rational endomorphisms will be called a surface with quaternion multiplication.

\begin{lem}\label{s-family}
For each strict case of Proposition~\ref{s-shortlist}, and on a finite algebraic cover unramified at the chosen ordinary mark on a suitable branch, there is a family of abelian surfaces with quaternion multiplication. Its weight-one de Rham bundle has the form
\[
              H=W\otimes V,\qquad F^1 H=W\otimes F,
              \qquad \dim W=\dim V=2,\quad \dim F=1 .
\]
Here $D\otimes K=\End(W)$ acts on the first factor, which is constant, and the connection is induced by that on $V$. In flat coordinates the Hodge line $F$ has the given projective potential. Its derivative, the Kodaira--Spencer map $F\to V/F$, is nonzero at the mark. All these algebraic data, including the marked fibre, may be taken over a number field.
\end{lem}
\begin{proof}
First take the actual triangle triples. For the four compact entries the field in Takeuchi's criterion \cite[Theorem 1]{Tak} is $\Q$. In fact each squared cosine of a triangle angle is rational, and the product of the three cosines is rational by the table. Thus the groups are arithmetic with defining quaternion algebra over $\Q$. The indicated noncompact groups are commensurable up to conjugacy with the modular group \cite[Theorem 3]{Tak}. For all of them, intersect the group with a torsion-free sufficiently small level subgroup of the norm-one group of an order. On the upper half-plane this gives a finite covering in the orbifold sense. The coordinates $0,1,\infty$ downstairs denote the three special points.

We recall the standard moduli input for this step \cite{QM,BL}. An indefinite division quaternion algebra over $\Q$, a maximal order and sufficiently small level give a Shimura curve carrying a family of polarized abelian surfaces with the order action, over a number field. Over the upper half-plane the lattice can be taken, up to a fixed rational isogeny, as the order applied to the column $(\tau,1)^{\mathsf t}$ using a real splitting of the algebra. In the split case use the square of the universal elliptic curve with level. We need only a common finite cover with the triangle quotient. It need not be a congruence subgroup of the triangle group. After compactification the map from the common cover to the triangle line is branched only over $0,1,\infty$, hence has a model over $K$ by the three-point covering theorem. The map to the level curve also descends. Choose the latter of genus at least two by increasing level, which is possible by the hyperbolic area formula, or the genus formula for principal modular level in the split case. A nonconstant map between the two fixed compact curves with this target has zero infinitesimal deformations since the pullback tangent bundle has negative degree. It is therefore an isolated point of a finite type scheme of maps of its degree and is defined over $K$. The marked points avoid the orbifold branch locus.

On de Rham cohomology use the constant matrix units of the split algebra over $K$. They are horizontal and respect the Hodge filtration. This gives the stated decomposition, including the Hodge line. The lattice description shows that in flat coordinates this line is the coordinate $\tau$ up to a constant fractional linear change. Indeed the periods of the two invariant one-forms are the two components of the columns $M(\tau,1)^{\mathsf t}$ as $M$ runs over a basis of the order. Under the matrix-algebra decomposition the varying factor is just the line represented by $(\tau,1)^{\mathsf t}$. The same calculation works for an elliptic square. The Schwarzian of the local inverse uniformizing map is single-valued by projective invariance. At an elliptic point of order $m$ its double-pole coefficient is $(1-1/m^2)/2$ by the local branching. A cusp has coefficient $1/2$ by the logarithmic coordinate. Hence the potential is exactly \eqref{s-triangle}. The derivative at any ordinary mark is nonzero.

For the double-cover entry pull back from the modular triangle after the degree-two map of Proposition~\ref{s-shortlist}. At the extra ordinary point above order two, the upstairs ramification index matches the index of the torsion-free cover, so their normalized fibre product projects unramified to our line there. The local developing coordinate has nonzero derivative there as well. This proves the assertion at every permitted mark.
\end{proof}

\subsection*{The marked curvature calculation}
At good places write $H=H^1_{\DR}(A)$ for the de Rham space of the marked surface, $F_H=F^1H$ and $T_H=H/F_H$. On reductions let
\[
         C:T_H^{(p)}\lhook\joinrel\longrightarrow H,\qquad
         V_0:H\twoheadrightarrow F_H^{(p)}
\]
be the maps induced by Frobenius and Verschiebung. We use bars implicitly on reduced spaces. The image of $C$ equals the kernel of $V_0$ and is the conjugate subspace. The two maps are functorial for all algebraic endomorphisms, using the twist on the indicated side. On $H$ the curvature at an ordinary parameter direction is
\begin{equation}\label{s-katz}
                           -C\,\KS^{(p)}\,V_0
\end{equation}
where $\KS:F_H\to T_H$ is the connection applied to the Hodge filtration and projected to the quotient in that direction. In particular it has rank two and its image is the conjugate subspace. It is the identity on $W$ tensored with a nonzero nilpotent matrix $N$ on $V$.

We recall the calculation of \eqref{s-katz} to specify all the twists. It is the degree-one case of Katz's formula \cite[Theorem 3.2]{Katz}. Work in a Hodge-adapted integral frame on a smooth formal disc, with coordinate $x$ centered at the mark. The degree-one crystalline Frobenius for the lift $x\mapsto x^p$, with unramified coefficient Frobenius $\sigma$, has integral horizontal matrix $\Phi(x)$, with $p\Phi(x)^{-1}$ integral. Modulo $p$ it kills the twisted Hodge columns and gives $C$, while $p\Phi(0)^{-1}$ induces $V_0$ modulo $p$. These are the degree-one de Rham and crystalline comparison for abelian schemes, or the relative Frobenius and Verschiebung sequence \cite{BO,MM,LL}. For normalized horizontal transport $Y$ with $Y(0)=I$, horizontality gives
\[
                     Y(x)=\Phi(x)Y^\sigma(x^p)\Phi(0)^{-1}.
\]
Take $p[x^p]$ and reduce. The term $[x^p]\Phi(x)\cdot p\Phi(0)^{-1}$ vanishes because the Hodge columns vanish in reduction. The other term is $C$ composed with the twist of the Hodge-to-quotient block of $Y'(0)$ and then $V_0$. This block is $-\KS$. Finally $p[x^p]Y$ reduces to the curvature at zero since $(p-1)!\equiv-1$ and the $p$th derivative matrix of horizontal columns is the negative of the curvature. This gives \eqref{s-katz}. The same computation in the split case uses the actual elliptic square. In the division case no identification of a chosen algebraic idempotent with its Frobenius twist has been made.

\begin{lem}[What the comparison transports]\label{s-marks}
Suppose both potentials belong to the strict list. At the two marked fibres index the $P$ side by $1$ and the $Q$ side by $2$. There is a fixed projective linear map $d:V_1\to V_2$ over $K$ matching the Hodge lines in flat coordinates along \eqref{s-ode}. Identify directions at the two marks using $\dd y/\dd t=b$. For any linear representative, writing $d_T,d_F$ for the induced maps at the marks, one has
\begin{equation}\label{s-KSeq}
                  \KS_2 d_F=d_T\KS_1\qquad\text{on the two planes}.
\end{equation}
At all sufficiently large places where the jet of $y$ is integral through $p+2$,
\begin{equation}\label{s-Meq}
                               N_2d=dN_1 .
\end{equation}
\end{lem}
\begin{proof}
The two nonconstant developing maps after substitution have equal Schwarzian, hence are related by a constant projectivity. In algebraic frames normalized at the marks the developing maps have algebraic Taylor coefficients. A projectivity of univalent coordinates is determined by the two-jets, so the map is algebraic. Differentiation of the Hodge flags in flat frames gives \eqref{s-KSeq}, with the same sign on both sides.

For \eqref{s-Meq}, locally trivialize the connection on $V_i$ projectively by the companion normal form of its Hodge line. Explicitly in a regular algebraic frame use the coordinate of a horizontal column modulo the line, and its derivative, as a new pair. This gives an invertible frame because $\KS$ is nonzero. Remove the scalar first derivative in the resulting second-order equation projectively, by a triangular change from $(u,u')$ to $(u,u'+r u/2)$ for the coefficient $r$ of $u'$. This forgets a scalar connection only. The projective potential is the Schwarzian of the Hodge line, since the quotient coordinates of two horizontal columns give the annihilator of that line in flat coordinates, projectively equivalent in dimension two. All the gauge changes just described are regular at the marks and integral at good places. Between the two normal systems use \eqref{s-gauge}. This defines an isomorphism of projective connections carrying the lines to one another. In flat coordinates it must induce $d$, by uniqueness on a nonconstant line. Truncation through $p+2$ suffices for the curvature at the mark, since forming the pulled-back potential loses three orders and iteration uses at most $p-1$ derivatives of the last coefficient matrix. The projective curvature equality gives an equality modulo scalars, which is exact on the traceless matrices by $p>2$ and \eqref{s-katz}.
\end{proof}

\section{The isogeny at the marked fibres}\label{s-isog}
We continue under the contradiction hypothesis of Section~\ref{s-list}. When both entries of the list are strict, \eqref{s-Meq} holds at every place above primes outside a negligible set, simply by the integral prefix and Lemma~\ref{s-marks}. We prove the following statement in this section and the next.
\begin{prop}\label{s-matching}
There is a rational Hodge isomorphism of the marked cohomology spaces, induced up to a nonzero rational multiple by an isogeny in the appropriate direction, which identifies their quaternion actions up to an isomorphism of the algebras. On the two-dimensional multiplicity spaces it induces the prescribed projectivity $d$.
\end{prop}

\subsection*{Trace comparison at degree-one primes}
Over a common number field $k_0$ of definition enlarge the field to define the required endomorphisms, decompositions and frames. At a good degree-one place, the residue field is $\F_p$. On the two-dimensional space $T_H$ Frobenius acts by a scalar, since it commutes with the full matrix algebra in reduction. Write this scalar as $u_i$. The map given by $V_0$ on the Hodge space is also $u_i$ times the identity. Indeed it commutes with the same algebra and is adjoint to the Frobenius on the quotient under a prime-to-$p$ polarization. The latter is available after discarding the primes dividing a fixed degree. As the tangent and all matrix units are defined over the residue field here, projecting \eqref{s-katz} from the Hodge subspace to the quotient gives $-u_i^2\KS_i$. By \eqref{s-KSeq} and \eqref{s-Meq},
\[
                               u_1^2=u_2^2 .
\]
Write $a_i(v)$ for the trace of Frobenius of the abelian surface at $v$, with the convention giving the trace on degree-one cohomology in the point-count formula. It is integral, $|a_i(v)|\le4\sqrt p$, and $a_i(v)\equiv 2u_i\bmod p$ by the crystalline trace formula. Hence $a_1(v)=\pm a_2(v)$ in $\Z$ for large $p$, because the sum and difference each have absolute value less than $p$. No assertion is being made that equality of two squared residues alone lifts by a bound on their squares.

The surfaces are isogenous over a finite extension. Indeed the two $\ell$-adic trace functions have equal squares on the absolute Galois group. A contrary open conjugacy-invariant condition could be detected in a finite quotient, giving by Chebotarev a positive density of prime ideals. The prime ideals of residue degree greater than one have zero density in this count and at most $[k_0:\Q]$ degree-one primes lie over one rational prime. This would give a positive lower natural density of rational failures. On the identity component of the algebraic monodromy of the product, the two unsquared characters agree, by irreducibility and their common nonzero value at the identity. Restrict to the preimage of this component, of finite index. Semisimplicity and the isogeny theorem of Faltings \cite{Faltings} now give the claim.

\subsection*{Which rational endomorphisms can occur?}
Let $A$ be a marked surface and $D\subset\End^0(A)$ its quaternion algebra, using the opposite algebra on cohomology as necessary. Either $\End^0(A)=D$ or $A$ is isogenous to the square of an elliptic curve with complex multiplication. One elementary justification uses the dimension four of rational first homology. As a $D$-module it is isomorphic to the regular module, also for the split algebra. The complex structure is a matrix $J$ with $J^2=-1$ in its real commutant $D^{\rm op}\otimes\mathbb R$. The rational endomorphisms commuting with that structure are
\[
        D\otimes_\Q\bigl(D^{\rm op}\cap(\mathbb R+\mathbb R J)\bigr)
\]
under the double centralizer identification. Here we use the equivalence of rational Hodge homomorphisms and abelian homomorphisms up to isogeny. The intersection is either $\Q$ or an imaginary quadratic field $L$. In the latter case $L$ splits $D$, since it embeds in its opposite algebra, and $\End^0(A)=M_2(L)$. The two matrix idempotents give the asserted elliptic square. Thus the distinction is invariant under isogeny.

\subsection*{A density-zero exceptional set without complex multiplication}
Assume $\End^0(A)=D$ over the algebraic closure. We need the following rational-prime version of the usual zero-density argument.
\begin{lem}\label{s-ord}
Outside a set of rational primes of natural density zero the conjugate plane of $A$ is complementary to the Hodge plane at \emph{every} place above $p$.
\end{lem}
\begin{proof}
Take a Galois number field $k_0/\Q$ defining all endomorphisms. Over $\overline{\Q}_\ell$ the Tate representation is two copies of a two-dimensional representation $U$ by the quaternion action. The projection of the connected algebraic monodromy to $\PGL(U)$ is $\PGL_2$. In fact after every finite extension the commutant on the four-dimensional module is $M_2$ by Faltings and the representation remains semisimple. The multiplicity plane is therefore absolutely irreducible even on the connected component. A proper connected subgroup in the projective plane group $\PGL_2$ is solvable and would preserve a line.

At a good finite place the four eigenvalues occur in two equal pairs by the same quaternion action. If the conjugate plane is not complementary to the Hodge plane, the map from $T_H^{(p)}$ to $T_H$ obtained by projection is zero. Indeed both modules are simple over the split algebra of the reduction with its indicated coefficient twist, and the map intertwines the integral quaternion action. Thus the Hasse--Witt map is zero. The $p$-rank is zero by the Hasse--Witt criterion. A surface of $p$-rank zero has all slopes $1/2$ since any different pair of complementary slopes strictly between zero and one would require multiplicities at least three on each side by the denominator condition for slopes. The Frobenius eigenvalue ratio on $U$ is then a root of unity of bounded order. It is a unit at all finite places, using the slope equality at places above $p$ and the Weil number property elsewhere. It has modulus one at infinity. Its degree is bounded by the degree of the splitting field of a degree-four polynomial, so Kronecker's theorem gives a fixed finite list.

For clarity we give the argument passing from ideals to \emph{all} places above rational primes. Induce the representation to $G_\Q$ and retain the finite permutation quotient $\Gal(k_0/\Q)$. On $G_{k_0}$ the summands are conjugate representations. The connected algebraic group projects on the projective multiplicity planes as a product of diagonal copies of $\PGL_2$. To see this, its Lie algebra projects onto each simple factor. The solvable radical maps to zero, and each simple ideal projects isomorphically onto exactly those factors that it hits. Commuting ideals cannot both hit a factor. Automorphisms of $\PGL_2$ are inner.

Let $H$ denote the connected component and take a representative $g$ in the compact Galois image of any component. Fix a positive integer $m$ divisible by the order of the component group. For each selected simple projective factor the projection of $(gh)^m$, as $h$ ranges over $H$, is dominant. Indeed conjugation by $g$ permutes these factors with inner identifications. On a cycle of length $l$, the corresponding component of $(gh)^l$ is a product of independent variable elements with fixed translations and inner automorphisms, hence is surjective on that factor. Taking the $(m/l)$th power is dominant, as seen on regular semisimple elements. These statements can be checked in the adjoint action on the simple Lie ideals, so they do not require a projective action of $g$ on just one of the original planes.

If a rational Frobenius has a bad place in the assertion, some summand sees in its $m$th power a power of the Frobenius at that place. The residue degree divides $m$. The function $\tr^2/\det$ on the corresponding two-dimensional projective factor then belongs to a fixed finite set. By dominance, the finite union of these algebraic conditions is proper on every component. Such a subset has Haar measure zero on the compact image. Indeed a polynomial nonzero on a component cannot vanish on an open coset there since an open subgroup has the same connected Zariski closure. In $\ell$-adic analytic coordinates the zero set of a nonzero analytic function without an open zero set has measure zero by one-variable isolation and induction. Approximation by finite quotients and Chebotarev give natural density zero \cite{SerreDensity}. This proves the lemma.
\end{proof}

\subsection*{Recovery of the projectivity in the non-CM case}
Use an isogeny from the trace argument to identify the two cohomologies. It identifies the full endomorphism algebras and hence induces an isomorphism $d_0$ on the multiplicity planes up to scalar. It transports the conjugate plane and the Hodge plane. The prescribed $d$ transports the marked conjugate lines by \eqref{s-Meq}. Consequently $d_0^{-1}d$ fixes the Hodge line in characteristic zero and preserves the conjugate line at all the retained places. If nonscalar it has at most one further eigenline. If there is no further line we contradict Lemma~\ref{s-ord}. Otherwise call it $L_0$ after a finite extension. Outside a negligible set the conjugate plane would equal $W\otimes L_0$ at every place, by Lemma~\ref{s-ord}.

This is impossible by Theorem~\ref{s-arithgroup}. Take the universal vector extension $G$ of $A^\vee$. Its Lie algebra is $H$, with vector kernel $F_H$. In characteristic $p$ the restricted power on this Lie algebra has image in the conjugate plane. In the description by line bundles with connection a tangent vector is given by transition cocycles $1+\epsilon f_{ij}$ and local forms $\epsilon\omega_i$. Tensoring an arc with that initial vector $p$ times gives coefficient $f_{ij}^p$ at order $p$ and zero connection form in characteristic $p$, which gives exactly the conjugate map on its quotient. The degree-$p$ coefficient of multiplication by $p$ on an arc is the restricted power. For instance expand addition on $p$ copies of the arc in independent variables and then set all parameters equal. In degree $p$ cyclic symmetry cancels all monomials except the full multilinear one, which is the $p$th iterated invariant derivative. Thus the plane $W\otimes L_0$ would be closed under restricted powers at all the retained places. It projects onto the whole Lie algebra of the abelian quotient. The only connected algebraic subgroup doing so is $G$, since a proper such subgroup would give a nonzero vector quotient, whereas a universal vector extension has no nonzero additive character by its universal extension class \cite{MM}. This contradicts the arithmetic subgroup bound. We have proved $d_0=d$ projectively.

\section{Complex multiplication and algebraicity}\label{s-cm}
We finish Proposition~\ref{s-matching}. In the remaining case identify the two marked surfaces up to isogeny with the same square $E^2$ over a finite Galois number field $k_0$. Here $E$ has complex multiplication by an imaginary quadratic field $L$. We enlarge $k_0$ to contain all the isogenies, frames and coefficients used below. Identify the two copies of $\Hd(E)$ using the same basis on both sides, with first vector in the complementary eigenspace and second vector in the Hodge line. Use the embedding of $L$ acting on the first vector to write its elements. The other action is then by complex conjugation, denoted by a bar in this section.

\subsection*{The two quaternion structures}
In these coordinates $D_i$ acts on the two copies of the first vector by a representation $\rho_i$ in $M_2(L)$ and on the Hodge space by $\bar\rho_i$. The $L$-linear extensions are matrix-algebra isomorphisms by simplicity and dimension. Choose $J_i\in\GL_2(L)$ such that
\[
                 J_i\rho_i=\bar\rho_i J_i,\qquad
                 \bar J_i J_i=J_i\bar J_i=d_i I,\quad d_i\in\Q^\times .
\]
Existence follows from innerness of matrix-algebra automorphisms. The product is scalar by the commutant, and interchanging factors preserves the scalar, so it is rational. In particular the $\rho_i(D_i)$ are precisely the solutions in $M_2(L)$ of $J_i M=\bar M J_i$, by dimension or quadratic descent.

In the tensor decomposition use the following identifications. The vector $v\in W_i$ tensored with the first basis vector of $V_i$ goes to $v$ in the first eigenspace, and with the second to $J_i v$ in the Hodge space. Thus on the square the matrix of the Kodaira--Spencer map in the matched directions is
\[
                              k_i J_i^{-1},\qquad k_i\in k_0^\times.
\]
At a split prime of $L$, $C$ has image the first eigenspace. At an inert prime it has image the Hodge space. Indeed it intertwines the twisted character on $T_H^{(p)}$ with the character on its image and is injective. The images remain distinct at all sufficiently large primes. In particular no one characteristic-zero line of the multiplicity plane reduces to the conjugate line off a negligible set, since both kinds of primes have positive density.

Equation~\eqref{s-Meq} at split primes forces $d$ to match the first eigenspaces in characteristic zero. It already matches the Hodge lines. Write $d=\diag(a_0,b_0)$ in the bases just chosen and put $r=a_0/b_0$. Then $k_2/k_1=r$ by \eqref{s-KSeq}.

\subsection*{Recovering the norm condition}
Fix any $\sigma\in\Gal(k_0/\Q)$. There are infinitely many retained places inducing $\sigma$ as arithmetic Frobenius by Chebotarev \cite{Cheb}. This follows by choosing the place above each rational prime in the appropriate Chebotarev class. Write all matrices first in the common coordinates of $E^2$. At split primes, $V_0$ on the Hodge space and $C$ on the twisted quotient are each scalar in the fixed bases of the copies of $E$. The factors are nonzero and common to the two surfaces by isogeny functoriality. Their product including the sign in \eqref{s-katz} is denoted by $\tau$. As $\sigma$ fixes $J_i$, the only nonzero entry of $N_i$ is the map from the Hodge line to the first line, with coefficient $\tau k_i^p$. At inert primes $V_0$ instead maps the first space to the twisted Hodge space, and $C$ maps the twisted quotient to the Hodge space. Now
\[
                       \sigma(J_i)^{-1}=\bar J_i^{-1}=J_i/d_i .
\]
The nonzero entry of $N_i$ is from the first line to the Hodge line, with coefficient $\tau k_i^p/d_i$ in the multiplicity bases. Again $\tau$ may depend on the place and is common to the two surfaces.

Comparing these entries in \eqref{s-Meq} gives the following equalities in characteristic zero, since the reductions hold at infinitely many places for each fixed $\sigma$.
\[
        \sigma(r)=r\quad(\sigma|_L=1),\qquad
        r\sigma(r)=d_2/d_1\quad(\sigma|_L\ne1).
\]
Thus $r\in L^\times$ with norm $d_2/d_1$. In particular this conclusion uses primes of higher residue degree.

The semilinear operator $U\mapsto rJ_2^{-1}\bar U J_1$ on $M_2(L)$ squares to the identity. Its fixed space contains an invertible matrix. Indeed it spans the whole space over $L$ by taking the invariant and anti-invariant parts and multiplying the latter by a nonzero imaginary element. The determinant polynomial cannot vanish on all rational combinations of such a spanning set. For an invertible fixed $U$,
\[
                              \bar U J_1=r^{-1}J_2 U.
\]
The map $U$ on the first eigenspace and $\bar U$ on the Hodge space is induced by a rational quasi-isogeny since $\End^0(E^2)=M_2(L)$. It conjugates the two quaternion algebras by the fixed-space description. On the multiplicity planes it gives $\diag(1,r^{-1})$, as required. This completes the proof of Proposition~\ref{s-matching}.

\subsection*{From an isogeny to a relation on the graph}
Work in a small complex disc on which both finite covers lift and flat integral bases can be chosen. Transport the rational cohomology isomorphism of Proposition~\ref{s-matching} by these bases. It identifies the Hodge filtrations at \emph{every} pair of points on the analytic graph, since on the varying factor its projectivity is exactly $d$. A rational isomorphism preserving the filtration preserves the Hodge structure by complex conjugation. It follows that the two fibres are isogenous everywhere along this graph.

We recall why this forces an algebraic relation, without a condition that particular polarizations match. In the product of the parameter curves the isogeny locus is a countable union of constructible sets. Use the relative Hilbert schemes of graphs with each possible Hilbert polynomial, restricting to homomorphisms with finite kernel and surjective image. The graph condition is open, the group law condition is closed on maps, and finiteness of the kernel is open there. The images are constructible by Chevalley's theorem. No such set contains an open subset of the product. For a fixed first fibre only countably many isomorphism classes can be isogenous to it, by finite subgroups and quotients. In a disc with fixed homology bases, one isomorphism class supplies only countably many Hodge filtrations, while the period map is locally injective. Thus each constructible set has proper closure. The analytic graph is contained in one such closure, since otherwise each intersection would be discrete and a countable union of those could not cover a disc. Projecting under the finite covers gives an algebraic relation between $t$ and $y$. The coefficients can be taken over $K$ also by linear dependence of finitely many monomials in the Taylor expansion. This contradicts transcendence when both entries of the list are strict.

\section{Completion of the three-point argument}\label{s-end}
\subsection*{The equality cases}
If $\lambda+\mu+\eta=1$, the normal equation has the algebraic solution
\[
                      u=t^{(1-\lambda)/2}(t-1)^{(1-\mu)/2}.
\]
This follows by substitution in \eqref{s-triangle}. It includes the two-pole case after the indicated change of coordinate. On a finite cover a developing map $w$ is a primitive of $u^{-2}\dd t$. Use the primitive centered at the ordinary mark. Even if an ordinary point was added to the list, the solution there is nonzero in the normal frame. The same assertion holds at infinity by replacing $u$ by $z u(1/z)$. We return to the original coordinates at the marks. The derivative of each such primitive is algebraic, its square need not be rational.

Suppose only one entry is an equality case. At its mark the algebraic solution gives a nonzero column annihilated by curvature at all sufficiently large places. Indeed a local algebraic horizontal section on an unramified branch reduces to a horizontal section in characteristic $p$. By \eqref{s-gauge} this gives a \emph{fixed} line at the other mark, killed by curvature at all retained places. Here and below we can discard the primes failing any one fixed linear cutoff. To see the assertion in the period basis, use the projective frame comparison in Lemma~\ref{s-marks} on the strict side only. The traceless curvature there is nonzero nilpotent with kernel the conjugate line, by \eqref{s-katz}. Thus the fixed line reduces to the conjugate line. In the absence of complex multiplication this is impossible by Lemma~\ref{s-ord} and the universal vector extension argument at the end of Section~\ref{s-isog}. In the complex multiplication case it is impossible by the two different eigenspaces in Section~\ref{s-cm}.

If both entries are equality cases, their centered primitives satisfy
\[
                  w_2(y)=\frac{A w_1}{1+C_0 w_1},\qquad A\ne0
\]
with algebraic constants by the initial jets. We detail the argument also when neither derivative has rational square. If $C_0\ne0$, differentiation gives
\[
                   (1+C_0 w_1)^2
                    = A\, w_1'(t)/(w_2'(y)y').
\]
By the unit square root at the mark, $w_1$ passes each fixed linear cutoff off a negligible set of primes. This uses integral prefixes one order longer, and integrality of the fixed algebraic derivative germs at all large primes. So does $w_2$, by the displayed relation and integral local inversion. Any transcendental one of these primitives contradicts the argument below. If both are algebraic the relation already makes $y$ algebraic.

We record the slightly more general form of Lemma~\ref{s-separation} needed here. If two nonzero algebraic differential germs $\alpha(t)\dd t,\beta(z)\dd z$ coincide along $z=y(t)$, a transcendental $y$ satisfies \eqref{s-weight}. Indeed, use the two finite covering curves on which these differentials are rational in place of the two square-root curves of the lemma. Genericity and the invariant-velocity argument are unchanged. At a ramified branch one fixes a root parameter for each expansion, using a common multiple for the pair. Each resulting Laurent series is algebraic with integral coefficients away from a fixed finite set of primes by Eisenstein. Substitution of $y-a$ uses its initial unit times $x$ and a fixed root of a unit, so only a bounded loss of precision occurs at any given Laurent order. This proves \eqref{s-cartvel} as before. Applying the assertion with the second differential $\dd z$ proves the required primitive claim. If $C_0=0$, apply it directly to the two differentials $\dd w_2$ and $A\,\dd w_1$. This exhausts the cases and completes the proof of Theorem~\ref{s-main}.

\subsection*{A direct consequence for period maps}
\begin{cor}\label{s-periodcor}
The conclusion \eqref{s-weight} holds without a count on singularities if, near the two ordinary marks, each projective connection is given on an algebraic cover by the period line of a family as in Lemma~\ref{s-family}. More precisely, take algebraic families of abelian surfaces with constant quaternion action over curves defined over $K$, local parameters from the respective lines unramified on the chosen branches, and nonvanishing Kodaira--Spencer maps at the marks. Use the Schwarzians of the two period lines in these parameters. The same conclusion holds if the potentials are only algebraic germs so obtained.
\end{cor}
\begin{proof}
Start directly with Lemma~\ref{s-marks}. Only the local comparison through $p+2$ and the differential of the period line are used there. Apply Sections~\ref{s-isog}--\ref{s-cm} on the two parameter curves. The hypothesis on the differential gives the local injectivity used at the end of Section~\ref{s-cm}. The rational base parameters give generically finite maps of curves, so the algebraic relation descends to them.
\end{proof}

\section{Compact triangles and the active prime classes}\label{s-compact}
We give a criterion that avoids assuming nonzero curvature when the triangle has no cusp. For a hyperbolic triple put
\[
 \lambda=1/m_1,\qquad \mu=1/m_2,\qquad \eta=1/m_3,\qquad
 M=2\operatorname{lcm}_{m_i<\infty}m_i ,
\]
using $M=2$ for three cusps. For a unit $v$ modulo $M$, put $c_i(v)=\cos(\pi v/m_i)$ and
\[
             D(v)=\sum_i c_i(v)^2+2\prod_i c_i(v)-1.
\]
Then $D(1)>0$ by the angle inequality and $D(v)\ne0$ by Galois conjugation. The action of $v$ on the real cyclotomic field restricts to $F_\triangle$.

\begin{lem}\label{s-interlace}
For large primes $p$ and $v=p^{-1}\bmod M$, the curvature of the triangle potential is nonzero exactly when $D(v)>0$.
\end{lem}
\begin{proof}
With a cusp one has nonzero curvature by Lemma~\ref{s-sing} and $D(v)$ is the square of the sum of the other two cosines. It cannot vanish. Otherwise put
\[
 a=(1-\lambda-\mu+\eta)/2,\qquad b=(1-\lambda-\mu-\eta)/2,\qquad
 c=1-\lambda .
\]
Removing the scalar factor $t^{(1-\lambda)/2}(t-1)^{(1-\mu)/2}$ from \eqref{s-normal} gives the Gauss equation
\[
           t(1-t)h''+(c-(a+b+1)t)h'-ab h=0 .
\]
The factor can be taken rationally modulo $p$ using integer lifts of the exponents modulo $p$. Curvature vanishes if and only if the space of rational solutions has dimension two over $k(t^p)$. This is Cartier descent. Directly, if $\nabla_\partial^p=0$ then on the $2p$-dimensional space over $k(t^p)$ there must be at least two Jordan blocks. Conversely two independent horizontal vectors over the constants are independent over $k(t)$ by differentiating a dependence.

Write a rational solution as $\sum_{j=0}^{p-1} h_jt^j$ over $k(t^p)$. The recurrence
\[
                  (j+1)(j+c) h_{j+1}=(j+a)(j+b) h_j
\]
includes the last equation with left side zero. With $[q]_p$ the least nonnegative representative of a rational number modulo $p$, the two blocks begin at $0$ and $\rho=[\lambda]_p$. Each contributes one free solution exactly when it contains a zero of the right-hand multiplier. Hence the dimension is two exactly when $[-a]_p,[-b]_p$ lie on opposite sides of the cut at $\rho$. Neither can equal $\rho$ for large primes, since $a+\lambda,b+\lambda$ lie strictly between zero and one.

Along this class the three indices divided by $p$ tend to $\{va\},\{vb\},\{-v\lambda\}$, respectively, with braces denoting fractional part. This follows by clearing denominators and solving the integer congruence. The limits avoid ties and endpoints. The first two straddle the third exactly when
\[
       \sin(\pi va)\sin(\pi v(a+\lambda))
       \sin(\pi vb)\sin(\pi v(b+\lambda))<0 .
\]
Indeed the sign of $\sin(\pi x)\sin(\pi(x+v\lambda))$ changes just at $\{-v\lambda\}$ in the open unit interval. Since $v$ is odd, the displayed product equals $D(v)/4$ by pairing the cosines of half angles. Explicitly four times the product is
\[
 \big(\cos(\pi v(\lambda+\mu))+\cos(\pi v\eta)\big)
 \big(\cos(\pi v(\lambda-\mu))+\cos(\pi v\eta)\big).
\]
This proves the criterion.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{s-nonarith} and \ref{s-twotri}]
At a sufficiently large prime where the calculation fixes the triangle potential, the automorphism $p$ acts trivially on $F_\triangle$. Indeed at a positive difference $1/m_i$, equation~\eqref{s-sign} gives
\[
                 \cos(\pi p/m_i)=(-1)^{n_i}\cos(\pi/m_i).
\]
The zero differences have $n_i=0$. All squares are fixed and Proposition~\ref{s-parity} fixes the product. The same is therefore true of $v=p^{-1}$.

If the group is nonarithmetic, Takeuchi's criterion \cite[Theorem 1]{Tak} supplies a unit $v$ acting nontrivially on $F_\triangle$ with $D(v)>0$. Every embedding extends to the cyclotomic field, and the expression in the criterion cannot be zero. Fix the corresponding prime progression. Lemma~\ref{s-interlace} rules out zero curvature. The action on $F_\triangle$ rules out a fixed potential. The triangle has no algebraic Riccati solution by its nonelementary monodromy, so a transcendental comparison is not separated. Proposition~\ref{s-fixed} now proves Corollary~\ref{s-nonarith}, including compact triangles.

If both groups are arithmetic, $D(v)>0$ exactly on the subgroup fixing $F_\triangle$ by the same criterion. Take a common cyclotomic field for the two groups. Different fields have different fixing subgroups. A class in the symmetric difference gives zero curvature on just one side at all sufficiently large primes in the class, again impossible for a passing prefix. If the two fields are $\Q$, Theorem~\ref{s-main} applies by Lemma~\ref{s-interlace}. Finally an arithmetic group with a cusp has field $\Q$, since $D(v)>0$ for all units. This proves Corollary~\ref{s-twotri}.
\end{proof}

\section{Exact first failures for a map tangent to the identity}\label{s-self}
Consider any rational $P$ with an ordinary point $t_0$. Take the self-comparison
\begin{equation}\label{s-tangent}
         P=Q,\qquad y(t_0+x)=t_0+x+\gamma x^2+O(x^3),\qquad
           \gamma\in K^\times .
\end{equation}
The nonzero second-order term is essential. Write $h=y-t_0$ and center the potential accordingly. At a place with generically nonzero nilpotent curvature let $j$ be its order at the mark as in Lemma~\ref{s-poles}. The vertical line in solution columns $(u,u')$ is the line $u=0$.

\begin{thm}[Tangent self-comparison]\label{s-selftest}
There is $B$ such that for the fixed germ \eqref{s-tangent} at every sufficiently large place,
\[
 \begin{array}{lcl}
      \psi=0 &\Longrightarrow &\nv(y)\ge p^2,\\
      \psi\ne0 &\Longrightarrow &\nv(y)\le Bp.
 \end{array}
\]
The test is over the residue function field. If $\psi$ is nonzero nilpotent and the product \eqref{s-second} vanishes, the exact formula is
\begin{equation}\label{s-indices}
     \nv(y)=
       \begin{cases}
         p+j+1 &\text{if the saturated kernel at the mark is not vertical},\\
         2p+j+2 &\text{if it is vertical}.
       \end{cases}
\end{equation}
The offending coefficient has valuation $-1$ in both cases.
\end{thm}
\begin{proof}
We first recall a bound for any integral regular local connection with zero reduced curvature. In a regular basis its normalized horizontal matrix has integral coefficients through degree $p^2-1$. Indeed for $Y'=A Y$ the operator on rows $f\mapsto f'+fA$ has $p$th iterate carrying integral rows into $p$ times integral rows, by the zero dual curvature and $\partial^p=0$ in reduction. The $n$th derivatives of $Y$ at the mark are therefore divisible by $p^{\lfloor n/p\rfloor}$. This suffices for $n<p^2$ by Legendre's formula. Ratios with unit denominator and unit derivative, constant projectivities with good reduction, inversion and substitution preserve this precision. This proves the zero case, also for a comparison of two different zero-curvature equations.

Suppose the determinant \eqref{s-first} or the product \eqref{s-second} is nonzero. At the ordinary mark the corresponding quadratic differential $R(x)(\dd x)^2$ is regular of bounded order $m$ by Lemma~\ref{s-poles}. A long integral comparison forces $R(h)h'^2=R$ through order $m+1$ by the prefix comparisons in Proposition~\ref{s-fixed}. In this use no nonseparation assumption is needed. The coefficient of degree $m+1$ of the difference is
\[
                           (m+4)\gamma [x^m]R ,
\]
which cannot vanish for large $p$. This gives a uniform linear bound in these two cases, even if there are characteristic-zero relations \eqref{s-sep}.

We now prove the two exact assertions. Suppose the curvature is nonzero nilpotent and $\lc c=0$ in \eqref{s-adapt}. Use the local construction of \eqref{s-descmat} with primitive of constant term zero. Choose the lift of the adapted frame at $x=0$ as follows. When the reduced kernel is vertical, the first vector is exactly vertical and the second has first coordinate a unit. Otherwise the first vector has first coordinate a unit and the second is exactly vertical. Determinant one can be arranged in each case. Denote by $F(x)$ the adapted frame in the original lattice including the final change $e_1\mapsto e_1+pf e_2$, and set $D_p=\diag(1,p)$. For $Z'=-pG(\partial)Z$, $Z(0)=I$, the solution columns $U,V$ in the original normal coordinates are
\[
                      (U,V)=F(x)D_p Z(x)D_p^{-1}.
\]
Their initial frame is $F(0)$. The preceding zero-curvature bound applies to $Z$. Hence $U$ and $pV$ are integral through $p^2-1$.

Modulo $p$, $Z$ has derivative zero through the indicated precision. Write $\bar Z=Z_0(x)^{(p)}$ with entrywise $p$th powers up to that precision. Dividing the equation by $p$ and extracting the coefficients at $p(i+1)-1$ shows that
\[
                  \dd Z_0=-(\lc G)Z_0
\]
through degree $p-2$. In detail the indicated coefficient of $Z'/p$ is $(i+1)Z_{p(i+1)}$ before reduction and taking roots. In particular the upper right entry of $Z_0$ starts in degree $1+j/p$ with nonzero coefficient, since the upper entry of $\lc G$ is $\lc b$ of order $j/p$ and $Z_0(0)=I$. This follows from the scalar first-row recurrence, with all needed integer divisors strictly less than $p$. Thus in the residue field
\[
             \frac{\bar Z_{12}}{\bar Z_{11}}
                 =L x^{p+j}+\text{higher powers of }x^p,\qquad L\ne0 .
\]
Here $j/p$ is bounded. In all subsequent computations one can truncate below $p^2-4$, well beyond the stated indices at all sufficiently large primes.

Write $u,v$ for the scalar first coordinates of $U,V$. For $w=v/u$ we have $p w$ integral as a Laurent series to the required precision, and
\begin{equation}\label{s-wlead}
                   \overline{p w}=\bar Z_{12}/\bar Z_{11}.
\end{equation}
Indeed in the reduction of $U,pV$ the only frame vector involved is the first. Its scalar coordinate is a unit or has a simple zero, since $u(0)=0$ in the latter case and $u'(0)$ is a unit. Division after removing that zero loses only a fixed number of coefficients. In particular all coefficients of $w$ before degree $q=p+j$ are integral, and its coefficient of degree $q$ has valuation $-1$.

If the kernel is not vertical, $w(0)=0$ and $w'(0)$ is a unit. The identity on developing coordinates is
\[
                 w(h)=M(w),\qquad M(s)=\frac{s}{1-\delta s},
                 \qquad\delta=\gamma/w'(0).
\]
All the initial normalizations used here are units, even though the frame may depend on the place. The coefficient $[x^n]h$ enters the equation for degree $n$ with unit coefficient. The degree-$q$ terms of $w$ cancel at order $q$. At degree $q+1$ the contribution from the degree-$q$ term of $w$ to the difference is
\[
             (q\gamma-2\delta w'(0))[x^q]w
                         =(q-2)\gamma[x^q]w .
\]
The degree-$(q+1)$ terms cancel and all terms using only previous integral data are integral. This proves the first line of \eqref{s-indices}.

If the kernel is vertical, $w$ has a simple pole with unit coefficient $l$. The relation becomes
\[
                         w(h)=w(x)-l\gamma .
\]
In the degree-$m$ equation the new coefficient $[x^{m+2}]h$ has multiplier $-l$ for $m\ge1$. To test it insert the known integral truncation of $h$ with that new coefficient set to zero. Multiplying by $p$ and reducing, the difference is determined by \eqref{s-wlead}. Its first possible nonzero coefficient is in degree $q+p$, where it equals
\[
                          L(q/p)\gamma^p\ne0 .
\]
Indeed $h^q-x^q$ starts there in characteristic $p$, and each later power of $x^p$ in \eqref{s-wlead} gives a difference of higher order. Induction now gives the second line of \eqref{s-indices} and valuation $-1$. This also explains why looking only through $p+2$ can miss the first denominator.
\end{proof}

\begin{cor}[Exact test for every hyperbolic triangle]\label{s-exact}
Let $P=P_{1/m_1,1/m_2,1/m_3}$ be any hyperbolic triangle potential. In \eqref{s-tangent} at every ordinary mark, for all sufficiently large primes let $v=p^{-1}\bmod M$ as in Section~\ref{s-compact}. Then
\[
       \begin{array}{ll}
          D(v)>0 &\Longrightarrow\quad \nv(y)=p+1\ \text{or}\ 2p+2,\\
          D(v)<0 &\Longrightarrow\quad \nv(y)\ge p^2.
       \end{array}
\]
The second index in the first line occurs exactly when the curvature kernel at the mark is vertical. In particular the solution is transcendental and the failing primes include every sufficiently large $p\equiv1\bmod M$.
\end{cor}
\begin{proof}
In the Gauss recurrence of Lemma~\ref{s-interlace} there is always a nonzero rational solution. At least one block has a zero of the right multiplier. For a cusp one can permute it into the first position, so $\lambda=0$, $\rho=0$ and there is a single block, with such a zero. The curvature is traceless, so whenever nonzero it is nilpotent. The degree argument in Proposition~\ref{s-parity}, before excluding ordinary zeros, gives total zero order at most $p-1$ for three logarithmic frames. Each ordinary zero would have order at least $p$. Thus $j=0$ at every ordinary point.

The product \eqref{s-second} vanishes for these three-point systems. It is regular off the three special points. At a nonlogarithmic singularity, the fixed tame cover and gauge of Lemma~\ref{s-angle} make the connection regular. The product pulls back to a regular quadratic differential there. At a cusp use the cover and gauge \eqref{s-log}. The adapted horizontal vector and lift in Lemma~\ref{s-sing} give $b$ with a simple pole, $c$ regular. This part of the construction only uses nilpotence. Hence upstairs the product has at most a simple pole. A quadratic differential with a pole of order at least two still has pole order at least two under any tame cover. Downstairs there are therefore at most three simple poles on the projective line, forcing vanishing. Theorem~\ref{s-selftest} and Lemma~\ref{s-interlace} give the conclusions. Transcendence follows also from Eisenstein and the progression $p\equiv1\bmod M$.
\end{proof}

\begin{exm}\label{s-sharp}
Take $P=Q=P_{0,0,0}$, $t_0=2$ and $\gamma=1/2$. Then the first bad coefficient for every sufficiently large prime has index
\[
                  \begin{cases}
                  p+1 & (p\equiv1\bmod4),\\
                  2p+2 & (p\equiv3\bmod4).
                  \end{cases}
\]
Indeed $h_p(t)=\sum_{k=0}^{m}\binom{m}{k}^2 t^k$, $m=(p-1)/2$, solves the reduced Gauss equation by the recurrence. The multiplying factor of the normal equation is a unit at $2$. This column spans the kernel there, since the two initial values cannot both vanish for a nonzero Gauss polynomial of degree less than $p$ at an ordinary mark. By the symmetry $t\mapsto 1-t$, $h_p(1-t)=(-1)^m h_p(t)$, using the unique polynomial solution of degree at most $m$ up to scale and comparing leading terms. Finally $h_p(-1)=[x^m](1-x^2)^m$ vanishes precisely for odd $m$. This proves that both indices are necessary for a single fixed rational jet.
\end{exm}

\subsection*{One specified first derivative}
Fix arbitrary $P,Q,t_0,a,b$. For two solutions $y_1,y_2$ with different second derivatives, $y_2^{-1}\circ y_1$ satisfies \eqref{s-tangent} on the $P$ side. At large places integrality of both prefixes through any given degree implies integrality of this composition to that degree. If one comparison is algebraic, the first failing index of the other equals that of the composition at every sufficiently large place, since composition in the opposite direction is integral as well. The same principle applies to $Q$ by reversing the order of maps. In particular if $P$ is any hyperbolic triangle potential, at most one prescribed second derivative can give a germ integral outside finitely many primes for fixed remaining data. This applies even when $Q$ has many singularities. If an algebraic comparison is known with the given first derivative, every change to its second derivative gives precisely the tests in Corollary~\ref{s-exact}.

\section{The entire series on a smooth cover}\label{s-all}
There is a further restriction that uses arbitrarily high orders at one fixed prime. It gives a result for an arbitrary number of singularities even when the curvature vanishes at many primes. We first give the geometric setting and state the precise conclusion.

Suppose the singularities of $P$ are all regular, have rational differences $\lambda_s>0$ and have no logarithms. On a finite smooth connected projective cover $\pi:X\to\PP^1$ unramified above the mark, we may kill all local linear monodromies by taking a compositum of cyclic covers, each branched at one singularity and an auxiliary point away from the mark, with ramification index divisible by the corresponding finite monodromy order. The pulled-back normal system extends to a bundle with regular connection $(E,\nabla)$ on the whole curve. Its determinant has a horizontal trivialization. In fact the fixed meromorphic gauges in Lemma~\ref{s-angle} give algebraic lattices with regular connection and constant determinant in the original pullback frame. They can be used over the completed local rings, or by choosing rational approximations to sufficient order in a uniformizer. Two such regular lattices agree, as a meromorphic horizontal isomorphism at a regular point cannot have a pole in characteristic zero. All data spread out smoothly over a number field after omitting finitely many primes.

\begin{thm}[From one tangent germ to a fundamental matrix]\label{s-tower}
For this $P$ and \eqref{s-tangent}, at every sufficiently large finite place the following are equivalent.
\begin{enumerate}
\item The entire Taylor expansion of $y$ is integral at that place.
\item The entire normalized horizontal matrix of the normal equation at the mark is integral at the place.
\end{enumerate}
Moreover when these conditions hold, the regular connection on $X$ has integral horizontal Taylor transport locally in every smooth coordinate. Its reduced bundle becomes trivial with trivial connection on a finite \'etale cover of the special fibre. In particular every line subbundle of the reduced bundle has nonpositive degree, and every degree-zero line subbundle is horizontal.
\end{thm}

\begin{cor}[An arbitrary number of singularities]\label{s-many}
In this setting let $r$ be the number of singularities. If
\begin{equation}\label{s-cone}
                           \sum_s\lambda_s\le r-2,
\end{equation}
then at every sufficiently large place the fixed solution \eqref{s-tangent} has some nonintegral coefficient. In particular it is transcendental. The assertion does not give a linear cutoff.
\end{cor}

\subsection*{An integral Frobenius descent}
We give the descent details used in the proof. Work over the unramified complete ring $O$ with \emph{finite} residue field $k$, and write $\sigma$ for its coefficient Frobenius automorphism. All curves and bundles in successive steps may be taken on the formal completions along the special fibre. The twist $X^\sigma$ means coefficient twist over $O$. On a smooth affine chart with \'etale coordinate $z$, lift relative Frobenius to $\phi:X\to X^\sigma$ locally by $z^\sigma\mapsto z^p$ using formal \'etaleness. In this notation local maps refer to the corresponding charts.

\begin{lem}\label{s-lift}
A regular bundle with connection whose reduced curvature vanishes admits, locally for such lifts, a presentation as the pullback of an integral regular connection on the twist. These latter connections glue. On the special fibre one obtains the ordinary Cartier descent. Integral horizontal isomorphisms descend, and the assertion respects determinants. At a formal disc with $x\mapsto x^p$, a horizontal isomorphism from the pullback by a formal automorphism $h(x)$ fixing zero descends to such an isomorphism for $h^\sigma$. Its value at zero is unchanged in compatible frames.
\end{lem}
\begin{proof}
Trivialize the horizontal bundle of the reduction locally by Cartier descent, and lift its frame. In this frame the matrix is divisible by $p$. We put it into the form $\phi^*B$ for a matrix of one-forms $B$ on the twist. If the discrepancy is $p^n A$ with $n\ge1$, write modulo $p$
\[
        \bar A=\dd U+ z^{p-1}\phi^*H\,\dd z ,
\]
where $H$ is a matrix of functions on the reduced twist. Here $\phi^*H$ denotes substitution on functions only. This decomposition follows from the free basis $1,z,\ldots,z^{p-1}$ over relative Frobenius on an \'etale chart. Equivalently use the Cartier operator. Change frame by $I-p^n\widetilde U$ and add $p^{n-1}\widetilde H\,\dd z^\sigma$ to $B$, with tildes denoting lifts. The error is now divisible by $p^{n+1}$ since the old source matrix is divisible by $p$. Start with $B=0$ and iterate. The limits exist by completeness.

For the same lift $\phi$, every integral horizontal matrix between two such pullbacks descends uniquely. Indeed if it is $T$, then $\dd\bar T=0$, so it descends modulo $p$. If $T=\phi^*T_n+p^n R$ for $n\ge1$, apply the two-sided connection equation. The covariant derivative of $\phi^*T_n$ is the pullback of the covariant derivative of $T_n$, hence its coefficient is $p z^{p-1}$ times a pulled-back coefficient. Its divisibility by $p^n$ implies that the downstairs coefficient is divisible by $p^{n-1}$ by faithful flatness in reduction and the non-zero-divisor $z$. After division by $p^n$ and reduction, the exact form $\dd\bar R$ equals a form of the complementary Cartier summand $z^{p-1}\phi^*H\,\dd z$. Both vanish, so $\bar R$ descends. Induction gives a horizontal matrix downstairs. This argument also works on formal power series rings.

For two lifts agreeing modulo $p$ the pullbacks of any downstairs connection are canonically identified by Taylor transport. In a coordinate the term of order $n$ uses $n$ iterated covariant derivatives times the $n$th power of the coordinate difference divided by $n!$. These terms converge integrally since the difference is in $pO$ locally, and the positive terms vanish modulo $p$. The horizontal and cocycle identities follow from formal Taylor transport in characteristic zero and convergence, including on intersections of charts. Thus use the comparison to put transitions over the same lift, then descend them uniquely by the preceding paragraph. This proves gluing, compatibility with isomorphisms, and compatibility with determinant trivializations by uniqueness. Reduction of the presentations gives the usual canonical connection on a Frobenius pullback. For the last assertion compare the lifts $\phi\circ h$ and $h^\sigma\circ\phi$. Both send the center to zero, so the Taylor comparison at zero is the identity. In the centered coordinate pullback is $O$-linear, with the twist already made on the target. This gives the asserted statement about the value.
\end{proof}

\subsection*{Why the descent can never stop}
\begin{proof}[Proof of Theorem~\ref{s-tower}]
A full integral fundamental matrix gives an integral developing coordinate and hence the comparison by inversion, since the fixed constants are units where needed. Conversely, assume $y$ integral. On a disc of $X$ at the lifted mark its comparison matrix from \eqref{s-gauge} is integral, horizontal, and has value at the mark
\[
                              \begin{pmatrix}1&0\\-\gamma&1\end{pmatrix}.
\]
Thus its reduction is nonidentity unipotent. At each stage of Lemma~\ref{s-lift} the new disc has an integral self-comparison with the same type of matrix at the center, above a base map $x+\gamma_i x^2+\cdots$ with $\gamma_i$ a unit. The assertion about the initial matrix is understood up to an integral change of frame. Start with $E_0=E$ and descend as long as the reduced curvature vanishes.

Suppose a first nonzero curvature occurs on $E_i$. On the special fibre the $i$-fold relative Frobenius pullback of $\bar E_i$ is $\bar E_0$ as a bundle. Fix an upper bound $C\ge0$ for all line subbundle degrees of $\bar E_0$ independent of the place, by embedding in a sum of fixed positive line bundles after spreading out. Thus every line subbundle of $\bar E_i$ has degree at most $C/p^i$. The determinant is trivial. Write $g$ for the genus of $X$.

The determinant differential \eqref{s-first} is now a regular quadratic differential on the whole reduced curve, as is \eqref{s-second} in the nilpotent case. This follows by the local regular construction in Section~\ref{s-operation} in every chart, with the change of parameter and frame rules proved there. Either nonzero differential would be invariant under the reduced base map, by the integral horizontal comparison. Its order at the mark would be at most $4g-4$. As in Theorem~\ref{s-selftest}, the next coefficient gives a contradiction for $p>4g+4$. When $g=0$ there is already no such nonzero section. Thus the curvature is nonzero nilpotent and the second product vanishes.

For the saturated kernel $L$, the curvature section of $\Hom(\bar E_i/L,L)\otimes(\Omega^1)^{\otimes p}$ has order $j$ at the mark satisfying
\[
                  0\le j\le p(2g-2)+2C/p^i .
\]
Consequently $\ell=j/p$ is a bounded nonnegative integer independently of both $i$ and $p$. Perform the modification \eqref{s-change} and descent \eqref{s-descent} locally at the mark. The reduced comparison preserves $L$ by saturation, even at a zero of curvature. At the mark $L$ is therefore the unique eigenline of the unipotent matrix. Choose its lift there to be the actual eigenline of the characteristic-zero matrix, possible since the latter is integrally conjugate to the initial unipotent. In this basis its value is upper unitriangular. In the modified lattice the upper entry is multiplied by $p$ and the lower entry at zero stays zero. The new comparison thus has identity value modulo $p$ at zero.

The comparison descends by the frame rule for \eqref{s-descent} to a horizontal comparison $S$ of the characteristic-$p$ connection $\nabla_*$, still of identity value at zero and preserving the second line. Absolute Cartier uses the reduced base map, say $h_i$. In a local adapted frame $S$ is lower triangular. The horizontal equation gives $S'(0)=0$ since $h_i'(0)=1$. If $\beta(x)\dd x$ is the upper entry of the descended connection, its order is $\ell$ and
\[
                  S_{11}\,\beta(h_i)h_i'=\beta\,S_{22}.
\]
At degree $\ell+1$ the difference has coefficient $(\ell+2)\bar\gamma_i[x^\ell]\beta$, nonzero for large $p$. This contradiction uses a bound on $p$ independent of the number of descents. The tower is therefore infinite.

\medskip\noindent\emph{Integrality and the reduced bundle.}
At any smooth formal disc choose centered lifts of Frobenius, passing to an unramified extension for its center if needed. After $i$ steps the original connection is integrally gauge equivalent there to pullback along $x\mapsto x^{p^i}$. The latter normalized fundamental matrix is the one downstairs with this substitution, so is the identity in all positive degrees below $p^i$. Undoing integral gauges and normalizing at the center shows integrality in these degrees. This proves the entire-series assertion since $i$ is arbitrary.

Finally $\bar E_i$ is semistable of degree zero for large $i$ by the subline bound. The residue field is finite. On the finitely many twists there are only finitely many isomorphism classes over $k$ of such bundles. For example twist by a fixed line bundle of sufficiently high degree. Semistability and duality give vanishing of first cohomology and global generation, so all these twists are quotients with a fixed Hilbert polynomial of one fixed trivial bundle. The corresponding Quot scheme has finitely many $k$-points. Two later bundles therefore repeat on the same twist with index difference divisible by $[k:\F_p]$. Pull back to index one to obtain a Frobenius periodic bundle $\bar E_1$.

A bundle with an isomorphism to its pullback by a positive power of the finite-field Frobenius is trivialized by a finite \'etale cover. In local frames solve $v=A v^{(q)}$ for a fixed frame of vectors, with $q$ the appropriate power of $p$ and $A$ invertible. For one vector these equations are finite free of degree $q^2$ by reduction of the two pure $q$th powers to linear forms, and \'etale by the Jacobian. Over each geometric point the fixed vectors span, since a single line can contain at most $q$ fixed vectors. Invertibility for a pair is open and closed in this finite \'etale scheme by the corresponding determinant equation. The frame covers glue. On the pulled-back cover at index zero, $\bar E_0$ is trivial with its canonical horizontal frame by Cartier descent. A degree-zero line subbundle of a trivial bundle on a compact connected curve is constant, by the degree of the associated map to projective space. No positive-degree subline is possible. Both conclusions descend through the \'etale cover. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{s-many}]
The vertical line of the normal coordinates extends by saturation to a line $H$ in $E$. Its second fundamental form $H\to (E/H)\otimes\Omega_X^1$ is nonzero. In a local horizontal frame this is the derivative of the developing map. At a point above $s$ of index $e$ the vanishing order is $e\lambda_s-1$, by the two local powers and the absence of logarithms. At a branch over an ordinary point the order is $e-1$. These are all zeros. Taking degrees and using Riemann--Hurwitz gives
\[
                  2\deg H=(\deg\pi)\left(r-2-\sum_s\lambda_s\right).
\]
The subbundle and its nonzero second fundamental form persist outside finitely many primes. A positive degree or a nonhorizontal degree-zero subline contradicts Theorem~\ref{s-tower}. This proves the claim.
\end{proof}

The finite-field argument is related to the study of stratified bundles by Esnault and Kisin \cite{EK}. The full transport conclusion here comes from the single tangent comparison and the uniform bound on the first nonzero curvature in its successive descents. The argument supplies no finite monodromy theorem in characteristic zero for arbitrary stable bundles with this property.

\section{First failures at primes of zero curvature}\label{s-delay}
For hyperbolic triangles the tower gives an exact answer at every sufficiently large prime in the tangent problem. The following sharpening includes Corollary~\ref{s-exact}. Retain $D(v)$ and $M$ from Section~\ref{s-compact}.

\begin{thm}[All prime classes]\label{s-depth}
For any hyperbolic triangle potential, define
\[
       f(p)=\min\{n\ge 1:D(p^{-n}\bmod M)>0\},
                \qquad q=p^{f(p)}.
\]
This minimum exists for $p\nmid M$ since $D(1)>0$. For the fixed solution \eqref{s-tangent} and all sufficiently large places,
\[
                   \boxed{\displaystyle \nv(y)\in\{q+1,\,2q+2\}.}
\]
The first coefficient that fails has valuation $-1$. To select the second index, take the kernel of the first nonzero curvature in the tower, pull its fibre back by the preceding relative Frobenius maps in reduction, and test if that line in the original normal frame is vertical. For an arithmetic triangle $f(p)$ is the order of $p$ acting on $F_\triangle$, by Takeuchi's criterion.
\end{thm}

A cusp gives $f(p)=1$ and was treated in Corollary~\ref{s-exact}. For the rest of the proof the triangle is compact. The construction of the tower in Lemma~\ref{s-lift} depends only on vanishing curvature at preceding steps. We use it here for the linear system alone, without any assumption of integrality on the comparison.

\subsection*{The three inertia actions}
Take the Fermat cover $X$ with $s^M=t$, $w^M=1-t$. It has group $G=\mu_M^2$, degree $d=M^2$, and index $M$ at each of the three special points. Thus $2g-2=d(1-3/M)$. Take the field of definition large enough for the roots of unity. All reductions used below are tame. Use the canonical regular extension of the normal equation on $X$ as in Section~\ref{s-all}, with the deck group action by uniqueness of the regular lattice. The determinant has its equivariant trivialization from the original normal equation.

At a branch point identify the inertia generator by its action $s_0\mapsto\zeta s_0$ in a local parameter, for a primitive $M$th root $\zeta$. By a weight $w_0$ in $[0,1)$ we mean that the action from the fibre to its translate on the indicated line at the point is by $\zeta^{M w_0}$. The two weights at the $a$th branch value are the fractional parts of $(1\pm 1/m_a)/2$. Indeed the horizontal columns in the original frame after pullback have these exponents times $M$, up to multiples of $M$. Changing from the pullback coordinates to the regular frame negates both exponents, preserving the unordered pair.

The group actions descend by Lemma~\ref{s-lift}, applied to each deck transformation with its coefficient twist on the target. The group law follows by uniqueness and the Taylor cocycle. After $i$ descents the weights are the fractional parts of
\begin{equation}\label{s-chars}
                      p^{-i}(1\pm 1/m_a)/2
\end{equation}
where the inverse is taken modulo $M$. In fact on the special fibre pulling a weight back by relative Frobenius multiplies it by $p$ when the generator is indexed by its action on a uniformizer. The root on the twisted curve is $\zeta^p$. This also follows directly by substituting $s_0^p$. Each pair consists of distinct complementary numbers, neither $0$ nor $1/2$. The determinant trivialization descends as well.

Here are two elementary facts about degrees on this cover. For any equivariant bundle $B$ on a reduced twist of $X$, its invariant direct image $B^{\rm inv}$ on the quotient is a vector bundle and
\begin{equation}\label{s-invdeg}
         \deg B^{\rm inv}=\deg B/d-\sum_{a=1}^3\sum_{w_0}w_0,
\end{equation}
where all its weights are counted with multiplicity at each branch value. Indeed in an equivariant frame a local invariant section in weight $w_0$ starts with $s_0^{M w_0}$ times a series in $s_0^M$. Such frames follow by lifting an eigenbasis and averaging against the characters of tame inertia. The evaluation of the pullback of the direct image into $B$ has these elementary divisors at each of the $d/M$ points above that value and is an isomorphism elsewhere. Also any three weights in $\frac1M\Z\cap[0,1)$ can be prescribed on an equivariant line with any normalized degree equal to their sum modulo $\Z$. Use the bundles of the reduced inverse image divisors of the three special points, each with its invariant section of simple zeros, then pull back a line on the quotient to adjust the integral part.

\subsection*{The sign and a degree obstruction}
For a unit $v$ modulo $M$ choose one weight $w_a$ from each pair \eqref{s-chars} with $v$ in place of $p^{-i}$. Set
\[
           b_a=\{2w_a\},\qquad N=\sum_a\lfloor 2w_a\rfloor .
\]
If $N$ is odd, then $D(v)$ equals the same cosine expression with arguments $\pi b_a$. Indeed $\cos(\pi v/m_a)=-\cos(2\pi w_a)$ and the three signs have product one. Interchanging the choice at a point replaces $b_a$ by $1-b_a$ and reverses the parity of its contribution to $N$.

We claim $D(v)>0$ exactly when there exists a choice with $N$ odd and $\sum b_a<1$. Start with any choice having $N$ odd. Four times the cosine product
\[
 \cos\!\frac{\pi(b_1+b_2+b_3)}2
 \cos\!\frac{\pi(b_1+b_2-b_3)}2
 \cos\!\frac{\pi(b_1-b_2+b_3)}2
 \cos\!\frac{\pi(-b_1+b_2+b_3)}2
\]
equals $D(v)$. None of the factors vanishes. As $0<b_a<1$, at most one of the last three arguments can exceed $\pi/2$, and each is larger than $-\pi/2$. Thus for positive product either the sum is less than one or $b_i+b_j-b_k>1$ for some permutation. In the latter case flip the two choices $i,j$. This proves the claim in both directions.

Suppose now that $E_n$ exists with $n\ge1$ and $D(p^{-n})>0$. By the degree bound in Theorem~\ref{s-tower}, its reduction is semistable for large $p$. Choose weights with $N$ odd and $\sum b_a<1$. There is an equivariant line $H$ of weights $1-w_a$ with
\[
                   \deg H/d=(1-\sum b_a)/2>0 ,
\]
since $\sum w_a=(N+\sum b_a)/2$. The bundle $\Hom(H,\bar E_n)$ has weights $0,b_a$ at the respective points. Its invariant direct image has degree $-(1-\sum b_a)-\sum b_a=-1$ and rank two. On the quotient projective line it has a nonzero section by Riemann--Roch. This gives a map from a positive-degree line to $\bar E_n$, contrary to semistability. So no such stage can exist.

\subsection*{A nonzero curvature forces the opposite obstruction}
Suppose now that the curvature on $\bar E_i$ is nonzero. The determinant differential \eqref{s-first} and the product \eqref{s-second} when defined are regular invariant quadratic differentials. Each descends to the quotient with at most three simple poles by the tame pole calculation of Corollary~\ref{s-exact}. Both therefore vanish whenever defined. Thus the curvature is nilpotent and the modification has zero curvature. Write $L$ for the saturated kernel. Its zero-curvature connection descends in characteristic $p$ to a line $L_1$ on the next twist by Cartier descent, even though $E_i$ itself does not descend. The construction is equivariant. The weights $w_a$ of $L_1$ are choices for $v=p^{-(i+1)}$. Put $b_a,N$ as above. As $\deg L=p\deg L_1\le C/p^i$, we have $\deg L_1\le0$ for large $p$.

The curvature is an invariant section of $L^2\otimes(\Omega^1)^{\otimes p}$ by the determinant trivialization. All zero orders are divisible by $p$ by Lemma~\ref{s-poles}, since the entire cover is regular. The degree of the divisor of zeros divided by $pd$ is
\[
                             1-3/M+2\deg L_1/d<1 .
\]
Thus there is no zero above an ordinary point of the quotient, since its orbit would contribute at least one. At a point over the $a$th branch value write the order as $p n_a$. In a local frame the weight of the section's bundle is $2p w_a-p/M$ modulo one. The cotangent weight is $-1/M$ for the action on fibres. Hence
\[
                      n_a\equiv M b_a-1\pmod M .
\]
The least nonnegative value is $M b_a-1$. A larger value would already contribute at least one to the normalized degree. We conclude
\[
                \sum b_a=1+2\deg L_1/d\le1 .
\]
By \eqref{s-invdeg}, $\deg L_1/d-\sum w_a$ is integral. Substituting the last equality gives $-(1+N)/2\in\Z$. Thus $N$ is odd. Equality in the sum would force $D(v)=0$, impossible. We have proved $D(p^{-(i+1)})>0$.

Consequently the first nonzero curvature occurs at exactly $i=f(p)-1$. Earlier nonzero curvature would violate the last implication, and descent through this stage would give the forbidden semistable bundle. The bound on the prime in this reasoning is independent of the stage.

\subsection*{Return to the nonlinear Taylor series}
Work in centered discs at the chosen mark. Through $i$ descents the original connection is the pullback of the last one by $x\mapsto x^{p^i}$ up to a regular integral invertible gauge. The kernel at that stage has no zero of curvature at the chosen mark, as just proved. Use the modified frame construction of Theorem~\ref{s-selftest} there, which only needs a regular rank-two connection with horizontal determinant, nonzero nilpotent curvature and vanishing second product. Choose the lift of the kernel vector at zero so that after transporting the frame to the original disc it is exactly vertical when its reduction is vertical. In the other case choose the transported second vector to be vertical. This is possible by invertibility of the gauges at zero.

In the original normal coordinates the two columns therefore have the form
\[
                (U,V)=F_0(x)D_p Z(x^{p^i})D_p^{-1}
\]
for an integral invertible $F_0$. The matrix $Z$ is integral through degree $p^2-1$, with $\bar Z_{12}/\bar Z_{11}$ a series in $x^p$ starting in degree $p$ in its own coordinate. Thus in \eqref{s-wlead} the ratio $\overline{p w}$ for the original scalar solutions has only powers of $x^q$ and starts in degree $q=p^{i+1}$, through degree at least $2q+2$. Indeed integrality after substitution holds below $p^{i+2}$ before the bounded loss at a simple pole. The nonvertical comparison in Theorem~\ref{s-selftest} gives $q+1$. In the vertical case $h^q-x^q$ starts in degree $2q$ with coefficient $\gamma^q$ in the residue field. The translation comparison therefore gives $2q+2$. Both valuations are $-1$. This finishes the proof of Theorem~\ref{s-depth}.

\begin{exm}[A first failure on the cubic scale]\label{s-237}
For $(2,3,7)$, $D(v)=\cos^2(\pi v/7)-3/4$, positive precisely when $v\equiv\pm1\bmod 7$. Thus $f(p)=1$ for $p\equiv\pm1\bmod7$ and $f(p)=3$ otherwise. For a single fixed tangent jet the first denominator occurs at $p+1$ or $2p+2$ on the first classes, and at $p^3+1$ or $2p^3+2$ on the other classes, for all large primes. In particular a cutoff of $p^2$ misses every one of the latter primes. They all eventually fail for the same germ.
\end{exm}

\begin{cor}[Arbitrarily late first failures on a progression]\label{s-late}
For every $h\ge3$ there is a third-order rational equation with one fixed rational ordinary jet whose solution is transcendental, such that on a whole progression of sufficiently large primes the series is integral through $p^h$ and eventually fails. The degrees of the numerator and denominator of the differential equation can be bounded independently of $h$.
\end{cor}
\begin{proof}
Take the self-comparison for $(2,3,m)$ with $m=2^h+3$, $t_0=2$ and $\gamma=1/2$. Let $p\equiv2\bmod m$. For $1\le k\le h$ the residue of $p^{-k}$ modulo $m$ can be written
\[
           v_k=(1+j_k m)/2^k,\qquad
           j_k=
           \begin{cases}
              (2^k-1)/3 & k\ \text{even},\\
              (2^{k+1}-1)/3 & k\ \text{odd}.
           \end{cases}
\]
Indeed $m\equiv3\bmod 2^k$. Since $1/4\le j_k/2^k<2/3$, we have $1/6<v_k/m<5/6$. Thus $D(p^{-k})=\cos^2(\pi v_k/m)-3/4<0$ at all these steps. This gives $f(p)>h$. Theorem~\ref{s-depth} gives both assertions about the coefficients and Eisenstein gives transcendence. In \eqref{s-triangle} only the constants change with $m$. The progression is reduced since $m$ is odd.
\end{proof}

\section{Prime classes of integrality for a transcendental germ}\label{s-allthree}
The distinction between a late failure and no failure can be made exactly for many triples outside the hyperbolic triangle list. In this section $\lambda_1,\lambda_2,\lambda_3$ are positive nonintegral rational differences, $P$ is given by \eqref{s-triangle}, and $M$ is twice the least common multiple of their denominators. Define
\[
        c_a(v)=\cos(\pi v\lambda_a),\qquad
        D(v)=\sum_{a=1}^3 c_a(v)^2+2\prod_{a=1}^3 c_a(v)-1 .
\]
Suppose $D(1)\ne0$. This is equivalent to $D(v)\ne0$ for all units.

\begin{thm}[Complete test in the nonresonant case]\label{s-signed}
For each prime $p\nmid M$ let $f(p)$ be the first $n\ge1$ with $D(p^{-n})>0$, or infinity if none exists. For the tangent comparison \eqref{s-tangent} at every sufficiently large place,
\[
       \begin{cases}
       \nv(y)=\infty & f(p)=\infty,\\[2pt]
       \nv(y)\in\{p^{f(p)}+1,\ 2p^{f(p)}+2\} & f(p)<\infty .
       \end{cases}
\]
In the second case the vertical-line criterion of Theorem~\ref{s-depth} chooses the larger value, and the first offending coefficient has valuation $-1$. The germ is algebraic exactly when $D(v)<0$ for every unit $v$.
\end{thm}
\begin{proof}
Use the Fermat cover again. Everywhere in the three inertia calculations of Section~\ref{s-delay} one replaces $1/m_a$ by $\lambda_a$. In particular the weights remain distinct and different from zero and one half, since multiplication by a unit modulo $M$ preserves nonintegrality of $\lambda_a$. The sign argument uses only that the fractional parts $b_a$ belong to $(0,1)$, and the semistability bound uses only the fixed cover and bundle. Thus the first nonzero stage is again $f(p)-1$ whenever $f(p)<\infty$. If there is no positive sign in the cyclic subgroup generated by $p$, a first nonzero curvature is impossible by the kernel degree calculation. Integral descent then continues forever at this place. The disc argument in Theorem~\ref{s-tower} shows that the entire normalized fundamental matrix is integral. Its comparison is integral as well. No assertion about convergence on the boundary of a disc is required.

If any sign is positive, choose the prime progression with inverse equal to that unit. The first stage already gives a denominator for all its sufficiently large primes, so Eisenstein excludes algebraicity. For clarity we supply the finite monodromy argument when all signs are negative. Take determinant-one local monodromies $A,B,(AB)^{-1}$. Their traces $x,y_0,z$ are $-2\cos(\pi\lambda_a)$ in order, by the indicial roots. Put $A=\diag(a,a^{-1})$. Its eigenvalues are distinct. The matrix $B$ has diagonal entries $b,\bar b$ determined by its trace and the trace of $AB$, where
\[
             b=\frac{z-a^{-1}y_0}{a-a^{-1}},\qquad
             |b|^2=\frac{y_0^2+z^2-xy_0z}{4-x^2}.
\]
Since $x^2+y_0^2+z^2-xy_0z-4=4D(1)<0$, we have $|b|^2<1$. The product of the two off-diagonal entries is $|b|^2-1<0$. Conjugation by a diagonal matrix makes $B$ unitary. This argument works for each conjugate trace triple, since the same strict inequality holds. For each word the trace is an integral polynomial in $x,y_0,z$ by the degree-two characteristic identities. For example reduce inverses and use
\[
           BA=-AB+xB+y_0A+(z-xy_0)I .
\]
Every trace is therefore an algebraic integer in one fixed number field with all absolute values at infinity at most two. There are finitely many such traces. The matrices $I,A,B,AB$ span the full matrix algebra because both off-diagonal entries of $B$ are nonzero and $a\ne a^{-1}$. The traces after multiplying by these four matrices determine any group element by nondegeneracy of the trace pairing, so the group is finite. Regular singularity and the rational exponents give algebraic solutions and hence algebraic comparisons.
\end{proof}

\begin{exm}[A prime class on which all coefficients pass]\label{s-passclass}
Set $(\lambda_1,\lambda_2,\lambda_3)=(1/2,1/3,2/7)$, $t_0=2$ and $\gamma=1/2$. The positive sign condition is now $2v\equiv\pm1\bmod7$. For all sufficiently large primes,
\[
\begin{array}{c|c|c}
p\bmod7 & f(p) & \nu_p(y)\\ \hline
\pm1 & \infty & \infty\\
\pm2 & 1 & p+1\ \text{or}\ 2p+2\\
\pm3 & 2 & p^2+1\ \text{or}\ 2p^2+2 .
\end{array}
\]
This is a single transcendental ordinary solution over $\Q$. The first row is an assertion about infinitely many coefficients at each prime and follows from the descent proof. Finite computations alone could not establish it.
\end{exm}

\subsection*{A threshold and a small-prime exception}
For triples in Theorem~\ref{s-signed} with $0<\lambda_a<1$ there is a useful explicit refinement. Use the coordinates of \eqref{s-triangle}. Suppose $p\ge5$, $p\nmid M$, the differences are units, the base field is unramified, $t_0,t_0-1,\gamma$ are units, and put
\[
                              B_0=\frac M2\left|1-\sum_a\lambda_a\right|.
\]
The sign test at step $n$ is valid if $p^n>B_0$, provided the previous $n-1$ curvatures have vanished. More precisely, the curvature of $E_{n-1}$ is nonzero exactly when $D(p^{-n})>0$ under these assumptions.

To see that no additional prime exclusions are needed here, on the Fermat cover the local equation in the logarithmic frame has coefficient for the Euler derivative of the form $M B(0)+O(s_0^M)$, with $s_0$ a parameter as above. Diagonalize the constant matrix by its two indicial eigenvectors over the integral ring, possible because the differences are units. Removing the diagonal powers $s_0^{M(1\pm\lambda_a)/2}$ leaves an ordinary connection since $M-M\lambda_a\ge1$. Inertia acts with exactly the stated weights. The saturated vertical line is a subbundle also in this model. Indeed the old vertical vector in the diagonalizing basis has both components units before removal of the powers. Saturating amounts to multiplying by the larger power and leaves one unit component. This gives the same line degree on reduction as in Corollary~\ref{s-many}. By the exact sequence of this line and its dual quotient every subline of $\bar E_0$ has degree at most $d|1-\sum\lambda_a|/2$. An equivariant line of positive degree on the cover has degree at least $d/M$ by \eqref{s-invdeg}. At step $n$ both uses of the degree bound in Section~\ref{s-delay} concern equivariant lines. Their $n$-fold Frobenius pullbacks would have degree at least $p^n d/M$, impossible once $p^n>B_0$. In the argument for the putative semistable bundle it suffices to exclude the specific equivariant map constructed there. The rest of the first-index calculation needs only the stated unit conditions and $p\ge5$.

For Example~\ref{s-passclass} one has $B_0=5$. The three rows therefore hold for every $p>5$ except $7$. At $p=5$ the first curvature actually vanishes. The Gauss parameters $a,b,c$ of Section~\ref{s-compact} are $19/84,-5/84,1/2$, and the two terminating indices modulo $5$ are $4,0$, on opposite sides of the cut at $3$. From step two on, $5^n>5$. The next positive sign is at step four, since the successive inverses modulo seven are $3,2,6,4$. The two candidate first indices are now $626$ and $1252$. Direct recursion for this fixed jet gives $626$. For Example~\ref{s-237} the threshold $B_0$ is just one.

\paragraph{Reproducibility of the isolated index.}
For the last numerical assertion expand at $t=2+x$ with $y=2+x+x^2/2+\cdots$. To determine $y_{j+3}$ take coefficient $j$ of
\[
             3(y'')^2/y'+ 2P(t)y'-2P(y)(y')^3
\]
and divide by $2(j+1)(j+2)(j+3)$. Each coefficient of the numerator uses only earlier data, and all series inversions have unit leading coefficients. For a test through $N$, start modulo $p^{2+3v_p(N!)}$. At each division test divisibility by the $p$-part of the divisor, lose its valuation in precision and invert the rest. The total loss is at most $3v_p(N!)$. At $p=5$, $N=626$ the first failed division is at $j=623$. The accompanying program implements this computation independently of the descent.

\begin{cor}[All tangent comparisons with at most three singularities]\label{s-threecomplete}
For any rational potential $P$ with at most three poles on the projective line, a transcendental tangent comparison \eqref{s-tangent} satisfies \eqref{s-weight}. This assertion uses no external general curvature conjecture.
\end{cor}
\begin{proof}
An irregular pole or a nontrivial logarithm gives nonzero curvature at every large place by Lemma~\ref{s-sing} and its Laurent argument. For an irrational exponent difference at a regular singularity use the residue and Chebotarev argument of Section~\ref{s-list} to get nonzero curvature at some place on a positive density of rational primes. In each case apply Theorem~\ref{s-selftest}.

We are left with finite local monodromies. If there are at most two nontrivial local projective monodromies their product is the identity, so the projective group is finite. A log-free integral difference gives trivial local projective monodromy. Thus only three positive nonintegral rational differences remain. Theorem~\ref{s-signed} applies unless $D(1)=0$.

In that last case the displayed two-matrix calculation gives $|b|^2=1$, so at least one off-diagonal entry vanishes. The monodromy preserves a solution line. The character on it has finite image, as the local generators have finite order. A corresponding scalar solution $u$ is algebraic by regular singularity. Its initial data can be chosen over $K$. Indeed an algebraic solution over $\C(t)$ implies existence of one over $K(t)^{\rm alg}$ by writing a bounded-degree polynomial relation on the solution with variable initial data and excluding the zero initial vector and zero relation. The Taylor coefficients are linear in the initial data over $K$, and the resulting polynomial conditions reduce to finitely many by Noetherianity. In this argument the mark is ordinary, so all relevant solutions are analytic there.

On the curve of $u$ put $\omega=u^{-2}\dd t$. A second solution is $u\int\omega$. If the primitive is algebraic the comparison is algebraic. Otherwise the tangent conclusion follows from the restricted-power argument of Section~\ref{s-extract}, as we now detail. Pull $\omega$ back from an invariant form $\lambda$ on a generalized Jacobian $J$ by a based Abel map. In $J\times\Ga$ take the graph subspace $V$ of $\lambda$ on $\Lie J$. It generates the full group. Indeed a proper connected subgroup containing $V$ in its Lie algebra must have precisely that Lie algebra and project isogenously onto $J$. Its kernel is a finite subgroup of $\Ga$ in characteristic zero, hence trivial, so it gives an additive character of $J$ and the primitive would be algebraic. Theorem~\ref{s-arithgroup} therefore forces failure of restricted-power closure on a set of positive lower logarithmic weight. By the invariant form Cartier identity these are primes with $\lc\omega\ne0$ at some place. To justify this last inference, invariant forms on the generalized Jacobian for a modulus identify by pullback with differentials bounded by that modulus, also after good reduction by the same basis and dimension formula. Thus pullback is injective on invariant forms. In the triangular frame with first column $(u,u')$ and second column $(0,1/u)$ the curvature has off-diagonal entry given up to sign by the $p$th power of the Cartier coefficient of $\omega$. This follows also by reduction of order as in \eqref{s-adapt}. Nonzero curvature upstairs implies nonzero curvature downstairs. Theorem~\ref{s-selftest} finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
Under the logarithm hypothesis Theorem~\ref{s-main} gives positive
lower logarithmic weight of failures if the comparison is
transcendental. For a nonarithmetic triangle use
Corollary~\ref{s-nonarith}, and for a tangent self-comparison use
Corollary~\ref{s-threecomplete}. Each conclusion contradicts integrality
outside finitely many primes. The example with prescribed delay is
Corollary~\ref{s-late}.
\end{proof}

\paragraph{Limits of the prime-by-prime test.}
The examples rule out tests through a universal fixed power of $p$ \emph{at each prime} even with the equation order and rational degrees bounded. Every example also has a different progression with linear first failure. They therefore do not rule out a fixed linear cutoff along infinitely many primes. The all-orders transfer in Section~\ref{s-all} requires a self-comparison tangent to the identity and a regular extension on a smooth cover. There is no such reduction for an arbitrary ordinary trajectory in this paper.

\par\bigskip

\appendix
\section{Restricted powers into a larger space}\label{s-subgroup}
In both applications we use $V=H$. We allow vector extensions over number fields. The underlying methods include arithmetic subgroup criteria \cite{Bost}, group interpolation \cite{Fi}, and Taylor determinant estimates \cite{Chen,AA}.

For a subspace $V$ of the Lie algebra of a connected commutative algebraic group $G$ over $C=\kbar$, let $G_V$ be the Zariski closure of $\exp_G V$, a connected algebraic subgroup. All data below are spread over the integers of a number field with finitely many primes inverted. A failure at $p$ means failure at some place over $p$. The restricted power is the $p$th iterate of the invariant derivation.

\begin{thm}[Two subspaces]\label{s-arithgroup}
Let $V\subset H\subset\Lie G$. If $\Lie G_V\not\subset H$, the primes where $\bar V^{[p]}\not\subset\bar H$ satisfy
\begin{equation}\label{s-wt}
     \liminf_{T\to\infty}\frac1{\log T}
                \sum_{\substack{p\le T\\\mathrm{failure}}}\frac{\log p}{p}
                     \ \ge\ \frac1{2\dim G}.
\end{equation}
\end{thm}
\begin{proof}
Enlarge $H$ to a hyperplane still missing a vector of $\Lie G_V$, replace $G$ by $G_V$ and restrict this hyperplane. Quotient by the largest connected subgroup with Lie algebra in the hyperplane. It exists by adding subgroups and maximizing dimension. These operations respect the inclusion being tested at all good reductions, so a failure after them gives an original failure. The exponential closure is the smallest connected subgroup containing $V$ in its Lie algebra. It descends over $C$ since any algebraic subgroup with this property and its dimension specializes to one over $C$ by spreading and taking a general closed point. A subgroup of the same dimension containing this closure has the same identity component. The choice of the largest subgroup in the hyperplane descends in the same way. Include all new objects in the model. In the quotient retain the notation $G,V,H$ and put
\[
        \dim G=d+1,\qquad \dim H=d,\qquad \dim V=r.
\]
Then $1\le r\le d$, since $V$ still generates $G$, and no positive-dimensional connected subgroup has Lie algebra in $H$.

\emph{Interpolation bound.}
Fix a projective embedding of a compactification and an affine chart at the identity. Let $\mathcal P_b$ be the space of polynomials of degree at most $b$ in the chart coordinates, restricted to $G$. Its dimension is asymptotic to a positive constant times $b^{d+1}$. Jets here mean all derivatives in exponential coordinates on $H$. We claim there is a fixed $c$ such that
\begin{equation}\label{s-inter}
          \mathcal P_{\lceil c T^{d/(d+1)}\rceil}
                      \longrightarrow \{\text{jets through order }T\}
                 \quad\text{is onto.}
\end{equation}
We detail the multiplicity argument to make clear how proper subgroups are handled.

First the jet map is injective on $\mathcal P_{\lfloor\epsilon T^{d/(d+1)}\rfloor}$ for sufficiently small fixed $\epsilon>0$ and large $T$. Suppose a nonzero function of this degree $b$ has zero jet. The addition law near $(e,e)$ has rational formulas with a common denominator $Q(x,y)$ nonvanishing there. Clearing by $Q^b$ gives translates of degrees $O(b)$ separately in both variables. Their derivatives in $y$ at $e$ through any given order generate on a fixed neighborhood the ideal of the corresponding derivatives along $H$, by the triangular product rule for a unit. In particular the degrees of these defining equations are $O(b)$ independently of order.

Put $s=\lfloor T/(d+1)\rfloor$. Take the nested zero germs of these derivative ideals through orders $is$, $0\le i\le d+1$. Their dimensions start at most $d$ and end at least zero. Two adjacent dimensions agree. A maximal component of the later germ is a component of the earlier one. Let $Z$ be its algebraic closure in $G$. All derivatives through order $s$ along $H$ of the earlier equations vanish on $Z$.

Translate those earlier equations by general points $z$ of $Z$, clearing common denominators as above. The resulting equations in $x$ have a finite basis of degree $O(b)$. Their common zero germ at $e$, set-theoretically, is the stabilizer of $Z$. Indeed the equations say $x+Z$ lies in the earlier zero set after taking closure. This can be tested at general $z$ near the identity where the formulas are defined. Inclusion of $x+Z$ in any one of the finitely many closed components is closed in $x$, by intersection over $z$. Only a component containing $Z$ can occur near $e$, hence only $Z$ itself, and containment gives equality. The reverse inclusion follows by evaluation at general $z$. Use a fixed algebraic neighborhood of $e$ throughout, discarding components outside it.

Write $I$ for the identity component of this proper stabilizer, $c_0=\operatorname{codim}_G I$ and $h=\dim H-\dim(H\cap\Lie I)$. In the regular local ring at the generic point of $I$, the translated ideal has finite colength at least $\binom{s+h}{h}$. To see this, all its elements and their derivatives along $H$ through order $s$ vanish on $I$, by translation and Leibniz. Choose $h$ fields independent in the normal space and dual normal parameters. In degree $j\le s$ of the maximal-ideal filtration, derivatives of order $j$ in these fields are linear over the residue field on initial forms. They kill the ideal's initial forms and give a factorial diagonal matrix on the degree-$j$ monomials of those $h$ parameters. Sum over $j$. On the other hand the colength is $O(b^{c_0})$ by B\'ezout. Indeed choose $c_0$ general linear combinations cutting a system of parameters at that generic point. The resulting complete intersection bounds the colength from above. At each projective cut one may discard components missing the generic point, and the remaining degrees with multiplicities grow by at most the degree of the cut.

If $\dim I>0$ then $H+\Lie I=\Lie G$, so $h=c_0$, impossible as $b=o(T)$. If $I=0$, we have $h=d$ and $c_0=d+1$, impossible for sufficiently small $\epsilon$. This proves injectivity.

To get surjectivity, apply injectivity at order $MT$ for a large fixed integer $M$. This gives rank at least $c_1 M^d T^d$ for a space of degree $b=\lfloor\epsilon(MT)^{d/(d+1)}\rfloor$, with $c_1$ independent of $M$. If a nonzero jet functional of order at most $T$ annihilated all polynomials of degree $C b$ for a sufficiently large fixed $C$, apply it in $x$ to the cleared translates of this smaller space. The result is zero as a function of $y$. Differentiating in $y$ through order $(M-1)T$ at $e$ produces that many orders of jet relations on the smaller space. Their leading symbols are the original nonzero symbol times the respective monomials times $Q(e,e)^b$, by the addition law in exponential coordinates. They are independent by descending order. The rank through $MT$ is at most
\[
                 \binom{MT+d}{d}-\binom{(M-1)T+d}{d}
                            =O_d(M^{d-1}T^d),
\]
a contradiction for large fixed $M$. This proves \eqref{s-inter}.

\emph{Weights and primes.}
Take commuting invariant fields spanning $H$, the first $r$ spanning $V$. For an integer $w\ge1$ use rows indexed by
\[
             I_T=\{(\alpha,\beta):|\alpha|+w|\beta|\le T\}
\]
in the first $r$ and remaining $d-r$ directions. Write $s_T=|I_T|$, $L_1=\sum_{I_T}|\alpha|$, $L_2=\sum_{I_T}|\beta|$, $L=L_1+L_2$. By simplex integration, for fixed $w$,
\[
   s_T\sim\frac{T^d}{d!\,w^{d-r}},\qquad
   \frac{L_1}{s_T T}\longrightarrow\frac{r}{d+1},
   \qquad \frac{L_2}{s_T T}\longrightarrow\frac{d-r}{w(d+1)} .
\]
By \eqref{s-inter} choose $s_T$ monomials of degree $b=O(T^{d/(d+1)})$ giving a nonzero Taylor determinant $\Delta$ on these rows. The determinant with raw derivatives is $\Delta\prod_{I_T}\alpha!\beta!$.

At a good nonfailing prime $p>w$, each of the first $r$ fields $\partial_i$ has $\partial_i^p$ congruent as an operator to a constant linear combination $H_i$ of all $d$ fields, with coefficients lifted over the base localized at $p$. Indeed take the coordinates of the restricted power in an extended invariant basis. The unwanted coordinates vanish in the reduced special fibre by the hypothesis at all its geometric points. The operator $\partial_i^p-H_i$ therefore takes integral functions into $p$ times integral functions. These operators commute. Replace every full block of $p$ copies of $\partial_i$ on a raw row by this difference for $i\le r$. The row operation is unit triangular in weighted order because each correction replaces weight $p$ by at most $w$. The raw determinant thus gains at least $L_1/p-rs_T$ powers of $p$.

At other good primes use raw integrality. The finitely many fixed exceptions cost $O_w(L)$ in logarithms by clearing the fixed data in the model. We obtain an integer $N_T$ with $N_T\Delta$ integral in the model and
\begin{equation}\label{s-den}
 \log N_T\le L_2\log T+
 L_1\sum_{\substack{p\le T\\\mathrm{failure}}}\frac{\log p}{p}
                      +O_w(L).
\end{equation}
Indeed use $L/(p-1)$ for the factorial cost, $\sum_{p\le T}(\log p)/p=\log T+O(1)$ and $\sum_{p\le T}\log p=O(T)$. The error $O(s_T T)$ and rounding are absorbed. Local integer denominator bounds combine by the ideal of integer clearers.

\emph{Complex estimate.}
We may choose projective coordinates for the preceding argument in which the exponential of $H$ on a polydisc of radius $R_0\ge1$ has a holomorphic homogeneous lift of norm at most $\exp(C R_0^2)$ normalized at $e$. For completeness, use the structure theorem for connected commutative groups in characteristic zero. The group is a torsor over an abelian variety under a product of additive and multiplicative groups. Compactify each fibre coordinate by a projective line, with translation or scaling as transition map. Multiplication by a positive integer $m$ extends, acting in fibre charts by $z_i\mapsto m z_i+c_i$ or $z_i\mapsto u_i z_i^m$ with $u_i$ units. The infinity divisors pull back with multiplicity $1$ or $m$ respectively. Use a very ample bundle given by a positive multiple of that sum and a sufficiently ample symmetric twist on the abelian base. Its $m^2$th power is the pullback under multiplication tensored by an effective boundary bundle. Padding with the boundary section and taking $m$ sufficiently large gives homogeneous polynomial formulas of degree $m^2$ with no common zero on $G$, by Serre vanishing. Normalize them to fix a lift of $e$. Start in a fixed bounded local lift at the argument divided by $m^j$, taking the least $j$ to reach that chart. Iteration multiplies the positive logarithmic bound by $m^2$ and adds a bounded constant each time, as claimed.

Multiply all monomials by the same power of the homogeneous denominator on this lift normalized to one at zero. This preserves the determinant, since the row set is downward closed. Cauchy's inequality with $R_0=T^{1/(2(d+1))}$ gives
\begin{equation}\label{s-arch}
          \log|\Delta|\le -\frac{L}{2(d+1)}\log T+
                  O(s_T b R_0^2)+\log(s_T!)
             \le -\frac{L}{2(d+1)}\log T+O_w(L).
\end{equation}

The bound holds at each of the finitely many embeddings, using the same monomials. The nonzero algebraic integer $N_T\Delta$ has absolute norm at least one. Thus the mean of $\log|\Delta|$ is at least $-\log N_T$.
Combining \eqref{s-den}--\eqref{s-arch} and the lower estimate gives a lower limit for the normalized failure sum of at least
\[
            \frac1{2(d+1)}-
            \left(1-\frac1{2(d+1)}\right)\frac{d-r}{wr}.
\]
Let $w$ tend to infinity \emph{after} taking the lower limit. The dimension $d+1$ of the quotient is at most the original dimension. This proves \eqref{s-wt}.
\end{proof}

\section*{Scope of the Lean verification}
\phantomsection\addcontentsline{toc}{section}{Scope of the Lean verification}
The companion file \texttt{Litt.lean} contains 33 checked propositions
in Lean 4.22.0 with Mathlib v4.22.0, including auxiliary lemmas.
The list below specifies the scope of each calculation. All names are in the namespace \texttt{Litt}.
\begin{itemize}\raggedright
\item \texttt{perfect\_affine\_descent} proves the fixed-point argument
of Proposition~\ref{combined} for a perfect group of differential
automorphisms acting trivially on constants. The lemma \texttt{algebraic\_of\_disjoint}
proves the algebraicity deduction in Theorem~\ref{A}, given linear
disjointness.
\item \texttt{all\_poles} proves the implication from the reduced
differential equation through degree $s_0p-1$ to
\eqref{l-resid38}, including the moment separation. Here $X=t-a$,
$x_i=c_i-a$ and $b_i=(X-x_i)^{-1}$. The code uses the factor
$-x_i^{-rp}$, which changes each moment equation by an overall sign. The homogeneous test series,
its degree bound and separation of the nodes are hypotheses.
\texttt{first\_p\_or\_succ} proves the two-index alternative of
Example~\ref{l-even38} for a single simple pole, given ordinary
integral data and the nonvanishing evaluation in the residue field.
The elliptic point count and the density argument are separate inputs.
\item \texttt{factor\_centerless} checks the descent to one factor
in Section~\ref{jointC} once a commuting subgroup maps onto the
centerless quotient. \texttt{riccati\_lift} and \texttt{cubic\_test}
check the scalar lift and the two-block calculation in
Section~\ref{r-cubic}.
\item \texttt{schwarzian\_numerator} clears the denominators in
\eqref{s-ode}. \texttt{delayed\_residues} proves the inequalities
for every $h$ in Corollary~\ref{s-late}. The deduction
in \texttt{large\_first\_index} assumes the escape condition and the
index lower bound supplied by Theorem~\ref{s-depth}.
\end{itemize}
Theorems~\ref{A}--\ref{D} have no complete formal verification.
In particular the determinant estimates, period theorems, differential
Galois group comparisons, curvature lifting and geometric descent
are used in their mathematical form.

\section*{Sources and AI use declaration}
\phantomsection\addcontentsline{toc}{section}{Sources and AI use declaration}
The inputs on limiting Hodge classes, rational diagonals and abelian
periods in Sections~\ref{joint} and \ref{d-base} are from the author's
earlier preprints \cite{AD,AA}. The determinant estimates in Parts I
and IV also draw on \cite{Chen,AA}.

OpenAI ChatGPT and Codex (GPT-6) contributed extensively to mathematical
development, literature searches, proofs and exposition throughout.
These contributions include the affine tower and forced-equation
arguments in Part I, the Fourier and curvature arguments and the joint
comparison in Part II, the projector and cubic argument in Part III,
and the Schwarzian and prime-power calculations in Part IV.
They also include preparation of the appendix, integration of the
manuscripts, numerical checks, the Lean code and the \LaTeX{} source.
\par\medskip\noindent
\copyright\ 2027 Anthony Andiles. Licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}